\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=9pt,footskip=26pt]{geometry}
\usepackage{graphicx,enumitem,fancyhdr,etoolbox,booktabs}
\usepackage{tikz,float}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\definecolor{figink}{RGB}{29,73,99}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksdepth=2,linktoc=all,
  pdfauthor={Samuel Korsky and Victor Reis},pdftitle={Optimal Prefix Discrepancy in the Cube}]{hyperref}
\usepackage{bookmark}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\allowdisplaybreaks[1]
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{.50em}}{}{}
\makeatother
\newtheorem{main}{Theorem}
\newtheorem{consequence}[main]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ran}{\operatorname{ran}}

\begin{document}
\pagenumbering{Alph}
\thispagestyle{empty}
\pdfbookmark[1]{Optimal Prefix Discrepancy in the Cube}{cover}
\noindent\begin{minipage}{\textwidth}
\centering
{\LARGE Optimal Prefix Discrepancy in the Cube\par}
\vspace{1.05em}
{\large Samuel Korsky$^{a}$\qquad Victor Reis$^{b}$\par}
\end{minipage}
\vspace{.45em}

\begin{abstract}
We prove that for every sequence of vectors $a_1,\ldots,a_n$ in $[-1,1]^d$
there are signs $\varepsilon_1,\ldots,\varepsilon_n$ so that, for all
$1\le t\le n$,
\[
  \left\|\sum_{i=1}^t\varepsilon_i a_i\right\|_\infty\le C\sqrt d
\]
for some absolute constant $C$, answering a 1986 question of Spencer.
This also recovers the $C\sqrt d$ bound of Peng and Wu for the Steinitz
constant of the cube via Chobanyan's~transference~lemma.
\end{abstract}
\par\medskip
\begingroup\small
\noindent\textbf{AI Disclosure: }\quad
The result was generated after weeks of conversation with Astra 6.3.
Below is a timeline of how Astra 6.3 obtained progressively stronger bounds on
this problem over the last three weeks. Notably, several of the
improvements, such as the first one on December~27 and the final one on
January~1, required overnight use of Persistent mode.\par
\medskip
\begin{center}\normalsize
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{\hspace{1em}}l@{\hspace{1.4em}}l@{\hspace{1em}}}
\toprule
\textbf{Date} & \textbf{Upper bound}\\
\midrule
Until Dec 10, 2026 & $O(d)$~\cite{BG}\\
\addlinespace[2pt]
Dec 11 & $O\!\left(\frac{d}{(\log d)^{1/50}}\right)$\\
\addlinespace[3pt]
Dec 11 & $O\!\left(\frac{d}{(\log d)^{1/2}}\right)$\\
\addlinespace[3pt]
Dec 11 & $O\bigl((d\log d)^{3/4}\bigr)$\\
Dec 11 & $O\bigl(\sqrt d\,\log^2 d\bigr)$\\
\addlinespace[2pt]
Dec 12 & $O\bigl(\sqrt d\,\log^{3/2}d\,\sqrt{\log\log d}\bigr)$\\
Dec 14 & $O\bigl(\sqrt{d\log d}\bigr)$\\
\addlinespace[2pt]
Dec 27 & $O\bigl(\sqrt d\,(\log\log d)^2\bigr)$\\
Dec 27 & $O\bigl(\sqrt d\,\log\log d\bigr)$\\
Dec 27 & $O\bigl(\sqrt{d\log\log d}\bigr)$\\
Dec 27 & $O\bigl(\sqrt d\,(\log\log\log d)^5\bigr)$\\
\addlinespace[2pt]
Dec 28 & $O\bigl(\sqrt d\,(\log\log\log\log d)^{9/2}\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,\exp^{(C)}((\log^*d)^C)\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,\exp(C(\log^*d)^2)\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,\exp(C\log^*d)\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,2^{\log^*d}\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,(\log^*d)^{369}\bigr)$\\
Dec 28 & $O\bigl(\sqrt d\,(\log^*d)\sqrt{\log(\log^*d)}\bigr)$\\
\addlinespace[2pt]
Dec 29 & $O\bigl(\sqrt{d\log^*d}\bigr)$\\
Dec 29 & $O\bigl(\sqrt{d\log(\log^*d)}\bigr)$\\
\addlinespace[2pt]
Jan 1, 2027 & $O\bigl(\sqrt d\bigr)$\\
\bottomrule
\end{tabular}
\end{center}
\endgroup

\vfill
\noindent\rule{\textwidth}{.4pt}\par
\begingroup\small
\noindent $^{a}$\,\href{mailto:samkorsky11@gmail.com}{\texttt{samkorsky11@gmail.com}}\par
\noindent $^{b}$\,Microsoft Research, Redmond. \href{mailto:victorol@microsoft.com}{\texttt{victorol@microsoft.com}}\par
\endgroup
\clearpage
\pagenumbering{roman}
\pagestyle{plain}
\pdfbookmark[1]{Contents}{contents}
\begingroup\small
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}
\pagestyle{fancy}

\section{Introduction}\label{sec:intro}

Given vectors $a_1,\ldots,a_n$ in the unit ball of a normed space,
we wish to choose signs so that all signed prefix sums have small norm.
We know the vectors in advance and must keep them in the given order.
The \emph{prefix discrepancy} of the sequence is
\[
 \min_{\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}}
 \max_{1\le t\le n}\left\|\sum_{i=1}^t\varepsilon_i a_i\right\|.
\]

In \emph{Balancing vectors in the max norm}, Spencer~\cite{Spe} proved
that any $d$ vectors in $[-1,1]^d$ have prefix discrepancy $O(\sqrt d)$.
He asked the following question, also recorded
in~\cite[p.~304, (2.2)]{Ban} and~\cite[Open Problem~6.2]{BJMSS}.

\begin{quote}
\textbf{Spencer's question.} Does every sequence in $[-1,1]^d$ have
prefix discrepancy $O(\sqrt d)$ in the max norm, independently of its length?
\end{quote}

We answer this question in the affirmative.

\begin{main}\label{thm:main}
There is an absolute constant $C$ such that for every $d,n\ge1$ and
every $a_1,\ldots,a_n\in[-1,1]^d$, there exist signs
$\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ satisfying
\[
 \max_{1\le t\le n}\left\|\sum_{i=1}^t\varepsilon_i a_i\right\|_\infty
 \le C\sqrt d .
\]
\end{main}

It remains a very interesting open problem to construct such signs in polynomial time.

\subsection{Related work}

\paragraph{Bounds for the cube.}
In 1981, B\'ar\'any and Grinberg~\cite[Theorem~3 and p.~8]{BG}
proved a bound of $2d$ in every $d$-dimensional normed space and noted
the improvement to $2d-1$ (see B\'ar\'any~\cite[Theorem~5.1 and the following remark]{Bar}).
For the cube, Olson and Spencer's Hadamard example~\cite{OS} forces a lower bound of 
$\sqrt d$ even at the last prefix. Reis and Song~\cite[Theorem~1.1]{RS}
showed that the final sum alone forces $C>1.0000002$.

In 2012, Banaszczyk~\cite[Theorem~2.8]{Ban} bounded the prefix discrepancy
of $n$ Euclidean unit vectors in the max norm by $5\sqrt{2\log(2dn)}$,
giving $O(\sqrt{d\log(2dn)})$ for the cube by scaling.
Bansal, Jiang, Meka, Singla and Sinha~\cite{BJMSS} studied the smoothed
problem and posed several worst-case questions, including Spencer's.
Shah~\cite[Theorem~1]{Sha} obtained $O(\sqrt d\log(2d))$ for the cube
uniformly in $n$.

\paragraph{Online balancing.}
Online, we sign $a_i$ before seeing $a_{i+1}$. For a fixed input and
success probability at least $3/4$, Kulkarni, Reis and Rothvoss~\cite{KRR}
obtained $O(\sqrt{\log(2n)})$ in the max norm for Euclidean unit vectors,
and Aden-Ali~\cite{AA} achieved this in $O(dn)$ time.
For the cube, Altschuler and Tikhomirov~\cite{AT} proved $O(\sqrt d)$
for $n=d$ and even for nearly exponential lengths. Hmadi~\cite{Hm}
obtained this bound for $\log(2n)\le cd/\log^2(ed)$ with an absolute
$c>0$. For $n\ge d\ge2$, Shah~\cite[Theorem~4]{Sha} proved the sharp
online bound
\[
  \Theta\!\left(\sqrt{d+\log(2d)\log(2n)}\right).
\]
Thus even for fixed $d\ge2$, the online bound grows with $n$.

\clearpage
\paragraph{Prefix Beck--Fiala.}
For $s$-sparse vectors in the cube, Bansal et al.~\cite{BJMSS} asked
for an $O(s)$ bound. Bansal, Rohwedder and Svensson~\cite{BRS}
related the problem to flow time scheduling and conjectured a constant
bound in the $\ell_1$ unit ball. Kintali~\cite{Kin} gave a linear
lower bound in $s$ for binary vectors. Cookson and Shah~\cite{CS}
disproved the $\ell_1$ conjecture. Shah~\cite[Theorems~2 and~3]{Sha}
then gave lower bounds of $2^{s-4}$ for binary vectors with exactly $s$
ones and arbitrarily close to $2^{s-1}$ for $s$-sparse vectors in the
$\ell_1$ unit ball. For $s=2$, Liu and Reis~\cite{LR} and Wang~\cite{Wan} proved a constant
bound for arbitrary real entries in $[-1,1]$. It remains an interesting open problem whether the discrepancy of $s$-sparse vectors in the cube may be upper bounded by a function of $s$.

\subsection{Prefix vector balancing in zonotopes}\label{sec:zonoids}

Write $B_p^d$ for the unit ball of $\ell_p^d$. A centered zonotope is a
linear image of a cube, and a centered zonoid is a Hausdorff limit of
centered zonotopes. The following extends the final-sum theorem of
Reis~\cite{Rei} to all prefixes.

\begin{consequence}\label{cor:zonotope}
For every centered zonoid $K\subseteq\R^d$ and every sequence
$a_1,\ldots,a_n\in K$, there are signs
$\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ such that
\[
       \sum_{i=1}^t\varepsilon_i a_i\in C\sqrt d\,K
                     \qquad (1\le t\le n),
\]
where $C$ is an absolute constant.
\end{consequence}
\begin{proof}
We lift the whole sequence to a single cube of dimension $O(d)$.
Assume $K\ne\{0\}$ and work in its span. Approximate $K$ by a zonotope
$Z$ with $\frac34K\subseteq Z\subseteq\frac54K$. This is possible since
the support function of $K$ has positive minimum on the unit sphere
of its span. By Reis and Rothvoss~\cite[Theorem~2]{RR} with error
$1/3$, there is a linear map $A\colon\R^r\to\R^d$, $r=O(d)$, with
\[
 \tfrac12 K\subseteq\tfrac23 Z\subseteq A B_\infty^r
          \subseteq\tfrac43 Z\subseteq 2K .
\]
Fix $x_i\in B_\infty^r$ with $2Ax_i=a_i$. Write $C_0$ for the
constant in Theorem~\ref{thm:main}. Applying it to the $x_i$ and mapping
back by $2A$ puts every signed prefix sum in
$2C_0\sqrt r\,A B_\infty^r\subseteq4C_0\sqrt r\,K$.
\end{proof}

\subsection{Prefix balancing in \texorpdfstring{$\ell_p$}{lp} norms}\label{sec:lp}
For every $2\le p\le\infty$, the unit ball $B_p^d$ is a
zonoid~\cite[p.~74]{BLM}. Applying Corollary~\ref{cor:zonotope}
to $B_p^d$ gives a bound uniform in $p$.

\begin{consequence}\label{cor:lp}
There is an absolute constant $C$ such that for every $2\le p\le\infty$
and all $a_1,\ldots,a_n\in\R^d$ with $\|a_i\|_p\le1$, there are signs
$\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ satisfying
\[
  \max_{1\le t\le n}\left\|\sum_{i=1}^t\varepsilon_i a_i\right\|_p
       \le C\sqrt d .
\]
\end{consequence}

For $p=2$ this recovers OpenAI's Euclidean bound~\cite{OAI}, conjectured
in~\cite[Conjecture~6.3]{BJMSS}. For fixed $2<p<\infty$,
Shah~\cite[Corollary~1]{Sha} obtained $O_p(\sqrt d\log(2d))$.
The restriction $p\ge2$ is necessary for a $C\sqrt d$ bound, since
the coordinate vectors force a final sum of $\ell_p$ norm $d^{1/p}$.

\subsection{The Steinitz setting}\label{sec:steinitz}

In the Steinitz problem we are given vectors $a_1,\ldots,a_n$ in a
normed space with $\|a_i\|\le1$ for all $i$ and $\sum_{i=1}^n a_i=0$.
We seek a permutation $\pi$ of $\{1,\ldots,n\}$ minimizing
$\max_{1\le t\le n}\|\sum_{i=1}^t a_{\pi(i)}\|$. The \emph{Steinitz
constant} of the space is the supremum of this minimum over all such
sequences.

Chobanyan's transference lemma~\cite{Cho} (see also~\cite[Theorem~7.1]{Bar})
converts a prefix signing bound into a Steinitz bound with the same
constant. For completeness, we recall the short argument.

Suppose every ordering of the vectors admits a signing with prefix
sums of norm at most $D$. Relabel the vectors so that the order
$a_1,\ldots,a_n$ minimizes $R=\max_k\|P_k\|$, where $P_k=\sum_{i\le k}a_i$.
Choose signs for this ordering so that
$Q_k=\sum_{i\le k}\varepsilon_i a_i$ satisfies $\|Q_k\|\le D$ for all $k$.
The vectors among $a_1,\ldots,a_k$ with signs $+1$ and $-1$ have sums
\[
 \sum_{\substack{i\le k\\\varepsilon_i=+1}}a_i=\frac{P_k+Q_k}{2},
 \qquad
 \sum_{\substack{i\le k\\\varepsilon_i=-1}}a_i=\frac{P_k-Q_k}{2}.
\]
Place all vectors with sign $+1$ first in their original order,
followed by those with sign $-1$ in reverse order
(Figure~\ref{fig:chobanyan}). The signs determine the order only.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  box/.style={inner sep=0pt,minimum width=35pt,minimum height=19pt,
              draw=black!65,line width=.5pt},
  plusvec/.style={box,draw=figink,fill=figink!11},
  minusvec/.style={box,fill=white},
  groupbrace/.style={decorate,decoration={brace,mirror,amplitude=4pt},line width=.55pt}]
  \node[anchor=east] at (-28,16) {$\varepsilon_i$};
  \node[anchor=east] at (-28,0) {Given order};
  \node[anchor=east] at (-28,-58) {New order};
  \foreach \i/\j/\type/\sg in {0/1/plusvec/+,1/2/minusvec/-,2/3/plusvec/+,3/4/minusvec/-,
                               4/5/minusvec/-,5/6/plusvec/+,6/7/minusvec/-,7/8/plusvec/+}{
    \node[\type] at (44*\i,0) {$a_{\j}$};
    \node at (44*\i,16) {$\sg$};
  }
  \draw[figink,thick,densely dashed] (198,22)--(198,-13);
  \node[above,inner sep=1pt,text=figink] at (198,24) {$k=5$};
  \foreach \i/\j/\type in {0/1/plusvec,1/3/plusvec,2/6/plusvec,3/8/plusvec,
                           4/7/minusvec,5/5/minusvec,6/4/minusvec,7/2/minusvec}
    \node[\type] at (44*\i,-58) {$a_{\j}$};
  \draw[figink] (-17.5,-43) -- (149.5,-43);
  \draw[black!65] (158.5,-43) -- (325.5,-43);
  \node[text=figink] at (66,-34) {Sign $+1$, in order};
  \node at (242,-34) {Sign $-1$, in reverse order};
  \draw[groupbrace,figink] (-17.5,-72) -- (61.5,-72);
  \draw[groupbrace] (202.5,-72) -- (325.5,-72);
  \node[below,text=figink] at (22,-78) {$(P_5+Q_5)/2$};
  \node[below] at (264,-78) {$(P_5-Q_5)/2$};
\end{tikzpicture}
\caption{Chobanyan's rearrangement at $k=5$. The braces identify the
five vectors to the left of the cut. In the new order the first two
vectors sum to $(P_5+Q_5)/2$ and the first five sum to $-(P_5-Q_5)/2$.}
\label{fig:chobanyan}
\end{figure}

A prefix ending in the first group has sum $(P_k+Q_k)/2$ for some
$k$. For a prefix ending in the second group, the remaining suffix
consists of exactly the vectors with sign $-1$ among $a_1,\ldots,a_k$
for some $k$. Since $P_n=0$, this prefix has sum $-(P_k-Q_k)/2$.
In either case its norm is at most $(R+D)/2$. By minimality,
$R\le(R+D)/2$, so $R\le D$.

Applying this argument to Theorem~\ref{thm:main} recovers the
Steinitz bound of Peng and Wu~\cite[Corollary~2]{PW} for the cube.

\begin{consequence}[Peng--Wu]\label{cor:steinitz}
If $a_1,\ldots,a_n\in\R^d$ satisfy $\|a_i\|_\infty\le1$ for all $i$
and $\sum_{i=1}^n a_i=0$, then there is a permutation $\pi$ of
$\{1,\ldots,n\}$ such that
\[
    \max_{1\le t\le n}\left\|\sum_{i=1}^t a_{\pi(i)}\right\|_\infty
                 \le C\sqrt d ,
\]
where $C$ is the constant in Theorem~\ref{thm:main}.
\end{consequence}

\clearpage
\subsection{Proof overview}\label{sec:overview}

We first explain how to choose the signs in Theorem~\ref{thm:main}
by playing a two-player game. We then reduce the game to predicting
a single coordinate at a single, unknown time. The main difficulty
is to bound the total gain from improving this prediction over many rounds.

\paragraph{The shifted-sign game.}
We use the two-player game of Shah~\cite[\S3.1]{Sha}, which builds on the
adaptive-shift argument of OpenAI~\cite[Proposition~2.1]{OAI}.
Both players know the sequence $a_1,\ldots,a_n\in[-1,1]^d$ in advance.
The game starts at $x_0=0$. In each round $i=1,\ldots,n$,
the players move in the following order.
\begin{enumerate}
\item The first player chooses a number $u_i\in[-2,2]$, called the
\emph{center}. This choice may depend on all the earlier replies
$\sigma_1,\ldots,\sigma_{i-1}$.
\item The second player sees $u_i$ and replies with a sign
$\sigma_i\in\{-1,1\}$. The new position is
\[
                   x_i=x_{i-1}+(\sigma_i-u_i)a_i .
\]
\end{enumerate}
The score is $\max_{0\le t\le n}\|x_t\|_\infty$. The first player
wants to minimize this score and the second wants to maximize it.
A strategy for the first player specifies a center for every possible
history of replies. We will prove that there is a strategy that keeps
the score at most $C\sqrt d$ for \emph{every} sequence of replies.

\paragraph{How does this give a signing?}
Fix such a strategy for the first player. The second player still
chooses the replies $\sigma_i$, and the coefficient of $a_i$ is
$\sigma_i-u_i$, which need not be a sign. Shah's idea~\cite[\S3.2]{Sha}
is to choose a distribution $\mathcal D$ on reply sequences so that
the \emph{average} coefficient of each $a_i$ is a sign $\varepsilon_i$.

For example, if $u_1=1/2$, the two possible coefficients are $-3/2$
and $1/2$. Giving them probabilities $3/4$ and $1/4$ makes their mean
$-1$. Thus the average move is $-a_1$ (Figure~\ref{fig:game}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
  \draw[black!60,-{Stealth[length=4pt]}] (-30,0)--(334,0) node[right] {$s$};
  \draw[figink,line width=1.1pt] (0,0)--(300,0);
  \foreach \x/\lab in {0/{-3/2},75/{-1},225/{0},300/{1/2}} {
    \node[below=4pt] at (\x,0) {$\lab$};
  }
  \foreach \x/\rep/\prob in {0/{-1}/{3/4},300/{+1}/{1/4}} {
    \fill[figink] (\x,0) circle (3.4pt);
    \node[text=figink,above=4pt] at (\x,0) {$\sigma_i=\rep$};
    \node[text=figink,above=18pt] at (\x,0) {probability $\prob$};
  }
  \fill (75,4.5)--(79.5,0)--(75,-4.5)--(70.5,0)--cycle;
  \node[above=5pt] at (75,0) {mean};
  \draw[black,fill=white,line width=.8pt] (225,0) circle (3.2pt);
  \node[above=5pt] at (225,0) {start};
\end{tikzpicture}
\caption{A round with center $u_i=1/2$. A point at $s$ represents
$x_{i-1}+s a_i$. The two replies give an average position of
$x_{i-1}-a_i$ under the probabilities shown.}
\label{fig:game}
\end{figure}

In later rounds the center depends on the earlier replies.
We need a single sign for $a_i$, so we average the centers over
all histories before choosing that sign.

We build $\mathcal D$ one round at a time, starting with the empty
history. Suppose we have fixed the distribution $\mathcal D_{i-1}$
of the first $i-1$ replies. The strategy specifies $u_i$ for each
history, so we can compute $\bar u_i=\E_{\mathcal D_{i-1}}u_i$.
Choose $\varepsilon_i=-1$ if $\bar u_i\ge0$ and $+1$ otherwise.
Since $\bar u_i\in[-2,2]$, this puts $\bar u_i+\varepsilon_i$ in $[-1,1]$.

A reply that is $+1$ with probability $p$ and $-1$ otherwise has
mean $2p-1$. At every history we use $p=(1+\bar u_i+\varepsilon_i)/2$,
so the mean of $\sigma_i-u_i$ over all plays is $\varepsilon_i$.
This defines $\mathcal D_i$ without changing any earlier averages.
Thus for $\mathcal D=\mathcal D_n$ and every $t$,
\[
 \E_{\mathcal D} x_t
 =\sum_{i=1}^t\bigl(\E_{\mathcal D}\sigma_i-\bar u_i\bigr)a_i
 =\sum_{i=1}^t\varepsilon_i a_i .
\]
Every play stays in $[-C\sqrt d,C\sqrt d]^d$, so its average does too.
The same signs therefore work for every prefix, proving Theorem~\ref{thm:main}.

\clearpage
\noindent\textbf{How can we control every prefix at once?}
To witness a large score, the second player need only point to a
time $\tau$, a coordinate $j$ and a sign. Writing $e_j$ for the $j$th
coordinate vector, we have
\[
 \max_{0\le t\le n}\|x_t\|_\infty
 =\max_{\substack{0\le\tau\le n\\ B\in\{\pm e_1,\ldots,\pm e_d\}}}
       \langle x_\tau,B\rangle .
\]
Choose $\tau,j$ maximizing $|(x_\tau)_j|$ and the sign of $B$ to
make the pairing nonnegative. The second player can choose this
witness $(\tau,B)$ \emph{after} seeing the whole play.

Think of a strategy for the first player as a table $U$. For each
possible history $h=(\sigma_1,\ldots,\sigma_{i-1})$ it lists a center
$u_i(h)\in[-2,2]$. Once we fix all the replies and the witness,
the triple $w=(\sigma,\tau,B)$ tells us exactly which entries to read.
The payoff
\[
 g(U,w)=\sum_{i=1}^{\tau}
       \bigl(\sigma_i-u_i(\sigma_1,\ldots,\sigma_{i-1})\bigr)
       \langle a_i,B\rangle
\]
is affine in $U$. Since all replies are allowed, the worst score is $\max_w g(U,w)$.

Now let the second player choose a distribution $\pi$ on triples.
For fixed $U$, an average cannot exceed the maximum, and $\pi$ can
put all its mass on a maximizing triple. The tables form a box and the
distributions a simplex. Both are compact and convex, and the
expectation is affine in each argument. Sion's minimax
theorem~\cite[Theorem~3.4]{Sio} gives
\[
 \min_U\max_w g(U,w)
 =\min_U\max_\pi \E_\pi g(U,w)
 =\max_\pi\min_U \E_\pi g(U,w).
\]
On the left we need one strategy that works for every play.
On the right we may design a different strategy for each $\pi$ and
bound only its expected payoff. We chose $\mathcal D$ ourselves to
extract signs. Here we must handle \emph{every} $\pi$. We know this
law but see the replies only as they arrive. The witness stays hidden
and may depend on all $n$ replies.

\paragraph{What does a reply reveal?}
Fix $\pi$. Round $i$ contributes $(\sigma_i-u_i)X_i$ to the payoff,
where $X_i=\langle a_i,B\rangle$ if $i\le\tau$ and $X_i=0$ otherwise.
The reply $\sigma_i$ may tell us which signed coordinate is being
tested or whether round $i$ belongs to the chosen prefix.

Let $\mathcal F_i$ record the first $i$ replies. Our predictions
just before and just after reply $i$ are the conditional means
\[
 m_i=\E_\pi[X_i\mid\mathcal F_{i-1}],\qquad
 Z_i=\E_\pi[X_i\mid\mathcal F_i].
\]
Write $\nu_i=\E_\pi|m_i|$ and $\mu_i=\E_\pi|Z_i|$ for their expected magnitudes.

For example, take $n=d=1$, $a_1=1$ and $\tau=1$. Suppose $\sigma_1$
is a fair sign and $B=\sigma_1$. Before the reply our prediction of
$X_1$ is zero. After the reply we know $X_1$ exactly. Thus $\nu_1=0$
and $\mu_1=1$, and every choice of $u_1$ gives
$\E_\pi[(\sigma_1-u_1)X_1]=1$.

For fixed $\pi$, changing one entry of $U$ leaves the probabilities
of all histories unchanged. We can therefore minimize the expected
payoff one entry at a time. Given the past, the term $-u_i X_i$
has conditional mean $-u_i m_i$. Its minimum over $[-2,2]$ is
$-2|m_i|$, attained at $u_i=2\sgn(m_i)$. Thus $\E_\pi[u_i X_i]=2\nu_i$.
Since $\sigma_i$ is known at time $i$ and has magnitude one,
\[
 \E_\pi[\sigma_iX_i]=\E_\pi[\sigma_i Z_i]\le\mu_i,
 \qquad
 \E_\pi[(\sigma_i-u_i)X_i]\le\mu_i-2\nu_i .
\]
Thus only rounds with $\mu_i>2\nu_i$ can contribute positively in
expectation. Theorem~\ref{thm:signed} bounds the sum of $\mu_i$ over
these rounds by $C\sqrt d$ for every $\pi$. Minimax now gives one
strategy that keeps every prefix of every play within this bound.

\clearpage

\noindent\textbf{From a long sequence to short lists.}
Keep just the rounds with $\mu_i>2\nu_i$. There can still be many
of them. Appendix~\ref{sec:appendix} groups their vectors into short
lists. Each list covers an interval of times, divided into cells.
At each stage we follow the cell containing $\tau$, as shown in
Figure~\ref{fig:overview}(a).

Each list gives a smaller game. We again keep a running sum of shifted
inputs, but now we have an extra move at certain points called
\emph{cuts}. If the only quantities we need to preserve are scalar
products with directions in a space $S$, we can add a vector in
$S^\perp$ to the sum. The appendix chooses these spaces and bounds
the error from dropping directions in which the predictions vary little.

The ranks $\dim S_i$ along the path sum to at most $d$. A cost of
$\sqrt{\dim S_i}$ per visit could add up to $d$ over $d$ visits
of rank one. A cost of $\dim S_i/\sqrt d$ would sum to at most $\sqrt d$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  strip/.style={draw=black!60,line width=.5pt,fill=white},
  chosen/.style={fill=figink!18,draw=figink,line width=.75pt},
  arrow/.style={-{Stealth[length=4pt,width=3.6pt]},draw=figink,line width=.55pt}]
  \node[font=\small\bfseries] at (100,26) {(a) Follow the hidden prefix};
  \node[font=\small\bfseries] at (338,26) {(b) Solve a short list};
  \draw[black!30] (216,32) -- (216,-101);
  \node[anchor=east] at (20,0) {$S_1$};
  \node[anchor=east] at (20,-33) {$S_2$};
  \node[anchor=east] at (20,-66) {$S_3$};
  \draw[strip] (26,-6) rectangle (201,6);
  \draw[black!60] (49,-6)--(49,6) (182,-6)--(182,6);
  \draw[chosen] (68,-6) rectangle (162,6);
  \draw[strip] (68,-39) rectangle (162,-27);
  \draw[chosen] (98,-39) rectangle (143,-27);
  \draw[strip] (98,-72) rectangle (143,-60);
  \draw[chosen] (114,-72) rectangle (130,-60);
  \foreach \x/\y in {68/-6,162/-6,98/-39,143/-39}
    \draw[black!40] (\x,\y)--++(0,-21);
  \draw[figink,densely dashed,thick] (122,10)--(122,-77);
  \node[anchor=west,inner sep=0pt,text=figink] at (126,12) {$\tau$};
  \node at (113,-92) {$\sum_i \dim S_i\le d$};
  \foreach \name/\y in {Mark/0,Recurse/-33,Fill in/-66}
    \node[anchor=east] at (277,\y) {\name};
  \foreach \yy in {0,-66}{
    \foreach \k in {0,...,11}
      \draw[black!75,fill=white] ({286+\k*14},\yy) circle (3.1pt);
    \foreach \x in {335,391}
      \draw[black!65] (\x,{\yy+8})--(\x,{\yy-8});
  }
  \draw[black!45,line width=.5pt] (330,-33)--(396,-33);
  \foreach \x/\z in {300/330,356/352,384/374,426/396}{
    \draw[arrow,shorten <=5pt,shorten >=5pt] (\x,0)--(\z,-33);
    \draw[arrow,shorten <=5pt,shorten >=5pt] (\z,-33)--(\x,-66);
    \filldraw[figink] (\x,0) circle (3.2pt);
    \filldraw[figink] (\z,-33) circle (3.2pt);
    \filldraw[figink] (\x,-66) circle (3.2pt);
  }
  \node at (363,-92) {$y=y_0+Y$};
\end{tikzpicture}
\caption{The shaded cells contain the hidden prefix endpoint $\tau$.
On a short list, bars separate segments. The marked inputs (solid dots)
retain their order at the next scale. Their solution $y_0$ guides the
choice of the local state $Y$.}
\label{fig:overview}
\end{figure}

\paragraph{What must a short list achieve?}
By~\eqref{eq:bill}, to bound the sum of $\mu_i$ over the retained
rounds it suffices to control one scalar product per visit. We pair
the running sum at the cut with the conditional mean of $B$ at that
time. But we must begin making decisions \emph{before} we know this mean.

Our initial prediction is the mean of $B$ under its current law $p$.
We use $p$ and the largest probability seen so far for each coordinate
to change coordinates. Call the transformed running sum $y$ the
\emph{state}. To understand the three tests on $y$ in
Proposition~\ref{prop:root}, consider a value of $B$ whose probability
changes from $v$ to $w$.

\begin{enumerate}
\item A linear test controls the scalar product with the initial prediction.
\item For small changes we use the cost $(w-v)^2/(w+v)$, taken to be
zero if $v=w=0$.
Cauchy--Schwarz pairs this cost with a weighted sum of squares of
the coordinates of $y$. This gives the quadratic test.
\item If $w$ is much larger than $v$, the cost is comparable to $w$.
A uniform bound on each coordinate then controls the contribution
of such jumps.
\end{enumerate}
Beyond the rank, we must account for changes in the prediction and
the directions we keep at each cut. A potential pays for these costs
through its expected decrease. Proposition~\ref{prop:post-budget}
sums the estimates along the path, giving Theorem~\ref{thm:signed}.

\clearpage
\noindent\textbf{Building a state that passes the tests.}
In the recursive problem the space can change at a cut. We must
preserve the projection onto an incoming space $S$ before the test
and onto an outgoing space $S^+$ after it. The rank of this pair is
$\varrho=\dim S+\dim S^+$. Choose a threshold $r$ and end a segment
at each cut of rank at most $r$. We would like to solve each segment
separately, leaving almost no error at its end. Some inputs make this
last requirement too costly.
Proposition~\ref{prop:segments} lets us mark these inputs in advance,
at most $r^{1.2}$ per complete segment.

We solve for the marked inputs in order by induction at a smaller
scale. With many segments the combined list of marks may still be
long. Proposition~\ref{prop:return} uses the decomposition again to
extend the induction hypothesis to lists of arbitrary length.

The recursive state $y_0$ tells us which coordinates are already
close to their limits. We then fill in the remaining inputs with a
local state $Y$, giving $y=y_0+Y$ as in Figure~\ref{fig:overview}(b).
To do this in order, we represent the current state as the conditional
mean of a random vector with controlled measurements. We move this
vector along the next input and average back. At a cut,
Lemma~\ref{lem:ref-law} gives a joint distribution for the incoming
and outgoing samples so that a single state can match the required
projections of both.

\paragraph{Why the losses do not accumulate.}
If $\varrho\le r$, only the recursive state is tested. If
$\varrho>r^{1000}$, it leaves room for the local state. In between,
we may have to pay for both. A constant loss at each level of the
induction would destroy the bound.

The way out is to use many thresholds. We average complete plays for
$r=2^j$ with weights proportional to $1/j$. Fix a positive rank
$\varrho$. The difficult range $r<\varrho\le r^{1000}$ corresponds to
\[
            \frac{\log_2\varrho}{1000}\le j<\log_2\varrho .
\]
The sum of $1/j$ over this interval is bounded, while its sum over
all allowed indices grows with the scale. Thus each test gives little
weight to the thresholds that are difficult for it. The high-rank
errors form a geometric sum. By convexity, the loss at level $k$ below
the root is only $1+O(k^{-2})$ (Section~\ref{sec:one-rank}).
The product of these factors is bounded independently of the depth.

\subsection{Comparison with Shah and Peng--Wu}

Shah~\cite[\S3 and Appendices A--D]{Sha} compares convex costs over
a block of inputs in the shifted-sign game. He projects away one
direction to induct on dimension. A correction at the block boundary
decreases the Lipschitz constant of the cost for the remaining suffix.
We use minimax to follow one hidden prefix. The conditional law of
its signed coordinate determines how much error we can afford at
each cut.

Peng and Wu~\cite[\S\S3 and 12--14]{PW} also follow a random signed
coordinate. They combine the rank lost, the drop of a potential for
nested subspaces and the change in the conditional law in a single
game. We adapt their minimization of a weighted inverse trace over
diagonal corrections. Several terms now share the same weights, so
we must control how the optimizers move (Section~\ref{sec:prices}).
Peng and Wu can assign vectors to intervals so that both halves of
an earlier split are present at the next cut. Our marked vectors must keep
their prescribed positions. The recursive and local solutions must
therefore satisfy the constraints together at every intervening cut.

This difference also affects the probabilistic construction. Peng
and Wu~\cite[\S4.1]{PW} couple three stationary walks so that their
moves add up to a signed input. In our setting we must match two
prescribed projections while controlling the same measurements.
The conditional mean estimate in Lemma~\ref{lem:ref-law} bounds the
cost of imposing these projections.

\clearpage
\setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{The signing game}\label{sec:game}
Fix $a_1,\ldots,a_n\in[-1,1]^d$ as in Theorem~\ref{thm:main}. On a
finite probability space with filtration $(\mathcal F_i)_{i=0}^n$, let $B$ take values in
$\{\pm e_j:1\le j\le d\}$ and let $\tau\in\{0,\ldots,n\}$. Either variable
may remain hidden, and $\tau$ need not be a stopping time. Discard
null outcomes. Put
\[
 Z_i=\E[\langle a_i,B\rangle\ind_{\{\tau\ge i\}}\mid\mathcal F_i],
 \qquad \mu_i=\E|Z_i|,\qquad
 \nu_i=\E|\E[Z_i\mid\mathcal F_{i-1}]|.
\]
The observation can only improve the prediction, so $\mu_i\ge\nu_i$.
The key estimate concerns the steps at which the score more than doubles.

\begin{theorem}[Signed estimate]\label{thm:signed}
For some absolute constant $C$, uniformly over all such lists and experiments,
\begin{equation}\label{eq:signed}
 \sum_i(\mu_i-2\nu_i)_+
 \ \le\ \sum_{i:\,\mu_i>2\nu_i}\mu_i\ \le\ C\sqrt d .
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:signed}]
At each node of a binary tree choose $u_i=u_i(\sigma_{<i})\in[-2,2]$
before the adversary chooses $\sigma_i=\pm1$. By minimax~\cite[Theorem~3.4]{Sio},
\[
 \min_{(u_i)}\max_{\sigma,B,\tau}
 \sum_{i\le\tau}(\sigma_i-u_i)\langle a_i,B\rangle
 =\max_\pi\sum_i\big(\E_\pi[\sigma_i Z_i]-2\nu_i\big)
 \le C\sqrt d .
\]
Here $\pi$ ranges over joint laws of $(\sigma,B,\tau)$ and
$\mathcal F_i$ is generated by the first $i$ replies. Strategies form
a box. For fixed $\pi$, minimizing the linear cost at each node gives
the term $-2\nu_i$ after summing over the nodes at level $i$. For the
inequality use $\E_\pi[\sigma_i Z_i]\le\mu_i$ and \eqref{eq:signed}.

For each play, maximizing over $B$ and $\tau$ gives the game score
$\max_{0\le t\le n}\|x_t\|_\infty$. Thus a minimizing strategy keeps
every play in $[-C\sqrt d,C\sqrt d]^d$. Shah's sign-extraction
argument~\cite[\S3.2]{Sha}, with starting point $0$ and centers $-u_i$
in his convention, gives the required signing of the $a_i$.
\end{proof}

\subsection{One list problem}\label{sec:route}
We use the same rules at the root and at every smaller scale.
An instance with parameters $(N,g,c_*)$ has at most $N^{4g}$
operations on a finite filtered probability space with a specified
full-support law. Inputs and spaces are fixed. The state $y$ starts
at zero.
\begin{itemize}
\item An insertion adds $\xi_i\bar a_i$ with
$\xi_i=\theta_i s_i-\beta_i$, where $|s_i|\le1$ is observed and
$\beta_i$ is predictable, chosen just before that observation.
\item At a pair $(S,S^+)$ add a vector in $S^\perp$, test the state,
then add a vector in $(S^+)^\perp$. Both changes use the same
current information. Test zero at a zero pair.
\item At the endpoint add a vector in $S_*^\perp$.
All spaces have dimension at most $N$. Each coefficient and each
change has mean zero conditional on the initial field.
\end{itemize}
Require norm $\le N^{2.5}$ at tests, after changes and at the
endpoint. For $n$ insertions and $l$ pairs, the sum of deterministic
bounds on individual change lengths must be at most
\begin{equation}\label{eq:short-move}
             N^{10}\big(n+1+\sqrt{(n+1)(l+1)}\big).
\end{equation}
Normally $\theta_i=1$ and $|\beta_i|\le c_*$. If endpoint norm
$\le N^{-10g}$ is requested, allow deterministic fractions and errors,
common to all initial atoms, satisfying
\begin{equation}\label{eq:short-coeff}
 \begin{gathered}
  0\le\theta_i\le1,\quad\epsilon_i\ge0,\quad
  |\xi_i|\le N,\quad |\beta_i|\le c_*\theta_i+\epsilon_i,\qquad
  \sum_i(1-\theta_i+\epsilon_i)\le N^7 .
 \end{gathered}
\end{equation}
A profile designates a class of initial atoms. When profiles are
specified the movement bound applies separately on each class.

\subsection{The three tests}\label{sec:finite}
Let $0\preceq D\preceq dI$, $\|z\|\le d$, and let $F$ be a contraction
with $d$ rows $f_j^\top$. Write
\[
 \beta=.99,\quad H=D+zz^\top,\quad D_0=\beta H(I+H)^{\beta-1}.
\]
Fix a sufficiently small absolute $a_0>0$. Assume
$f_j^\top D_0 f_j\le a_0$. For a subspace $S$ define
\begin{equation}\label{eq:root-cost}
 \begin{aligned}
 E_l&=I-(I+d^{100}P_S+F^\top\diag(l)F)^{-1},\\
 \mathcal D(S)&=\max_{l\ge0}\big\{\tr(E_lD_0)-2a_0\textstyle\sum_j l_j\big\},
 \qquad K_S=1+\dim S+\mathcal D(S).
 \end{aligned}
\end{equation}
The maximum exists since $0\preceq E_l\preceq I$. It is nonnegative
by $l=0$ and vanishes for $S=0$ by $E_l\preceq F^\top\diag(l)F$ in
that case. Put
\[
 h_0(s)=1+\sum_{j\ge0}(1+j)^3\frac{s}{s+2^j}
          \asymp (1+\log(1+s))^4 .
\]
Splitting at $2^j=s$ gives the comparison. Each summand is operator
monotone and concave by inversion.

\begin{proposition}[Three bounds on a short list]\label{prop:root}
Use Section~\ref{sec:route} with $(N,g,c_*)=(d,10^9,1.6)$,
one profile, identical spaces $S=S^+$ at each pair, and inputs
$\|\bar a_i\|\le1$, $\|F\bar a_i\|_\infty\le d^{-1/3}$.
For sufficiently large $d$ there is a play obeying all the rules
there with the following bounds at every cut
\begin{equation}\label{eq:post-three}
 |z^\top y|\le M K_S,\qquad
 y^\top h_0(D)y\le M^2 K_S,\qquad
 \|Fy\|_\infty\le M ,
\end{equation}
where $M$ is an absolute constant.
\end{proposition}

\section{From the three tests to all prefixes}\label{sec:posterior}
Retain only inputs with $\mu_i>2\nu_i$, keeping the fields there
and counting retained inputs up to $\tau$. This preserves $\mu_i$ and
can only decrease $\nu_i$. Write $P=\sum_i\mu_i$ on this list.
For $c=1.7$ every retained input has $\mu_i-c\nu_i\ge .15\mu_i$.
We will charge this gain to the tests of Proposition~\ref{prop:root}.

\subsection{The path of the hidden prefix}\label{sec:path}
Use Appendix~\ref{sec:appendix} with clock parameter $D_{\rm clk}=4d$.
After each prefix disclose whether the test ends there, revealing
and deleting its label if so. Use the sign of the conditional
pairing with the remaining label as the observation $s_i$ in
Section~\ref{sec:route}. Section~\ref{sec:widths-and-the-clock}
explains why these disclosures preserve both prediction scores.

The appendix groups insertions into short lists. Each list covers
an interval partitioned into cells. Following the cell containing
the deletion through successive lists gives
a random path of at most $d$ visits to lists. Each visit has a parent field
$\mathcal H_i$ and a fuller observation $\mathcal O_i$ at its test. Parent fields
increase. Write $p,p'$ for the laws of $B$ at the current and next parents and
$q^\circ$ for its law at the full observation. The observation, including its parent,
can be estimated from $\mathcal H_{i+2}$ with error at most $2(4d)^{-40}$ by
Lemma~\ref{lem:app-delay}. Pad stopped paths by full information. At a parent put
\[
 p_j=p_{j,+}+p_{j,-},\quad
 u_j=1+d\max_{\text{parents so far}}p_j,\quad x_j=d(p_{j,+}-p_{j,-}).
\]
The parent specifies a positive semidefinite matrix $G$ from \eqref{eq:app-penalty},
including the penalty for the current high space $U_b^\perp$. It increases along the
path. We may choose a diagonal $J$ at the parent, with
\[
 I\preceq J\preceq (4d)^{1200}I,\qquad
 \tr J\le d\omega,\qquad 1\le\omega\le 300d.
\]
Put $C=(G+J)^{-1/2}$. At a visited cell with space $T_e$ take $S=CT_e$.
Lemma~\ref{lem:app-spaces} gives
\begin{equation}\label{eq:path}
 \sum_i\dim S_i\le d,\qquad
 C\Delta G C\succeq d^{500}P_S,\qquad
 \|P_{U_b^\perp}C\|\le(4d)^{-3000}.
\end{equation}
Here $P_S$ denotes orthogonal projection and $\Delta G$ includes the current cell
penalty, also at the last step. Unused tests can take $S=0$. The list data are fixed
before its decisions. At a cell consisting of a single disclosed deletion, the width
can only drop, so the same space works before and after the test.

For each assigned input $a_i$, the short list uses the vector $\bar a_i$
and returns the state $Y$ given by
\begin{equation}\label{eq:io}
 \bar a_i=\frac{C^{-1}a_i}{2\sqrt{d\omega}},\qquad
 Y=2\sqrt{d\omega}\,P_{U_b}Cy .
\end{equation}
Then $\|\bar a_i\|\le1$ by Lemma~\ref{lem:app-spaces}. The two maps compose to
$P_{U_b}$, and changes return in $U_b\cap T_e^\perp$. For the terminal space take
$CP_{U_b}$ applied to the span of the possible live vectors at the endpoint. The
return map has norm at most $2\sqrt{300}\,d$ and preserves centering
under the law \eqref{eq:clock-34}. Thus the returned states have norm
at most $2\sqrt{300}\,d^{3.5}\le(4d)^4$. Use endpoint accuracy on
long blocks. For large $d$ these plays meet
Section~\ref{sec:payment-on-the-short-lists} and \eqref{eq:clock-40}
with
\[
 J_0=1000,\qquad G_0=10^9,\qquad \sigma=1-1/J_0,\qquad \zeta=1/40.
\]
Indeed $\sigma c-2\zeta\ge1.6$,
$(4d)^{3G_0}\le d^{4G_0}$ and
$2\sqrt{300}\,d^{1-10G_0}\le(4d)^{-6G_0}$.
Use a uniform signed prior at null visits.

Write $\bar b(q)_j=q_{j,+}-q_{j,-}$. In
Proposition~\ref{prop:app-return} take $\mu_i^+=\mu_i$,
$\mu_i^-=\nu_i$. There is no final test in the
original experiment, so \eqref{eq:app-cube} retains every gain.
Since $.15\sigma>1/8$ we obtain
\begin{equation}\label{eq:bill}
 \frac{P}{8}\ \le\
 \E_{\rm path}
       \sum_i 2\sqrt{d\omega_i}|\bar b(q_i^\circ)^\top C_i y_i|
 +O(d^{-3}).
\end{equation}
Indeed the tested state is known at the full observation.
Dropping $P_{U_b}$ in \eqref{eq:io} costs $O(d^{-100})$ in total
by \eqref{eq:path}. The next calculation selects a parent metric
for which the three bounds \eqref{eq:post-three} control,
respectively, the current prediction, its small changes, and jumps.

\subsection{Choosing the metric}
For $v\ge1$ put
\[
 L(v)=(1+\tfrac1{2000}\log v)^2,\qquad
 w(v)=v/L(v),\qquad \Lambda(v)=v^{1/4},\qquad R(v)=w(v)\Lambda(v).
\]
A subscript $j$ means evaluation at $u_j$. In particular
$L(v)\le v^{.001}$ and $\int_1^\infty dv/(vL(v))<\infty$.
Use $W=\operatorname{diag}(w_j)$ and $\mathcal R=\operatorname{diag}(R_j)$.
For $q\ge0$ define
\[
 M_1=G+W+\operatorname{diag}(L_j^2q_j),\; C=M_1^{-1/2},\quad
 F=\operatorname{diag}(L_j)C,\quad
 D=C\mathcal R C,\; z=Cx,\; H=D+zz^\top .
\]
With the same $a_0$ choose a minimizer in
\begin{equation*}
 \mathcal V(G,u,x)=\min_{q\ge0}
 \left\{a_0\sum_jq_j+\operatorname{tr}\big((I+H)^\beta-I\big)\right\}.
\end{equation*}
Existence follows from coercivity. All choices are made at the parent.

\begin{lemma}[The diagonal metric]\label{lem:post-metric}
For a sufficiently large absolute $C_0$ put
$\omega=C_0(1+d^{-1}\sum_j w_j)$. Then
\[
 \mathcal V,\ \operatorname{tr}(M_1-G)\le d\omega,\qquad
 1\le\omega\le300d
\]
for large $d$. The root data satisfy the norm conditions above. With
$D_0=\beta H(I+H)^{\beta-1}$ and $\xi$ the derivative in $x$ at fixed
minimizing $q$, one has
\begin{equation}\label{eq:post-kkt}
 f_j^\top D_0 f_j\le a_0\quad\text{with equality if }q_j>0,
 \qquad |\xi_j|\le 2\sqrt{\beta a_0}/L_j .
\end{equation}
The derivative bound holds for arbitrary $x$.
\end{lemma}

\begin{proof}
Since $C^2\preceq W^{-1}$, $F$ is a contraction,
$\|D\|\le\max_j\Lambda_j$ and $\|z\|\le\|x\|_1\le d$.
For $r=\beta$ or $.995$, apply scalar Jensen on the diagonal of
$Y^\top C^2Y$, where $Y=[\mathcal R^{1/2},x]$. Its nonzero eigenvalues
are those of $H$, so
\[
 \operatorname{tr}H^r\le\sum_j\Lambda_j^r+(x^\top C^2x)^r
 \le\sum_j\big(\Lambda_j^r+(u_jL_j)^r\big)\lesssim\sum_j w_j .
\]
Taking $q=0$ bounds the minimum. Differentiating the trace on the same
Gram matrix, using $\partial_{q_j} C^2=-L_j^2 C^2e_je_j^\top C^2$,
gives $-f_j^\top D_0f_j$. This proves the first part of
\eqref{eq:post-kkt}. For the second use
$\xi=2\beta C(I+H)^{\beta-1}z$ and
\[
 (I+H)^{\beta-1}zz^\top(I+H)^{\beta-1}\preceq D_0/\beta .
\]
To bound the diagonal added to the metric, take $r=.995$ and $g_j=Ce_j$.
When $q_j>0$, Jensen gives
\[
 a_0/L_j^2=g_j^\top D_0g_j
 \le\beta\, w_j^{\beta/r-1}(g_j^\top H^r g_j)^{\beta/r}.
\]
Thus $g_j^\top H^r g_j\gtrsim1$ since $w_j^{1-\beta/r}\ge L_j^2$.
Multiplying by $L_j^2q_j$ and summing costs at most a constant times
$\operatorname{tr} H^r$, because $C\operatorname{diag}(L_j^2q_j)C\preceq I$.
Finally $w(1+d)=o(d)$.
\end{proof}

We use two consequences of the same contraction $A=W^{1/2}C$.
\begin{equation}\label{eq:post-two}
 C(I+H)^{\beta-1} C\preceq\operatorname{diag}\big(1/(u_jL_j)\big),
 \qquad h_0(D)\succeq c\, C\operatorname{diag}(u_j L_j)C .
\end{equation}
Indeed $D=A^\top\operatorname{diag}(\Lambda_j)A$. For an operator
concave function $h$ with $h(0)\ge0$,
Hansen--Pedersen's compression inequality~\cite[Corollary~2.3]{HP} gives
$h(D)\succeq A^\top\operatorname{diag}(h(\Lambda_j))A$.
Take first $h(s)=s^{1-\beta}$. Since $\Lambda_j^{1-\beta}\ge L_j^2$,
inversion and $I+H\succeq D$ give the first bound. For the second
take $h=h_0$ and use $h_0(\Lambda_j)\gtrsim L_j^2$.

\subsection{One increment}\label{sec:one-increment}

For probabilities $p,\tilde p$ on the signed coordinates use the cost
\[
 T(v,w)=\frac{(w-v)^2}{w+v},\qquad T(0,0)=0,\qquad
 \mathcal T_u(p,\tilde p)=
 \sum_{j,\sigma}\frac{T(p_{j,\sigma},\tilde p_{j,\sigma})}{L_j}.
\]
In its second argument $T$ is convex and $3$-Lipschitz.
Write $G'=G+\Delta G$, $u'_j=\max(u_j,1+dp'_j)$, and let
$\mathcal V'$ be the value at $(G',u',x')$.

\begin{lemma}[One change of posterior]\label{lem:post-increment}
If $C\Delta G C\succeq d^{500} P_S$, then
\begin{equation}\label{eq:post-increment}
 \mathcal V'-\mathcal V+\tfrac12\mathcal D(S)
 \le \xi^\top(x'-x)+
 C_1\left(d\mathcal T_u(p,p')+
 \sum_j\frac{R(u'_j)-R_j}{w(u'_j)}\right).
\end{equation}
\end{lemma}

\begin{proof}
Fix any $l\ge0$ in \eqref{eq:root-cost}. We will obtain the bound
with its trial value in place of $\mathcal D(S)$.

\emph{Changing the mean.}
For fixed $q$ the trace is convex in $x$, since up to a constant it is
the $2\beta$-th power of the Schatten $2\beta$-norm of
$[(I+D)^{1/2},Cx]$. Concavity of the trace power in $I+H$ bounds the
increase for $x\mapsto x+s$ by
\[
 \xi^\top s+\beta s^\top C(I+H)^{\beta-1}Cs .
\]
At fixed $G,u$, Danskin's theorem~\cite{Dan} and \eqref{eq:post-kkt}
give the Lipschitz bound $2\sqrt{\beta a_0}\sum_j |s_j|/L_j$ for the
minimum. Indeed coercivity confines all minimizers along the segment to
one compact set, and the derivative bound holds for every minimizer.

Write $x'-x=s+k$, assigning to $s$ the coordinates with $dp'_j\le2u_j$.
At $(G',u',x+s)$ try $q+l$ and write $\widetilde C$ for the resulting
inverse square root. The increase in $\mathcal R$ costs at most
$\sum_j(R(u'_j)-R_j)/w(u'_j)$ by the trace tangent and
$\widetilde C^2\preceq\operatorname{diag}(1/w(u'_j))$. Keep $\mathcal R$
fixed for the rest of this comparison. We have
\[
 C^{-1}\widetilde C^2 C^{-1}\preceq I-E_l,
\]
since $w,L$ increase and $C\Delta G C\succeq d^{100}P_S$.
By convexity in the column, average the two evaluations at $x$ and
$x+2s$. At $x$, the trace tangent on $Y^\top C^2Y$ gives a decrease
at least $\operatorname{tr}(E_lD_0)$. At $x+2s$ restore the larger
inverse $C^2$ for an upper bound and use \eqref{eq:post-two}.
After averaging, the linear term is $\xi^\top s$ and the remainder is
$O(\sum_j s_j^2/(u_jL_j))$.

Now add $k$ at the new \emph{minimum}, using the Lipschitz estimate.
Including the cost of subtracting $\xi^\top k$, this costs
$O(\sum_j |k_j|/L_j)$. Both remainders are $O(d\mathcal T_u(p,p'))$.
Indeed with $T_j=\sum_\sigma T(p_{j,\sigma},p'_{j,\sigma})$,
Cauchy--Schwarz gives $|x'_j-x_j|^2\le d^2(p_j+p'_j)T_j$ and
$T_j\ge T(p_j,p'_j)$. On the support of $k$ we have $p'_j>2p_j$,
so $|k_j|\lesssim dp'_j\lesssim dT_j$.
The trial paid $a_0\sum l_j$ and saved $\tfrac12\tr(E_lD_0)$.
Maximizing the net saving gives \eqref{eq:post-increment}.
\end{proof}

\subsection{The budget along a path}\label{sec:the-budget-along-a-path}

On the path of Section~\ref{sec:path} write $p_i$ for the
parent posterior, $q_i^\circ$ for the posterior at the full observation
and take expectation over the path. Pad stops with full information.
\begin{proposition}[Expected cost of the visited tests]\label{prop:post-budget}
At each parent take $C,\omega$ as above and use the input
$\bar a_j=C^{-1}a_j/(2\sqrt{d\omega})$ from \eqref{eq:io}.
These inputs obey the root conditions. For any states satisfying
\eqref{eq:post-three} at the visited cuts,
\begin{align}
 \mathbb E\sum_i\omega_i\left(K_{S_i}/d+
   \mathcal T_{u_i}(p_i,q_i^\circ)\right)&\lesssim1,
   \label{eq:post-path}\\
 \mathbb E\sum_i 2\sqrt{d\omega_i}\,
 \big|\bar b(q_i^\circ)^\top C_i y_i\big|&\lesssim M\sqrt d .
   \label{eq:post-pair}
\end{align}
\end{proposition}

\begin{proof}
The diagonal $M_1-G$ lies between $I$ and $(4d)^{1200}I$ by
Lemma~\ref{lem:post-metric}. Thus Lemma~\ref{lem:app-spaces} gives the cut hypothesis
in Lemma~\ref{lem:post-increment}, with $S=C T_e$, and the input
norm bound. Also $\|F\bar a_j\|_\infty\le
L(1+d)/(2\sqrt{\omega d})\le d^{-1/3}$ for large $d$.

\emph{Running maxima.}
Conditionally at any parent the sum over $j$ of the probabilities
of future crossings of level $v>1$ by $1+dp_j$ is at most
$\min(d,d/(v-1))$ by the martingale maximal inequality. Integrating
against $C_0w'(v)/d\le C_0/(dL(v))$ bounds the expected remaining
increase of $\omega$ by an absolute constant. Its initial value and
each individual increment are bounded since $w$ is $1$-Lipschitz and
$u'_j-u_j\le dp'_j$. Hence $\mathbb E\omega_{\rm end}^2\lesssim1$
by expanding the square and conditioning after the earlier increment
in each cross term.

\emph{Information.}
Normalize $\psi_0(1/d)=\psi_0'(1/d)=0$ and take
\[
 \psi_0''(s)=\frac{1}{sL(\max(1,ds))},\qquad
 \Psi_0(p)=\sum_{j,\sigma}\psi_0(p_{j,\sigma}).
\]
Extend continuously at zero. Below $1/d$ each summand is at most
$1/d$, and above it the derivative is bounded by the integral for $L$.
Thus $0\le\Psi_0\lesssim1$. For $v=p_{j,\sigma}>0$,
\[
 \psi_0(w)-\psi_0(v)-\psi_0'(v)(w-v)\gtrsim T(v,w)/L_j .
\]
For $w\le2v$ bound the curvature below by $c/(vL_j)$ on the segment.
For $w>2v$ integrate on $[v,3v/2]$. A zero conditional probability
stays zero almost surely. Consequently, for $m=1,2$,
\[
 \mathbb E\sum_i\omega_i\mathcal T_{u_i}(p_i,p_{i+m})
 \lesssim \mathbb E\sum_i\omega_i
 \big(\Psi_0(p_{i+m})-\Psi_0(p_i)\big)\lesssim1 .
\]
The linear terms have conditional mean zero. For the last bound
telescope along each residue class, using monotonicity of $\omega$.
The posterior given the guess of $\mathcal O_i$ together with $\mathcal H_i$
is the conditional expectation of $p_{i+2}$ given this information.
It differs from $q_i^\circ$ in expected $\ell_1$ distance by
$O((4d)^{-40})$ by \eqref{eq:clock-28}. Jensen and the Lipschitz bound for $T$
therefore give the same estimate for $q_i^\circ$, since
$\omega_i\le300d$ and there are $O(d)$ visits.

\emph{The cut term.}
Apply \eqref{eq:post-increment} with $p'=p_{i+1}$, multiply by
$\omega_i$ and sum. The linear terms again have mean zero. For
each $j$, the total numerator cost before weighting is at most
\[
 \int_1^{u_{j,\rm end}}\frac{R'(v)}{w(v)}\,dv
 \le \frac54\int_1^{u_{j,\rm end}}v^{-3/4}\,dv
 \lesssim w(u_{j,\rm end}).
\]
Thus the weighted sum over all $j$ is $O(d\omega_{\rm end}^2)$.
Also $\sum_i\omega_i(\mathcal V_i-\mathcal V_{i+1})
\le\omega_{\rm end}\max_i\mathcal V_i\le d\omega_{\rm end}^2$
by summation by parts. The visit and rank bounds now give
\eqref{eq:post-path}.

\emph{The readout.}
At one visit put $\mathcal T=\mathcal T_u(p,q^\circ)$.
Since $|w-v|\le\sqrt{2vT(v,w)}+T(v,w)$, Cauchy--Schwarz gives
\begin{align*}
 |\bar b(q^\circ)^\top C y|
 &\le |z^\top y|/d+
 \sqrt{2\mathcal T}\left(\sum_j p_jL_j(Cy)_j^2\right)^{1/2}
 +\mathcal T\|Fy\|_\infty\\
 &\lesssim M\big(K_S/d+\mathcal T\big).
\end{align*}
Use $dp_j\le u_j$, \eqref{eq:post-two} and \eqref{eq:post-three}
in the last step. As $\sqrt\omega\le\omega$, \eqref{eq:post-path}
proves \eqref{eq:post-pair}.
\end{proof}

\paragraph{Conclusion for the signed estimate.}
Apply Proposition~\ref{prop:root} with $J=M_1-G$ in \eqref{eq:io}.
The input and metric bounds follow from Lemma~\ref{lem:post-metric}
and \eqref{eq:post-kkt}. Use
\eqref{eq:post-pair} in \eqref{eq:bill}. For all sufficiently large
$d$ we obtain $P\lesssim M\sqrt d$. For $d$ below a fixed threshold
$d_0$, pad the $a_i$ with zeros to dimension $d_0$. This leaves both
prediction scores unchanged, so $P\lesssim M\sqrt{d_0}\lesssim M\sqrt d$.
This proves
Theorem~\ref{thm:signed}, subject only to
Proposition~\ref{prop:root}.

\paragraph{Conventions for the construction.}
All spaces are finite dimensional. Unsubscripted norms are Euclidean
or operator norms, $\|\cdot\|_{\rm HS}$ is the Hilbert--Schmidt norm,
$[A]^2=AA^\top$, and $P_S$ denotes orthogonal projection onto $S$.
The order on self-adjoint matrices is the positive semidefinite order.
Use natural logarithms unless a base is indicated. All implicit constants
are uniform over the levels, dimensions and histories. Letters used
for local parameters, in particular $G,J,q,p,D$, are reintroduced
where they occur. The proof is existential.


\section{The induction}\label{sec:close}

Here is the full argument for the multiplier in
Proposition~\ref{prop:root}. We use two facts about shorter lists.
First, a bound on lists of polynomial length extends to lists of
any length at the same scale. Second, on a polynomial list we can
settle most inputs locally and pass the others to a smaller scale.
The first fact is needed because even a sparse subset of the list
can be very long at the smaller scale. In symbols the step is
\[
 \text{short at }k-1
 \ \xRightarrow[\text{shortening}]{\text{Proposition~\ref{prop:return}}}\
 \text{arbitrary length at }k-1
 \ \xRightarrow[\text{local play}]{\text{Lemma~\ref{lem:split}}}\
 \text{short at }k .
\]
We give the induction first. The precise matrices in this family of
list problems are specified in Sections~\ref{sec:prices}
and~\ref{sec:scales}. Their construction and the proofs of the two
implications occupy the rest of the proof.

\subsection{What the induction controls}\label{sec:tasks}
We need simultaneous bounds for a family of linear tests. Write
$e=(w,b)$ for a label with vector part $w$ and row part $b$, and
$x(e)=Vw+F^\top b$ for its image. An additional vector $z$ may
be tested with either sign. A convex function $P_G$ of the label
increases with a positive semidefinite penalty $G$. A cut $S$
raises the penalty and hence the price by
$D_S(e)=P^S(e)-P_G(e)\ge0$. The two terms
\[
 D_S(e),\qquad P_G(e)-P_G(a)-P_G'(a)(e-a)
\]
pay for the cut and the change in the prediction, respectively.
They telescope together in expectation whenever $a$ is the
conditional mean of $e$ before the update and $G$ is already known.

Use $p=1.001$. Put $Q(u)=\sqrt{1+u^2}$, $Q_j(e)=Q(b_j)$ and
\[
 \psi''=Q^{-p},\qquad \psi(0)=\psi'(0)=0,\qquad
 \Psi(e)=\tfrac12\|w\|^2+\sum_j\psi(b_j).
\]
Write $E(a,e)=\Psi(e)-\Psi(a)-\Psi'(a)(e-a)$ and similarly $E_\psi$.
The local norm $\|\cdot\|_a$ uses the Hessian of $\Psi$. Its distance $d$
is Euclidean after replacing $b_j$ by $\int_0^{b_j} Q^{-p/2}$.

The vectors $a$ and $c$ are the prediction used on an initial atom
and a common prediction available on the whole list. The last two
terms in the following price allow them to differ.
\begin{equation}\label{pr:test}
 c_S(e)=\varrho+D_S(e)+P_G(e)-P_G(a)-P'_G(a)(e-a)+t E(c,e)+R,
 \qquad \varrho=\dim S .
\end{equation}
Here $R,t\ge0$. Write $t_*=t$ if $t>0$ and $t_*=1$ otherwise.
At an incoming and outgoing pair $S,S^+$, possibly identical, write
\[
 c(e)=\max(c_S(e),c_{S^+}(e)),\quad
 D_*(e)=\max(D_S(e),D_{S^+}(e)),\quad \varrho=\dim S+\dim S^+,
\]
\[
 L_y(e)=x(e)^\top y+|z^\top y|,\qquad d_0=d(c,a),\qquad
 \Delta_j=b_j(e)-b_j(a).
\]
We also write $c_i$ for $c$ at pair $i$. A row is \emph{large} if
$|\Delta_j|>4Q_j(a)$. Let $\bar e$ reset all large rows to
$b_j(a)$, preserving everything else. This gives a useful smaller
price $c_i(\bar e)\le c_i(e)$ by Lemma~\ref{lem:cov-remove}.
Large changes need separate treatment because $\psi$ grows only linearly.

\subsection{Clocks}\label{sec:clocks}
Fix $k_*$ large, then $L_*$ large. Starting at $N=d$ with
$\log\log d\ge L_*^2$ by padding, take successive square roots of
$\log\log d$ until reaching $[L_*,L_*^2)$. Index this sequence
$L_{k_r},\dots,L_{k_*}$ in decreasing order. Thus $k_r>k_*$,
$L_{k+1}=L_k^2$. Include a formal $L_{k_*-1}=\sqrt{L_{k_*}}$.

At level $k$ write $h=\log N$. Below the root use three candidate
clocks $N$, rounding $\exp(\exp(100^j L_k))$, $j=0,1,2$, up
to multiples of four. Denote the extreme clocks by
$\underline N_k,\overline N_k$ (both $d$ at the root).
Uniformly as $L_*$ grows,
\begin{equation}\label{pr:clock}
 k\le k_*+O(1+\log\log L_k),\qquad\log\overline N_{k-1}=h^{o(1)}.
\end{equation}
Use $g_k=10^6 k^2$. The clock $N$ sets the length, rank and
accuracy requirements. Physical dimension need not decrease.

\subsection{The assertion at level \texorpdfstring{$k$}{k}}\label{sec:short}
Use the data of Sections~\ref{sec:scales} and~\ref{sec:data-on-a-short-list}. The first type of list has
$a=c$, $t=R=0$, $t_*=1$, including at the root. For the second type fix $s>k$ and put
\begin{equation}\label{eq:reserves}
 B_s=s^{10000},\qquad R_s=\exp(\exp(s^{10^{12}})),\qquad
 t_{s,k}=C_6(k+1)s^{-5}
\end{equation}
with $C_6$ a sufficiently large absolute constant. Use $R=R_s\le N^{.001}$,
$t=t_*=t_{s,k}$, $B_s^{-1}\le Q_j(a)/Q_j(c)\le B_s$. The supporting label $a$ may take
at most $N^{24000}$ values, called profiles, known at the start. All other data,
including floors and $c$, are deterministic. Require \eqref{de:profile},
\eqref{de:input} and, off the root, \eqref{de:jin} for all profiles and $c$. These
choices imply $0<t_*\le1$ and $t_*^{-1}\le(\log h)^{.00001}$, since $s\le(\log
h)^{10^{-12}}$.

\paragraph{Short-list assertion.}
Use Section~\ref{sec:route} with $(N,g,c_*)=(N,g_k,c_k)$, where
$c_k=1.05-10/k$. Take $k_*$ large enough that
$c_k\ge1.02$. There is a play with
\begin{equation}\label{eq:short}
             L_y(e)\le M_k c_i(e)
             \quad\text{at every pair $i$, for every label $e$}.
\end{equation}
Lemma~\ref{lem:ref-last} supplies the last level. We will have
$1\le M_k\le C M_{\rm last}\le N^{.01}$.

\subsection{Where the multiplier is spent}\label{sec:budget}
Suppose $k>k_*$ and the assertion holds at $k-1$ with multiplier
$M=M_{k-1}$. By Proposition~\ref{prop:return} it then holds in
the long-list version of Section~\ref{sec:return} at that level
with multiplier $(1+O(k^{-2}))M$.

Choose a child clock $N'$ at $k-1$ by Section~\ref{sec:choosing-the-clock}
before choosing any ranks. Thus $h'=\log N'$ satisfies
$\log h'\asymp\sqrt{\log h}$. Consider dyadic $r$ with
\begin{equation}\label{eq:low-rank}
                 (h')^{.7}\le\log r\le(h')^{.8}.
\end{equation}
At rank $\varrho\le r$ we end a segment and test only the recursive
state. For $\varrho>r^{1000}$ that state leaves room for the local play.
In between, we can afford to pay for both. With
$\chi_0=(\log h)^{.08}$ and $\chi_f=\exp((\log\log h)^7)$ put
\begin{equation}\label{eq:rankcost}
 q_r(\varrho)=
 \begin{cases}
 0 & \varrho\le r,\\
 \sqrt{\chi_0} & r<\varrho\le r^{1000},\\
 \sqrt{\chi_f r^{1000}/\varrho} & \varrho>r^{1000}.
 \end{cases}
\end{equation}

\begin{lemma}[Splitting the play]\label{lem:split}
For each $r$ in \eqref{eq:low-rank} there is a play satisfying
the short-list requirements with the following bound in place
of \eqref{eq:short}. At every positive-rank pair, for every label,
\begin{equation}\label{eq:splitbound}
          L_y(e)\le M\big(1+C/k^2+Cq_r(\varrho)\big)c_i(e).
\end{equation}
At the root allow an additional $C c_i(e)$.
\end{lemma}

Proposition~\ref{prop:segments} marks at most $r^{1.2}$ inputs
in each complete segment. The recursive state $y_0$ handles these
marks. For $\varrho>r^{1000}$ it saves $M c_i(\bar e)/2$.
The local state $Y$ handles the other inputs. Off the root it costs
$O(1+q_r(\varrho))c_i(\bar e)$ on the reduced label when $\varrho>r$.
The saving absorbs the constant at high ranks. On large row
changes we need $Y$ small where $y_0$ nearly exhausts the allowance.
This dictates the order of construction in Section~\ref{sec:assemble}.
Choose marks first, solve the recursive problem, then make the local
decisions.

\subsection{One average over the dividing rank}\label{sec:one-rank}

Take $r=2^j$ with $j$ ranging over the integers allowed by
\eqref{eq:low-rank}. Give $j$ probability $1/(jZ)$ where
$Z=\sum_j1/j\asymp\log h'$. Uniformly in $\varrho$,
\[
 \E_r q_r(\varrho)
 \lesssim \frac{\sqrt{\chi_0}}{\log h'}
             +\frac{\sqrt{\chi_f}}{(h')^{.7}}
 =o(k^{-3}).
\]
Indeed the middle case restricts $j$ to an interval with endpoint
ratio at most $1000$. In the last case $\sqrt{r^{1000}/\varrho}$ forms
a geometric progression ending below one. Use
$\log h'\asymp\sqrt{\log h}$ and $\sqrt{\chi_f}=(h')^{o(1)}$.

Take the convex combination of complete plays with these probabilities.
It preserves the deterministic fractions and allowances in the sense of
\eqref{eq:short-coeff}, centering, and the movement bounds. The test
functional is convex in the state. This proves the assertion off the root with
\begin{equation}\label{eq:close-recursion}
                 M_k=(1+C/k^2)M_{k-1}.
\end{equation}
First take $k_*$ large enough for the coefficient bounds and
$C/(k_*-1)\le\log 2$. Then choose $L_*$ large enough for the scale
comparisons and the lower bounds on $M_{\rm last}$. The last value
$L_{k_*}$ varies with $d$, but $L_{k_*}<L_*^2$. Thus
\[
 M_k\le M_{\rm last}\exp\left(C\sum_{j>k_*}j^{-2}\right)
     \le2M_{\rm last}\le2\exp\big(10(10^7L_*^2)^9\big).
\]
This bound is uniform in the root index, dimension and list length.

\paragraph{Conclusion.}
At the root the same average costs at most an absolute constant
times $M_{k_r-1}$. Take $N=d$ and $S^+=S$. Since $g_{k_r}\ge10^9$
for large $k_*$ and $c_{k_r}\le1.05$, all rules cover the root problem.
Lemma~\ref{lem:entry} now gives Proposition~\ref{prop:root}. This
completes the signed estimate by Proposition~\ref{prop:post-budget}
and \eqref{eq:bill}, proving Theorem~\ref{thm:main} by Section~\ref{sec:game}.

\section{The price of a cut}\label{sec:prices}

We extend the diagonal minimization of Peng and Wu~\cite[(6) and Lemma~4]{PW}
to a family of bounded traces. The same row weights enter several terms.
We need to control how the optimizing weights move as well as how the
value changes, so we use a strictly convex penalty.
Optimizing over row weights keeps the prediction term comparable
to $E(a,e)$ uniformly in the penalties.

\subsection{Row coordinates}\label{sec:row-coordinates}
Fix
\[
 p=1.001,\quad \gamma=3/4,\quad\alpha=1/10,\quad\nu=1/100,\quad
 \zeta=2(p-1)/p,\quad \delta=1/500 .
\]
Use $Q,\psi,\Psi,E$ and $d$ as in Section~\ref{sec:tasks}.
Integrating $\psi''$ on the whole segment, or just the initial
length $cQ(u)/2$, gives for fixed $0<c<1/2$
\begin{equation}\label{pr:row}
 \begin{aligned}
 E_\psi(u,u+k)&\asymp k^2Q(u)^{-p}&&(|k|\le cQ(u)),\\
 E_\psi(u,u+k)&\gtrsim_c |k|Q(u)^{1-p}\gtrsim_c |k|^{2-p}
    &&(|k|>cQ(u)).
 \end{aligned}
\end{equation}
Using $\int_I Q^{-p/2}\lesssim |I|^{1-p/2}$ on large rows and
summing their norm contributions in absolute value gives
\begin{equation}\label{pr:metric}
 \begin{gathered}
 d(a,e)^2\lesssim E(a,e),\qquad
 \|e-a\|_a\lesssim\sqrt{E(a,e)}+E(a,e),\\
 \|(v,k)\|_a^2=\|v\|^2+\sum_j Q_j(a)^{-p}k_j^2 .
 \end{gathered}
\end{equation}
Bounding the integrand below by its minimum gives for $D=d(c,e)^2$
\begin{equation}\label{pr:excess}
 \begin{gathered}
 \|w(e)-w(c)\|^2+\sum_j
 \frac{|b_j(e)-b_j(c)|^2}{\max(Q_j(e),Q_j(c))^p}\le D,\\
 \|e-c\|_e^2\lesssim D+D^{2/(2-p)} .
 \end{gathered}
\end{equation}
Indeed a size ratio above two forces the larger size to power $2-p$
to be bounded by the squared row distance. For ratios in $[1/B,B]$,
$\|e-c\|_e^2\le B^pD$ and, with agreeing signs,
$E(c,e)+E(e,c)\lesssim B^pD$ by curvature comparison.

For $m\ge1$ smooth a lower bound on the row weight by setting
$D_m(v)=2\int_{1/2}^1\max(Q(v),ms)^p\,ds$ and $\theta_m=D_m-1$.
Then
\begin{equation}\label{pr:floor}
 \begin{gathered}
 \max(Q,m/2)^p\le D_m\le\max(Q,m)^p,\\
 |D_m'|\le pQ^{p-1},\qquad |D_m''|\lesssim Q^{p-2}\quad\text{a.e.}
 \end{gathered}
\end{equation}
Indeed $D_m'=(Q^p)'\max(0,\min(1,2Q/m-1))$ is locally Lipschitz.

\subsection{A bounded trace}\label{sec:a-bounded-trace}
For $M\succ0$, columns $\Omega$ and a scale $q\ge1$ set
\begin{equation*}
 Y=\Omega\Omega^\top,\qquad N=(M+Y/q)^{-1},\qquad
 Z=N\Omega,\qquad R_q(M,\Omega)=\tr(YN).
\end{equation*}
It sums $s/(1+s/q)$ over eigenvalues of $M^{-1/2}YM^{-1/2}$.
By interlacing, changing one column costs at most $q$. Adding a
positive rank-$\varrho$ penalty to $M$ decreases the trace by at most $\varrho q$
since the inverse difference has rank at most $\varrho$ and lies in $[0,N]$.

\begin{lemma}\label{pr:tangent}
Write $|\cdot|_2$ here for Hilbert--Schmidt norm. On a line with
velocity $(H,L)$ in $(M,\Omega)$,
\begin{align*}
 \dot R_q&=-\langle HZ,Z\rangle+2\langle L,Z(I-\Omega^\top Z/q)\rangle,\\
 -|N^{1/2}L|_2^2&\le\tfrac12\ddot R_q
          \lesssim |N^{1/2}L|_2^2+|N^{1/2}HZ|_2^2 .
\end{align*}
\end{lemma}
\begin{proof}
Complete the square in
\[
 R_q=\max_U\{2\langle\Omega,U\rangle-\langle MU,U\rangle
                        -|\Omega^\top U|_2^2/q\}.
\]
The maximizer is $Z$. Differentiating at $Z$ gives the first line and
\[
 \tfrac12\ddot R_q
 =|N^{1/2}(L-HZ-(L\Omega^\top+\Omega L^\top)Z/q)|_2^2
                          -|L^\top Z|_2^2/q .
\]
Use $\|N^{1/2}\Omega\|\le\sqrt q$.
\end{proof}

\subsection{Shared row weights}\label{sec:shared-row-weights}

On a finite dyadic grid starting at one use at most two terms $u$
per scale $q=q(u)$. Each has its own space, base $J_u\succ0$, penalty
$G_u\succeq0$, rows $f_{uj}^\top$ of $F_u$ with $F_u^\top F_u\preceq J_u$,
floors $m_{uj}\ge1$, and columns
$\Omega_u=\Omega_{u0}+(V_uw+F_u^\top b)d_u^\top$, $\|d_u\|\le C_0$.
Put $\theta_u(b)_j=\theta_{m_{uj}}(b_j)$. For each row choose
a nondecreasing sequence of extra weights $l_{qj}$ on the grid.
Every term at $q$ uses the same vector $l_q$.
\begin{equation}\label{pr:matrices}
 \begin{aligned}
 M_u&=J_u+G_u+F_u^\top\diag(\theta_u(b)+l_q)F_u,\\
 Y_u&=\Omega_u\Omega_u^\top,\qquad
 N_u=(M_u+Y_u/q)^{-1},\qquad Z_u=N_u\Omega_u .
 \end{aligned}
\end{equation}
Assume throughout that
\begin{equation}\label{pr:vector}
 V_uV_u^\top\preceq C_0q^\delta N_u^{-1}
 \qquad\text{at all labels and trials.}
\end{equation}
Take $a_q=q^{\gamma-1}$, $\lambda_q=q^{\gamma-1+\alpha}$,
$\varphi'(s)=(1+s)^\nu$, $\varphi(0)=0$. Define
\begin{equation}\label{pr:price}
 \begin{aligned}
 H(e,t;G)&=\max_{t\le l_1\le l_2\le\cdots}\Big\{-\sum_u a_q R_q(M_u,\Omega_u)
                         -\sum_{r,j}\lambda_r\varphi(l_{rj})\Big\},\\
 P_G(e)&=K_0\Psi(e)+H(e,0;G)
 \end{aligned}
\end{equation}
with fixed large $K_0$ and componentwise inequalities. For a tail
$q\ge L$ write $H_L$ for the same maximum starting at $t\le l_L$.
Thus $H=H_1$. Once the weights below $L$ are chosen, the tail
depends on them only through $t=l_{L/2}$.
Here $t\ge0$ is a vector, local to this argument.

\begin{theorem}[Curvature of the price]\label{pr:optim}
The maximizing weights are unique. The value is $C^1$ and increasing
and concave in $G$. Put
$W_{uj}=D_{m_{uj}}(b_j)+l_{qj}$,
$m^*_{uj}=\|Z_u^\top f_{uj}\|^2$, $\sigma=(1-\alpha)/(1+\nu)$.
For $H_L$ at its optimum,
\begin{equation}\label{pr:cap}
 \begin{gathered}
 l_{qj}\le\max(t_j,C q^\sigma),\qquad
 |\partial_{t_j}H_L|\lesssim\lambda_L(1+t_j)^\nu,\\
 m^*_{uj}\lesssim\min(q^{.11},q/W_{uj})
             \lesssim q^{.11+\zeta}Q(b_j)^{2-2p}.
 \end{gathered}
\end{equation}
In particular
\begin{equation}\label{pr:taylor}
 |\partial_{b_j}H_L|\lesssim L^{-.12}Q(b_j)^{1-p},\qquad
 |\ddot H_L|+\sum_{r,j}\lambda_r(1+l_{rj})^{\nu-1}\dot l_{rj}^2
 \lesssim L^{-.12}\|\dot e\|_e^2+
       \lambda_L\sum_j (1+t_j)^{\nu-1}\dot t_j^2
\end{equation}
along lines in $e,t$ (second derivatives almost everywhere).
\end{theorem}
\begin{proof}
Parameterize the weights by nonnegative increments $l_L-t$,
$l_{2q}-l_q$. The objective is jointly concave in $G,t$ and these
increments by the trace formula. The penalty is coercive and locally
strongly convex in the increments. The optimizer is locally Lipschitz.
This follows by adding the two first-order inequalities at nearby
parameters and using strong concavity on a common bounded set.
Danskin's theorem~\cite{Dan} gives the value derivative at this unique optimum. These arguments extend to $t_j>-1/4$, with the
same bounds up to constants, since $W_{uj}\gtrsim Q(b_j)^p$ there.

\emph{Constant intervals.}
Fix $j$. On a maximal constant interval $I$ of $l_{qj}=s$, any suffix
$J\subseteq I$ may be increased slightly. Thus
\[
 \sum_{u:q\in J}a_qm^*_{uj}\le (1+s)^\nu\sum_{q\in J}\lambda_q
\]
with equality on $I$ if $s>t_j$, by varying the entire interval.
Only the initial interval at $t_j$ can contribute to the derivative in
$t_j$, giving the derivative bound in \eqref{pr:cap}. Weighted row
contraction gives $m^*_{uj}\le q/W_{uj}$. If $r=\min I$ and
$s>t_j$, the suffix $q\ge Br$ contributes at most half the equality
for a fixed large dyadic $B$, since $\lambda_q=q^{-.15}$.
The rest is $O_B(r^\gamma/(1+s))$. This proves the weight bound.
Starting a suffix at $q$ gives $m^*_{uj}\lesssim q^\alpha(1+s)^\nu$.
Combine with $q/W_{uj}$ at $s=q^\sigma$ to get $O(q^{.11})$,
then interpolate in proportion $\zeta$. Sum
$Ca_q(m^*_{uj}Q(b_j)^{p-1}+\sqrt{m^*_{uj}})$ for the row derivative.

\emph{Curvature.}
Denote the tail objective in increment coordinates by $\mathcal A$.
Along a line let $v=(\dot e,\dot t)$ and $u$ be the velocity of
the optimizing increments. Almost everywhere a zero increment has
zero velocity, and on every positive increment the corresponding
partial derivative stays zero locally. Differentiating gives
\begin{equation}\label{pr:external}
 \ddot H_L=\mathcal A''[(v,u),(v,u)]
           =\mathcal A''[(v,0),(v,0)]-\mathcal A''[(0,u),(0,u)] .
\end{equation}
The first expression is bounded above independently of $u$ by the
lower curvature bound of Lemma~\ref{pr:tangent}, including the
mandatory weight accelerations. The subtracted term in the second
expression pays for the velocities $\dot l_{qj}-\dot t_j$ through
$\varphi''(s)=\nu(1+s)^{\nu-1}$. The $\dot t_j$ part of the penalty
alone is bounded by the last term in \eqref{pr:taylor} by geometric
summation. It remains to bound the traces with fixed increments.

For $\dot e=(v_1,k)$, $\Delta_j=\dot t_j+D'_{m_{uj}}(b_j)k_j$,
the weighted row contraction and \eqref{pr:vector} give
\begin{equation}\label{pr:local}
 \begin{aligned}
 \|N_u^{1/2}\dot M_u Z_u\|_{\rm HS}^2
       &\le\sum_j m^*_{uj}\Delta_j^2/W_{uj},\\
 \|N_u^{1/2}\dot\Omega_u\|_{\rm HS}^2
       &\lesssim q^\delta\|\dot e\|_e^2 .
 \end{aligned}
\end{equation}
The row part of the first line and the acceleration cost are
$O(\sum_j m^*_{uj}Q(b_j)^{p-2}k_j^2)
 \lesssim q^{.11+\zeta}\|\dot e\|_e^2$ by \eqref{pr:floor} and
\eqref{pr:cap}. Sum with $a_q$, using $\gamma-1+.11+\zeta<-.12$ and
\[
 \sum_{u:q\ge L}a_q m^*_{uj}/W_{uj}
 \lesssim\sum_{q\ge L}\lambda_q(1+l_{qj})^{\nu-1}
 \lesssim\lambda_L(1+t_j)^{\nu-1}
\]
by applying the constant interval bound once on each interval.
This proves \eqref{pr:taylor}.
\end{proof}

Integrating on a segment with $L=1$, for large $K_0$ we obtain
\begin{equation}\label{pr:convex}
 \begin{gathered}
 \tfrac12K_0 E(a,e)\le P_G(e)-P_G(a)-P'_G(a)(e-a)\le2K_0 E(a,e),\\
 |\partial_{b_j}P_G(a)-K_0\psi'(b_j(a))|\lesssim Q_j(a)^{1-p}.
 \end{gathered}
\end{equation}

\subsection{Stability under a change of data}\label{sec:stability-under-a-change-of-data}
Use distance $d_l$ in the Euclidean coordinates
$\sqrt{\lambda_r}(1+l_{rj})^{(1+\nu)/2}$, and $d_t$ similarly
without weights. Comparing powers gives
$d_l^2\asymp\sum_{r,j}\lambda_r(l_{rj}-l'_{rj})^2
(1+l_{rj}+l'_{rj})^{\nu-1}$.

\begin{lemma}\label{pr:weight-stability}
At fixed $t,G$, $d_l(l(a),l(e))\lesssim L^{-.06}d(a,e)$.
For an increase in $G$ at a fixed label, the squared distance of
optimizers is at most a constant times the value increase.
\end{lemma}
\begin{proof}
Integrate \eqref{pr:taylor} along the straight line in distance
coordinates, equivalently along arbitrarily close polygonal paths
in the original coordinates. For the second claim the old trial
improves. Its gap to the new optimum pays for $d_l^2$ by the
tangent inequality with the penalty remainders retained.
\end{proof}

\begin{lemma}\label{pr:lip}
For $G'\succeq G$ term by term, $D_L=H_L(G')-H_L(G)$ satisfies
\begin{equation}\label{pr:lip-eq}
 |\sqrt{D_L(e,t)}-\sqrt{D_L(e',t')}|
 \lesssim L^{-.06}d(e,e')+\sqrt{\lambda_L}d_t(t,t').
\end{equation}
\end{lemma}
\begin{proof}
Put $D=D_L$ and
$A=L^{-.12}\nabla^2\Psi(e)\oplus\lambda_L\diag((1+t_j)^{\nu-1})$.
For small absolute $c$ a step $-cA^{-1}\nabla D$ changes each
$b_j,t_j$ by at most $Q(b_j)/8,(1+t_j)/8$ respectively by
\eqref{pr:cap}--\eqref{pr:taylor}. Along it $D$ stays nonnegative
and its curvature is bounded by $CA$. Thus
$\|\nabla D\|_{A^{-1}}^2\lesssim D$. Integrate for
$\sqrt{D+\epsilon}$ in distance coordinates and let
$\epsilon\downarrow0$.
\end{proof}

For the full price vary only the columns at some scales $q\ge L$
from $a$ to $e$, keeping the rows at $a$. If \eqref{pr:vector}
holds for independent column labels at both penalties, then
\begin{equation}\label{pr:column}
 |\Delta\sqrt D|+d_l(l_{\rm old},l_{\rm new})
               \lesssim L^{-.06}\|e-a\|_a .
\end{equation}
Indeed \eqref{pr:external}--\eqref{pr:local} now have only the column
cost in the fixed norm at $a$, with all weights optimized. Use the
same gradient step and integration.

\section{Gaps between insertions}\label{sec:gaps}

We compress a run of cuts by finding one space whose price fits
many cuts at once. A low-rank comparison lets us choose it before
the test label is known.

Call the terms receiving the next cut penalty \emph{active}. They share
one space, in coordinates where $N_u^{-1}\succeq c I$ at every trial.
All terms use the same weight sequences. Write
$D(W;e)=P_{G+W}(e)-P_G(e)$ for adding $W\succeq0$ to the active
terms only and $D_S(e)=D(\rho P_S;e)$.

\subsection{A change of small rank}\label{sec:a-change-of-small-rank}
\begin{theorem}[Stability under a low-rank perturbation]\label{pr:rank}
Assume the grid reaches $h^{.02}$. For a simultaneous positive
increase of rank at most $m$ on the active terms, the price increment $\Delta$ satisfies, for large $h$,
\begin{equation*}
 \Delta(e)\lesssim\Delta(c)+h^{.02}m+d(c,e)^2/\log h .
\end{equation*}
\end{theorem}

\begin{proof}
Write $l,\tilde l$ for the optimizers before the increase at $c$
and after it at $e$, respectively. Freeze weights below $L$.
The two tails see $t_L=l_{L/2}$ and its analogue $\tilde t_L$.
Trying the old low weights after the increase at $c$ and the new ones
before it at $e$ gives, by the rank bound on low terms,
\[
 D_L(c,t_L)\le\Delta(c),\qquad
 \Delta(e)\le CL^\gamma m+D_L(e,\tilde t_L).
\]
By \eqref{pr:lip-eq} the last term costs
$O(\Delta(c)+L^{-.12}d(c,e)^2+\lambda_L d_t(t_L,\tilde t_L)^2)$.
Average over dyadic $L\in[h^{.01},h^{.02}]$. The boundary terms obey
\begin{equation}\label{pr:boundary-sum}
 \sum_L\lambda_L d_t(t_L,\tilde t_L)^2\lesssim d_l(l,\tilde l)^2
 \lesssim\Delta(c)+d(c,e)^2.
\end{equation}
The first inequality just selects coordinates since
$\lambda_L\le\lambda_{L/2}$. The second is Lemma~\ref{pr:weight-stability},
changing the penalty at $c$ before changing the label.
\end{proof}

\subsection{Finding a common subspace}\label{sec:finding-a-common-subspace}
In \eqref{pr:test} use $D_S$ from this section with zero initial
row weights. The supporting label $a$ may vary as in Section~\ref{sec:short}.
By \eqref{pr:convex} and Lemma~\ref{pr:lip},
\begin{equation}\label{pr:charge}
 \varrho+R+E(a,e)+D_S(e)+t_*\big(d(c,e)^2+D_S(c)\big)\lesssim c_S(e).
\end{equation}
Suppose ranks are at most $d_0\ge2$ and $e^A$ bounds $d_0,\rho$
and the largest active scale, with $A\ge2$. Take
\begin{equation}\label{pr:tolerance}
 0<\epsilon<1/10,\qquad\epsilon t_*\ge(\log h)^{-1/2}.
\end{equation}

\begin{proposition}\label{pr:interval}
Fix $0<\eta\le e^{-20A}h^{-20}$. For any finite sequence of spaces $S_i$
there is an integer statistic of nonempty intervals, nondecreasing
under restriction and taking values from $0$ to
$b=\lceil C h^{.04}(A+\log h)\rceil$. If $J\subseteq I$ have equal
statistic, some nonempty set $\mathcal C$ of at most $Cb$ locations
in $J$ and some $\tau\ge(\eta/4)^{Cb}$ give
\begin{equation}\label{pr:bridge}
 \begin{gathered}
 E_0=\ran\ind_{[0,\tau^2]}\Big(\sum_{i\in\mathcal C}P_{S_i^\perp}\Big),
 \qquad \dim E_0\le d_0,\\
 c_{E_0}(e)\le(1+C\epsilon)c_{S_i}(e)
 \qquad(i\in I,\ \text{all labels and atoms}).
 \end{gathered}
\end{equation}
If a space in $I$ is zero then $E_0=0$. If
$\dim S_i+D_{S_i}(c)\le L$ on $J$, the same expression for $E_0$
is at most $2L+1$.
\end{proposition}

\begin{proof}
Write $E(\mathcal C,\tau)$ for the spectral space in \eqref{pr:bridge}.
To choose locations and tolerance together set
\[
 \sigma_j=(\eta/4)^j,\quad \lambda=1+h^{-.035},\quad
 F(E)=1+h^{.03}\dim E+D_E(c),
\]
\[
 s(I)=\left\lfloor\log_\lambda
 \min_{\varnothing\ne\mathcal C\subseteq I}
 \lambda^{|\mathcal C|} F(E(\mathcal C,\sigma_{|\mathcal C|}))\right\rfloor .
\]
Trying a singleton gives $s(I)\le b$ by $D_{S_i}(c)\lesssim d_0e^{\gamma A}$.
Use a minimizer on $J$, of size $j\le b$, and take
$\tau=\sigma_j$, $E_0=E(\mathcal C,\tau)$.
For each $i\in I$ append $i$ and call the resulting space $E'$,
unchanged for $i\in\mathcal C$. Then
$\lambda^jF(E_0)<\lambda^{s(I)+1}\le\lambda^{j+2}F(E')$.
A zero space forces $s(I)=1$ and $E_0=0$, so assume $\varrho_i=\dim S_i>0$.

For selected $i$ we have $\|P_{S_i^\perp}P_{E_0}\|\le\tau$,
so $\dim E_0\le d_0$. For $i$ appended and unit $v\in E'$,
\[
 \tau^2\|P_{E_0^\perp}v\|^2+\|P_{S_i^\perp}v\|^2
 \le\sum_{\ell\in\mathcal C\cup\{i\}}\|P_{S_\ell^\perp}v\|^2
 \le(\eta\tau/4)^2 .
\]
Thus projecting $E'$ onto $E_0$ and then onto $S_i$ preserves rank
and changes the projection by at most $\eta$ in norm at each step,
also for selected $i$. Each step changes $D$ by $O(e^{3A}\eta)$
uniformly in the label. Indeed the trace norm change of the projection
is at most $2d_0\eta$, and the penalty derivative at any trial has norm
$O(\sum_{q\le e^A}a_qq)$ by $Z_uZ_u^\top\preceq qN_u$.
Using a selected $i$ gives the last assertion by inclusion.

For $E_i=P_{E_0}E'\subseteq E_0$ put $m=\dim E_0-\dim E_i$.
Then $F(E_0)<\lambda^2 F(E')$ gives
\[
 h^{.03}m+D_{E_0}(c)-D_{E_i}(c)
 \lesssim h^{-.035}F(E')+e^{3A}\eta
 \lesssim h^{-.005}(\varrho_i+D_{S_i}(c)).
\]
Both left terms are nonnegative. Apply Theorem~\ref{pr:rank} from
$E_i$ to $E_0$, then rotate $E_i$ into $S_i$. The excess over
$\varrho_i+D_{S_i}(e)$ is $O(h^{-.005}(\varrho_i+D_{S_i}(c))+d(c,e)^2/\log h)$.
Use \eqref{pr:charge}--\eqref{pr:tolerance}.
\end{proof}

\subsection{Scheduling changes}\label{sec:scheduling-changes}
In a gap without insertions, freeze the available information.
Pair $(S_i,T_i)$ permits changes in $S_i^\perp$ before a test and
$T_i^\perp$ afterwards. Its price is $\max(c_{S_i},c_{T_i})$.
A schedule replaces the pairs by single interventions at spaces $E$,
allowing changes in $E^\perp$. Suppose the statistic for the $S_i$
ranges from $0$ to $H$, each selected set has size at most $m$ and
all thresholds are at least $\tau_*\in(0,1)$.

\begin{lemma}[Averaging the schedules]\label{pr:schedule}
For each integer $P\ge1$ there are $P$ schedules per gap, empty on
an empty gap and otherwise containing between one and $(10P)^{H+2}$
interventions each. Suppose the states immediately before and after
every intervention have norm at most $D$. Each schedule has a
deterministic linear realization on the original pairs, with exact
end states, state norm on a nonempty gap at most
$D_*=D(1+2m/\tau_*)$ and sum of individual movement bounds at most
$2Dm(10P)^{H+2}/\tau_*$. At each test all but at most $H+1$ schedules
use the state between two consecutive interventions whose prices are
each at most $1+C\epsilon$ times the original maximum price, for
every label and atom. The post-test state is also a completed
intervention state in these schedules.
\end{lemma}

\begin{proof}
Use two consecutive interventions on $S_i,T_i$ for a singleton.
For a block as in \eqref{pr:bridge}, one intervention on $E_0$
suffices. To realize $v\perp E_0$ solve $Gw=v$ on $E_0^\perp$,
where $G=\sum_{j\in\mathcal C}P_{S_j^\perp}$ has spectrum above
$\tau^2$ there. At the selected pre-test locations add $P_{S_j^\perp}w$
in order. Their squared lengths sum to $w^\top Gw\le4D^2/\tau_*^2$,
giving the stated bounds per intervention. Call this a bridge.

At a node $I$ remove shortest successive prefixes of statistic $s(I)$
until none remains. This gives at least one block. Each block minus
its last point and the remaining tail have strictly larger statistic
when nonempty. Individual processing means recursion on a shortened
block and a singleton at its last point. Always recurse on the tail.

With fewer than $2P$ blocks process all individually. Otherwise
schedule $j$ puts bridges on the $j$-th of the first $P$ blocks and
the $j$-th of the last $P$, skipping the blocks strictly between
and processing the rest individually. The common recursion tree has
at most $2P+1$ children per node, $H+1$ generations and at most
$4P+2$ interventions per node outside its children. This gives the
count. Each location follows one chain. At most one schedule per
node uses its block as a bridge, making both sides exceptional.
Otherwise the test lies in a singleton or strictly between bridges,
where \eqref{pr:bridge} with $I$ the entire node controls both prices.
\end{proof}

For space-independent tests take a constant statistic, one selected
point and $\tau_*=1/2$. In our application $A,\log(1/\eta),\log D=h^{o(1)}$,
so $\log D_*\le h^{.04+o(1)}$. With $P=\lceil\exp(h^{.1})\rceil$
both intervention count and movement per gap are at most $\exp(h^{.15})$.
Average all decisions, including fractions and corrections. Convex
constraints and centering survive. Exceptional states contribute
at most $(H+1)D_*/P\le\exp(-h^{.1}/2)$ in norm at each location.

\section{Transporting the price}\label{sec:price-changes}

On passing to a smaller scale we change columns and raise floors.
One estimate for changing a mandatory weight handles both operations.

\subsection{Raising floors}\label{sec:raising-floors}
At a fixed label $e$, increasing any mandatory weight to $s$ costs
in the optimized price at most
\begin{equation}\label{pr:weight}
 C a_q q^{.11+\zeta}s^{1-\zeta}\le Cq^{-.13}s^{(2-p)/p}.
\end{equation}
Indeed its derivative is bounded by
$Ca_q\min(q^{.11},q/s)$ at weight $s$ by \eqref{pr:cap}, whose
proof uses only the lower bound $Q_j(e)^p$. Interpolate with
exponent $\zeta$ and integrate.

\begin{lemma}[Raising the floors]\label{pr:raise}
Raise floors to $m'_{uj}$ satisfying $A m'_{uj}\le Q_j(a)$ on
changed entries, $A\ge4$. The increase in \eqref{pr:test} is at most
$CA^{-(2-p)} E(a,e)$.
\end{lemma}
\begin{proof}
Nothing changes near $a$. At $e$, affected rows have $Q_j(e)<m'_{uj}$,
hence divergence $\gtrsim Q_j(a)^{2-p}$ by \eqref{pr:row}. Sum
\eqref{pr:weight} with $s\le(m'_{uj})^p$.
\end{proof}
For common floors and $Q_j(a)/Q_j(c)\in[1/B,B]$ take
$m'_j=\max(m_j,Q_j(c)/(AB))$. Then for $u_j=\max(1,m'_j/2)$,
\begin{equation}\label{pr:raised}
 u_j^p\le D_{m'_j}(b_j(e)),\qquad
 D_{m'_j}(b_j(a))\le (2AB^2)^p u_j^p .
\end{equation}

\subsection{Changing columns}\label{sec:changing-columns}
Write $x(e)=V_uw+F_u^\top b$, $\Delta x=x(e)-x(c)$ within each term.
For $0<\xi<1/2$, $0\le b_u\le\xi^{.9}$ allow the following changes.
\begin{enumerate}
 \item Add $b_u[\Delta x]^2$ to $Y_u$.
 \item At $q\ge\xi^{-.01}$ introduce a term with $Y_u=[\Delta x]^2$.
\end{enumerate}

\begin{lemma}\label{pr:newcol}
Assume the hypotheses of Section~\ref{sec:prices}, including \eqref{pr:vector} before adding the columns.
Uniformly in the penalties,
$|\widetilde P_G(e)-P_G(e)|\lesssim\xi^{.001}d(c,e)^2$.
\end{lemma}

\begin{proof}
Put $D=d(c,e)^2$. Take $\tau=\sqrt{b_u}$ in case 1, ignoring zero
coefficients, and $\tau=1$ in case 2, starting with a zero numerator.
On rows with $Q_j(c)>2Q_j(e)$ temporarily raise the mandatory weight
in both prices to at least $\tau Q_j(c)^p$. By \eqref{pr:weight}
this costs $O(q^{-.13}\tau^{1-\zeta}D)$ since on these rows
$\sum Q_j(c)^{2-p}\lesssim D$. All weights now dominate a constant
times $\tau\max(Q_j(c),Q_j(e))^p$. Hence at every trial
\[
 \tau\Delta x^\top N_u\Delta x\lesssim q^\delta D
\]
by \eqref{pr:excess} and \eqref{pr:vector}. Adding
$\tau^2[\Delta x]^2$ increases the trace by at most
$\tau^2\Delta x^\top N_u\Delta x$, by inverse monotonicity.
Maximize and sum with weights $a_q$. In case 1 use
$\tau\le\xi^{.45}$ and in case 2 use $q\ge\xi^{-.01}$.
\end{proof}

\subsection{Changing the supporting point}\label{sec:matching-the-supporting-slope}
Suppose the old and new prices obey \eqref{pr:convex} with the
same $K_0$. Write $P,\widetilde P$ for their uncut values and
$P^S,\widetilde P^{S'}$ for the cut values. Assume the paired cuts
preserve rank and, including the zero pair,
\begin{equation}\label{pr:compare}
 |P(e)-\widetilde P(e)|\le v\,d(c,e)^2,\qquad
 \widetilde P^{S'}(e)\le P^S(e)+v\,d(c,e)^2
\end{equation}
for small $v$. The first estimate already gives equality of values
and slopes at $c$. In particular the first type of test passes to
the new price with no change of supporting point.

\begin{lemma}[Preserving the slope]\label{pr:match}
Keep $c,t,R$ fixed. There is $a_*$ independent of the cut such that
$\widetilde P'(a_*)=P'(a)$ and
\begin{equation}\label{pr:slope}
 \begin{gathered}
 |b_j(a_*)-b_j(a)|\le Q_j(a)/4,\qquad
 E(a,a_*)+E(a_*,a)\lesssim v\,d(c,a)^2,\\
 \widetilde c_{S'}(e)\le(1+Cv/t_*)c_S(e).
 \end{gathered}
\end{equation}
Here the new price is supported at $a_*$, so $a_*=c$ if $a=c$.
\end{lemma}

\begin{proof}
Minimize $\widetilde P(u)-P'(a)u$ in the indicated row box.
By \eqref{pr:convex} it is strictly convex and coercive in the vector
part. Integrating $\psi''$ on a row, the outward derivative at a face
is at least $(c_0K_0-C)Q_j(a)^{1-p}>0$. Thus the minimizer
$a_*$ has the required slope. By \eqref{pr:compare},
\[
 \widetilde c_{S'}(e)-c_S(e)
 \le v\big(d(c,e)^2+d(c,a_*)^2\big)-\tfrac12K_0 E(a,a_*).
\]
For $e=a$ and zero cuts the left side is at least
$\tfrac12K_0 E(a_*,a)$. Use \eqref{pr:metric} and
$d(c,a_*)^2\le2d(c,a)^2+2d(a,a_*)^2$ to absorb the last distance.
For general $e$ use the result and
$d(c,a)^2\lesssim d(c,e)^2+E(a,e)$, then \eqref{pr:charge}.
\end{proof}

\subsection{Holding terms and extending the space}\label{sec:holding-terms-and-extending-the-space}
Held terms share the row weights but keep all data fixed, receiving no
new penalties. Extend the active space by a direct summand, with
$U=[I,0]$ the original projection. Pull columns back by $U^\top$,
forms by $U$, replace $F$ by $FU$ and add an auxiliary identity to
each denominator.

After a coordinate change $y\mapsto Ry$ use $S'=R^{-\top}TS$ for
any $UT=I$. If
\begin{equation}\label{pr:penalty}
 \rho'\|R\|^2\le\rho,
\end{equation}
the uncut price is unchanged and the cut price cannot increase.
Indeed $\langle RU^\top v,R^{-\top}Ts\rangle=\langle v,s\rangle$
and $\|s\|\le\|Ts\|\le\|R\|\|R^{-\top}Ts\|$. Hence
$\|P_{S'}RU^\top v\|\le\|R\|\|P_S v\|$ and $RU^\top$
transports each trace trial in Lemma~\ref{pr:tangent} with no greater
penalty. Maximize over the row weights. We may also add columns to $V$, zero
on held terms, extending old labels by zeros without changing prices
or their restricted derivatives.

\section{Scales and active matrices}\label{sec:scales}

\subsection{Two functions of a matrix}\label{sec:two-functions-of-a-matrix}
For $s\ge0$ set
\[
 g(s)=\frac{s}{1+s}\exp\!\Big(\exp\big((\log\log(e^e+s))^{1/5}\big)\Big),
 \qquad \ell(s)=\exp\big((\log\log(e^e+s))^6\big)
\]
and
\begin{equation}\label{pr:f}
 f(s)=\ell(1)+\sum_{q=1,2,4,\ldots}(\ell(2q)-\ell(q))\frac{s}{s+q}.
\end{equation}
Telescoping up to $s$ and using $\ell(2q)/\ell(q)\to1$ above it
gives $f\asymp\ell$. Thus $f,g$ are subpolynomial, $g(s)\lesssim s$,
and since $\log f(g(s))\sim(\log\log s)^{6/5}$,
\begin{equation}\label{pr:fg}
 f(g(s))\gtrsim (1+\log(1+s))^{10}.
\end{equation}
Inversion gives operator monotonicity and concavity of $f$. Its perspective
\[
             \mathcal F(J,Y)=J^{1/2}f(J^{-1/2}YJ^{-1/2})J^{1/2}
\]
respects invertible congruence and increases in both inputs. For $J\preceq J'$,
apply \cite[Corollary~2.3]{HP} with the contraction $J^{1/2}(J')^{-1/2}$.
Subpolynomial growth gives
\begin{equation}\label{pr:f-dom}
 J\preceq\mathcal F(J,Y)\preceq C q^\delta(J+Y/q)\qquad(q\ge1).
\end{equation}

\subsection{Matrix scales}
Use the clocks of Section~\ref{sec:clocks}, applying the same three-clock
rule at the formal index $k_*-1$ to define $\underline N_{k_*-1}$ and
$\overline N_{k_*-1}$. Set
\[
 \begin{gathered}
 b_k=(10^6g_k)^2,\qquad e_k=b_k^2,\\
 P_k=\underline N_{k-1},\qquad q_k^0=P_k^{b_k},\qquad
 T_k=\overline N_{k-1}^{e_k},\\
 U_k=\exp(h^{.4}),\quad Q_k^{\rm top}=N^{.1}\quad(k<k_r),\qquad
 U_{k_r}=Q_{k_r}^{\rm top}=d^{10}.
 \end{gathered}
\]
Round $q_k^0,T_k,U_k,Q_k^{\rm top}$ up to powers of two.
The band $[q_k^0,T_k]$ is fixed before choosing the clock at level
$k-1$. Minima and maxima below range over the candidate clocks at the
indicated level. Uniformly for the indices that occur,
\begin{equation}\label{pr:separation}
 \begin{gathered}
 \log T_k=h^{o(1)},\qquad 1+\sum_{j=k_*}^k T_j\le\underline N_k^{o(1)},\\
 \max Q_{k-1}^{\rm top}\ll(\min U_k)^{.001},\qquad
 g(\overline N_k^{10})\ll(\min U_{k-1})^{.001}.
 \end{gathered}
\end{equation}
We will also use
\[
 q_j^0<T_j<\min U_j,\qquad T_j<q_{j+1}^0,\qquad
 \max U_j<q_{j+2}^0,\qquad
 1+\sum_{j<k}T_j\le(\min U_{k-1})^{.001}.
\]
Indeed, by \eqref{pr:clock},
$\log T_j\le 2e_j\exp(10^4\sqrt{L_j})=\exp(o(L_j))$,
whereas $\log(\min U_j)\ge\exp(.4L_j)$ and
$\log q_{j+1}^0\ge\exp(L_j)$. This also bounds the sum up to
$k-1$ by taking $j=k-1$ and using monotonicity of $T_j$.
For the second line of \eqref{pr:separation} compare
$\log(\max Q_{k-1}^{\rm top})\le 2\exp(10^4\sqrt{L_k})$ with
$\exp(.4L_k)$, and $\log g(\overline N_k^{10})\le\exp(O(L_k^{1/5}))$
with $\exp(.4\sqrt{L_k})$. Finally, when $j+2\le k_r$,
\[
 \log(\max U_j)\le 2\exp(4000L_j)\ll\exp(L_j^2)\le\log q_{j+2}^0 .
\]
The order of $U_{k-1}$ and $q_k^0$ depends on the clock. Writing
$L=L_{k-1}$, we have $\log q_k^0\sim b_k\exp(L)$, whereas
$\log U_{k-1}\sim\exp(.4\cdot 100^i L)$ for candidate $i=0,1,2$.
Thus precisely the last two candidates cross the threshold $q_k^0$.

\subsection{The active terms}\label{sec:the-active-terms}
Start with $0\preceq D\preceq dI$, $\|z\|\le d$, a contraction
$F$ and a vector map $V$. Use spectral restriction to set
\[
 B_0=g(D)+[z]^2,\qquad B_j=g(D)\ind_{\{D\ge\overline N_j^{10}\}}
 \quad(k_*\le j\le k_r).
\]
Then $B_{k_r}=0$, $0\preceq B_j\preceq B_0$ and
$\sum_{j=k_*}^{k_r}T_jB_j\preceq CD$. Indeed, on an eigenspace of
$D$ with eigenvalue $s$, let $i$ be the largest contributing index,
if any. Then $s\ge\overline N_i^{10}$, so $\sum_{j\le i}T_j\le s^{.01}$
by \eqref{pr:separation}. Use $g(s)\lesssim s^{.99}$.

Make these spectral restrictions just once. Carry $B_0$ and every
$B_j$ by the same congruences and zero extensions throughout.
The base $J$ starts at $I$ and includes past penalties, with
$F^\top F\preceq J$.
Use $x(e)=Vw+F^\top b$. At the root put $\mathcal H(e)=0$ and take
the entry label $c^\circ=0$. Each time we enter a smaller level with
label $c^\circ$, perform just the update
\begin{equation}\label{pr:history}
              \mathcal H(e)\ \gets\ \mathcal H(e)
                     + U_k^{-10}[x(e)-x(c^\circ)]^2 .
\end{equation}
The right side uses the new $k$. In particular the added term and
its first derivative vanish at entry. Use $c_k^\circ=c^\circ$, $x_k=x(c^\circ)$ until
the next update.

At every level use the same matrix function
\[
 A_j(q)=\ind_{\{q\ge q_j^0\}}\min(q,T_j),\qquad
 B(q)=B_0+\sum_{j=k_*}^{k_r} A_j(q)B_j .
\]
In particular, if a scale belongs to two successive ordinary ranges,
both levels use exactly the same $B(q)$ in common coordinates. A term
from level $k+1$ may still be present at level $k$. For $q\le U_k$,
no index $j\ge k+2$ can contribute, and $A_{k+1}(q)\le q$ when that
index exists. Thus
\[
 B_0\preceq B(q)\preceq\Big(1+\sum_{j\le k}T_j+q\Big)B_0
 \qquad(1\le q\le U_k).
\]
Use one active term at each dyadic scale up to $Q_k^{\rm top}$.
\begin{enumerate}
 \item For $1\le q\le U_k$ take
 \begin{equation}\label{pr:ordinary}
 Y_q(e)= B(q)+[x(e)]^2+q\mathcal H(e).
 \end{equation}
 \item For $U_k<q\le Q_k^{\rm top}$ take $Y_q(e)=[x(e)-x_k]^2$
 and add $Y_{U_k}(c^\circ)/U_k$ to the base of the denominator.
\end{enumerate}
Call the first range ordinary. All the coefficients $A_j(q)$ are
nondecreasing, so $Y_q(e)$ increases throughout this range.
In $Y_q(e)/q$ the history $\mathcal H(e)$ always has coefficient one,
and $B_j$ has coefficient one throughout its band $[q_j^0,T_j]$.

Keep the dyadic grid of \eqref{pr:price} fixed from the start of the
recursion. Once a term becomes inactive, hold its data fixed as in
Section~\ref{sec:holding-terms-and-extending-the-space}. Held and active
terms are optimized together, with a single $l_q$ and a single weight
penalty at each scale. By \eqref{pr:separation} each new top scale
lies below the preceding ordinary cutoff. Thus the ranges in item~2
are disjoint across levels and at most two terms share a scale.
The coefficients of $x(e)$ in the columns of $\mathcal H(e)$ have
squared sum at most $2U_k^{-10}$ by geometric summation. Thus
$\Omega=\Omega_0+x(e)d_u^\top$ with $\|d_u\|\le2$ in all active terms.

\subsection{Normalization}\label{sec:normalization}
For common floors $m_j$ put $u_j=\max(1,m_j/2)$ and
\begin{equation}\label{pr:norm}
 J_\flat=J+F^\top\diag(u_j^p-1)F,\qquad
 \mathcal J=J_\flat+\mathcal H(0)+B_0/U_k .
\end{equation}
Normalize by $y\mapsto\mathcal J^{1/2}y$, $V\mapsto\mathcal J^{-1/2}V$,
$F\mapsto F\mathcal J^{-1/2}$ and congruence, preserving labels. Require
\begin{equation}\label{pr:V}
 \mathcal J\preceq VV^\top\preceq C_1\mathcal F(\mathcal J,B_0)
 \qquad(C_1\ge1\text{ fixed}).
\end{equation}

\begin{lemma}\label{pr:normal}
All active terms satisfy \eqref{pr:vector} and
$N_u^{-1}\succeq c_0\mathcal J$ even with independent labels in the
columns and row weights. Ordinary terms also satisfy
$N_u^{-1}\succeq c_0(\mathcal J+B_0/q)$. In normalized coordinates,
\begin{equation}\label{pr:normalized}
 \begin{gathered}
 \|\diag(u_j^{p/2})F\|\le1,\qquad\|V\|^2\le C_1 f(U_k),\\
 \|B_0\|\le U_k,\qquad \|\mathcal H(0)\|\le1,\qquad
 \|x_k\|^2\le U_k^{10}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The base and rows dominate $J_\flat$. By the column bound,
for any $0<\lambda\le1$,
\begin{equation}\label{pr:anchor}
 \mathcal H(e)\preceq (1+\lambda)\mathcal H(e')
             +4\lambda^{-1}U_k^{-10}[x(e)-x(e')]^2.
\end{equation}
Take $e=0$ and $\lambda=1$. Thus $Y_q(e')/q$ dominates
$c_0(\mathcal H(0)+B_0/q)$ in the ordinary range. At higher scales
apply this at $U_k$ to the fixed regularizer. Now use
\eqref{pr:f-dom} at $\min(q,U_k)$. The normalized bounds follow
from \eqref{pr:norm}--\eqref{pr:V} and \eqref{pr:history}.
\end{proof}

\begin{proposition}[Changing the scale]\label{pr:descent}
For $k>k_*$ choose any candidate clock $N'$ at level $k-1$.
Write $U'=U_{k-1}(N')$ and $Q'=Q_{k-1}^{\rm top}(N')$.
Hold the old ordinary terms above $U'$ and all old terms of item~2.
Take any old label $c$ as the new anchor. Extend the physical space
as in Section~\ref{sec:holding-terms-and-extending-the-space}, keeping
the floors fixed. Under \eqref{pr:penalty}, the comparisons
\eqref{pr:compare} hold on old labels with $v=C(U')^{-.001}$.
At $c$ the uncut prices, their derivatives on old labels and the
optimal extra weights agree. Normalization and \eqref{pr:V} can be
maintained through this change and through subsequent increases
of penalties or common floors.
\end{proposition}

\begin{proof}
Fix an admissible sequence of extra weights in \eqref{pr:price}.
We first compare the two objectives for this same trial. Work before
the change of coordinates, identifying old forms with their zero
extensions. The auxiliary identity in a denominator contributes
nothing to a trace with zero-extended columns. Holding an old term
leaves its uncut trace unchanged. In the cut price it removes the
current cut penalty from that term, which can only decrease the
negative trace. On the surviving terms the comparison for transported
cuts follows from \eqref{pr:penalty} and
Section~\ref{sec:holding-terms-and-extending-the-space}.

For $q\le U'$ the old and new $B(q)$ agree, even when $q\ge q_k^0$.
Consequently \eqref{pr:history} and \eqref{pr:ordinary} give the exact
change
\[
 Y_q^{\rm new}(e)-Y_q(e)=q(U')^{-10}[x(e)-x(c)]^2 .
\]
For $U'<q\le Q'$ the old ordinary term is held, since $Q'<U_k$.
The new term of item~2 shares its weight and has numerator
$[x(e)-x(c)]^2$ and fixed regularizer $Y^{\rm new}_{U'}(c)/U'$.
The added ordinary numerator and the new item~2 numerator both
vanish to first order at $e=c$. In particular, the new trace and
its derivative are zero there, even though the regularizer may be
nonzero. The trials and their weight penalties are unchanged.
Hence the two uncut
objectives agree to first order at $c$ for every trial. By
Theorem~\ref{pr:optim} the same unique weights maximize both,
and the optimized values and derivatives agree there.

To bound the changes away from $c$, first give the new terms of
item~2 zero numerator. The surviving ordinary terms still satisfy
\eqref{pr:vector} by Lemma~\ref{pr:normal} at the old level.
For the new terms, let $\mathcal J'$ denote the new normalizing
form. The rows and base dominate $J_\flat$, and
\[
 \mathcal H^{\rm new}(0)
 \preceq 2\mathcal H^{\rm new}(c)+4(U')^{-10}[x(c)]^2
\]
by \eqref{pr:anchor}. Thus the regularizer together with the base
and rows dominates a constant times $\mathcal J'$, even with zero
numerator. On the original summand $\mathcal J'$ dominates the
old $\mathcal J$ by \eqref{pr:history} and the decrease of $U_k$.
Its auxiliary block is the identity. By monotonicity of the perspective,
\[
 VV^\top\preceq C_1\mathcal F(\mathcal J',B_0)
 \lesssim (U')^\delta\mathcal J',
\]
where we used \eqref{pr:f-dom} and $B_0/U'\preceq\mathcal J'$.
This proves \eqref{pr:vector} for the new terms since $q>U'$.

Now apply Lemma~\ref{pr:newcol} with $\xi=1/U'$.
The old numerator gains a column with squared coefficient
$q(U')^{-10}\le (U')^{-9}$, and each new term starts at
$q>U'\ge\xi^{-.01}$. Combining the lemma with the cut comparison
above gives \eqref{pr:compare}.

The upper bound in \eqref{pr:V} also survives increased floors,
positive penalties and normalization by congruence. After matching
slopes on old labels, append a square root of
$C_1\mathcal F(\mathcal J',B_0)-VV^\top$ to $V$ in the current
coordinates. This restores both bounds in \eqref{pr:V}. Extend old
labels and anchors by zeros, preserving all restricted derivatives.
\end{proof}

\subsection{Recovering the three bounds}\label{sec:entry}

We can now explain why the price has the right size for
Proposition~\ref{prop:root}. Use its data at $k=k_r$ with $N=d$,
$U=d^{10}$ rounded up, $J=I$, floors one and
\[
 VV^\top=\mathcal F(I+B_0/U,B_0),\quad
 a=c=0,\quad t=R=0,\quad t_*=1.
\]
Start with zero additional penalty. The accumulated $G$ of
Section~\ref{sec:posterior} has already entered through the choice
of coordinates. A cut adds $d^{100}P_S$.

\begin{lemma}\label{lem:entry}
At the uncut zero label all extra row weights vanish. We have
$Y_U(0)\preceq C H$ and $D_S(0)\lesssim\mathcal D(S)$. Consequently
\begin{equation}\label{eq:post-test}
 x(e)^\top y+|z^\top y|\le M c_S(e)\qquad\text{for every }e
\end{equation}
implies \eqref{eq:post-three} with an absolute change of multiplier.
\end{lemma}
\begin{proof}
By \eqref{pr:ordinary}, $Y_s=Y_s(0)\preceq CH$ at every scale,
since $\sum_j T_j B_j\preceq CD$ and $g(v)\lesssim v$. For any trial of
\eqref{pr:price} put $l=l_s$, $P=I-E_l$ as in
\eqref{eq:root-cost}. Relative to no cut and zero extra weights, the decrease
of the trace at scale $s$ is at most
\begin{equation}\label{eq:post-resolvent}
 \tr\big(h_s(Y_s)-h_s(P^{1/2}Y_sP^{1/2})\big)
 \le\tr(E_l h_s(Y_s))\lesssim s^{1-\beta}\tr(E_l D_0),
 \quad h_s(v)=\frac{v}{1+v/s}.
\end{equation}
Use \cite[Corollary~2.3]{HP} with $P^{1/2}$, operator monotonicity and
$h_s(Cv)\lesssim s^{1-\beta}v(1+v)^{\beta-1}$.
Insert $\tr(E_l D_0)\le\mathcal D(S)+2a_0\sum l_j$. Since
$a_s s^{1-\beta}=s^{-.24}\le\lambda_s$, the penalty at the
same scale absorbs the second term for
$a_0$ sufficiently small. Sum the first terms using $\sum_s s^{-.24}<\infty$
on dyadic scales. Taking $S=0$ proves the first claim since
$\mathcal D(0)=0$. The general bound follows by maximization.

By \eqref{pr:convex}, Lemma~\ref{pr:lip} and the bounded derivative
of $\psi$, $c_S(w,b)\lesssim K_S+\|w\|^2+\|b\|_1$.
In \eqref{eq:post-test} take zero, a vector of length $\sqrt{K_S}$
along $V^\top y$, and signed row labels of length $K_S$.
This gives the three bounds since
$VV^\top\succeq f(g(D))\succeq c h_0(D)$ by \eqref{pr:fg}.
\end{proof}

\section{Passing an input to a smaller scale}\label{sec:descent}

Passing from $k>k_*$ to $k-1$ changes the input metric. Remove
directions that become expensive and store them in auxiliary
coordinates so the original input can be recovered exactly.

\subsection{Data on a short list}\label{sec:data-on-a-short-list}
Work in the normalized coordinates of Section~\ref{sec:scales}, keeping the original
coordinates at the root where $\mathcal J=I+O(d^{-8})$. Write
\[
 F_a=\diag(Q_j(a)^{p-1})F,\quad
 W_a=\diag(Q_j(a)^{p/2})F,\quad A_a=I+VV^\top+W_a^\top W_a .
\]
Fix $c$ and allow $a$ (the profile) to depend on the initial atom.
Assume, up to absolute factors, for $B_*\ge2$
\begin{equation}\label{de:profile}
 \begin{gathered}
 B_*^{-1}\le Q_j(a)/Q_j(c)\le B_*,\qquad
 D_{m_j}(b_j(c)),\,D_{m_j}(b_j(a))\le B_*^p u_j^p,\\
 \|x(c)\|+\|x(a)\|+d(a,c)\le N^{.04},\qquad
 B_*\le(\log h)^{.00001}.
 \end{gathered}
\end{equation}
Use $\rho=N^{100}$, $M_q^*=N_q^{-1}$ and $U_q^*=N_q(Y_q/q)N_q$
in each active term, at the uncut optimizer for $c$ unless specified.
The top term at $Q_k^{\rm top}$ belongs to item~2 off the root
and is ordinary at the root. For each short-list input $v=\bar a_i$ require
\begin{equation}\label{de:input}
 v^\top M_{\rm top}^* v\le1+N^{-.1},\qquad
 \|F_c v\|_\infty\le N^{-10^6 g_k}.
\end{equation}
At the root use $a=c=0$ and row bound $d^{-1/3}$. These bounds
follow from the assumptions of Proposition~\ref{prop:root}
and Lemma~\ref{lem:entry}.
Even using $a,c$ independently in rows and columns and reoptimizing,
\begin{equation}\label{de:bound}
 \|M_q^*\|\le N^{12}.
\end{equation}
Indeed $J\preceq 2I$, mandatory rows cost $O(B_*^p)$ and extra
weights cost $O(q^\sigma)$ by \eqref{pr:cap}. Off the root, on
ordinary scales,
\[
 B(q)\preceq\Big(1+\sum_{j\le k}T_j+U_k\Big)B_0,\qquad
 \Big(1+\sum_{j\le k}T_j+U_k\Big)\|B_0\|\le N^{o(1)}
\]
by \eqref{pr:separation}, \eqref{pr:normalized} and $U_k=N^{o(1)}$.
For $e=a,c$, \eqref{pr:anchor} with $e'=0$ gives
$\|\mathcal H(e)\|\lesssim 1+U_k^{-10}N^{.08}$. At $c_k^\circ$
the same bound with $\|x_k\|^2\le U_k^{10}$ gives $O(1)$.
Thus the regularizer in item~2 has norm $N^{o(1)}$, and both types
of numerator divided by $q$ have norm $O(N^{.08}+N^{o(1)})$.
At the root all terms are ordinary and their numerators have norm
$O(d^2)$ by the spectral bound in Section~\ref{sec:the-active-terms}.
Since $q\le d^{10}$ up to rounding and $\sigma<1$, this proves
\eqref{de:bound}.

For a basis matrix $L$ of $S$ set
\[
 T_q(S)=q^\gamma\tr\big((L^\top N_qL)^{-1}L^\top U_q^*L\big)
       =q^{\gamma-1}\tr(P_{N_q^{1/2}S}N_q^{1/2}Y_q N_q^{1/2}),
\]
with $T_q(0)=0$. The corresponding optimized cut increment satisfies
\begin{equation}\label{de:angular}
 \sum_{\rm active} T_q(S)\le2D_S .
\end{equation}
In fact the nonzero eigenvalues of $\rho N_q^{1/2}P_SN_q^{1/2}$
are at least one by \eqref{de:bound}. The inverse decreases by at least
$\tfrac12 N_q^{1/2}P_{N_q^{1/2}S}N_q^{1/2}$. Try the old optimizer.

\subsection{Choosing the clock}\label{sec:choosing-the-clock}
Fix a candidate $N'$ at level $k-1$ and put
$q_*=\lceil(N')^{b_k}\rceil_{\rm dyadic}$, $U'=U_{k-1}(N')$.
Every candidate satisfies
\[
 q_k^0\le q_*\le T_k< U_k,\qquad T_{k-1}<U'<T_k .
\]
The first chain follows from $b_k<e_k$ and the extreme clocks.
For the second use the separation at level $k-1$ and
$\log U'\le 2(\log N')^{.4}<e_k\log\overline N_{k-1}$.
On the band $q_k^0\le q\le T_k$ all earlier coefficients have
reached $T_j$ and all later coefficients vanish. Hence
\begin{equation}\label{de:band}
 \begin{aligned}
 Y_q(c)&=W+qZ,\qquad W=B_0+\sum_{j<k}T_j B_j+[x(c)]^2,\\
 Z&=\mathcal H(c)+B_k,\qquad R_q=M_q^*-W/q .
 \end{aligned}
\end{equation}
Here $W$ and $Z$ are fixed on the band. We have $R_q\succeq J+Z$,
and $R_q$ is nondecreasing because the extra weights are nondecreasing.

At most two singular values of $R_q^{-1/2}W^{1/2}$ can reach
$(U')^{.01}$. Indeed, before any coordinate changes,
$g(D)\preceq g(\overline N_k^{10})I+B_k$. This inequality persists
with $J$ in place of $I$ under congruences, zero extensions and
positive additions to the base. Each $B_j$ is bounded by the
transported $g(D)$. Thus
\[
 \begin{aligned}
 0\preceq W-[z]^2-[x(c)]^2
 &\preceq\Big(1+\sum_{j<k}T_j\Big)
                \big(g(\overline N_k^{10})J+B_k\big)\\
 &\preceq (U')^{.004}R_q
 \end{aligned}
\]
by \eqref{pr:separation} and the sum estimate following it.
After conjugation by $R_q^{-1/2}$ the two removed columns contribute
rank at most two. All but the two largest squared singular values
are therefore at most $(U')^{.004}<(U')^{.02}$.

For each candidate evaluate the singular values at its $q_*$.
Their squares are the eigenvalues of $W^{1/2}R_{q_*}^{-1}W^{1/2}$.
All candidates use the same parent matrices and weights, so each
ordered singular value is nonincreasing as $N'$ grows.
The three intervals $[(U')^{.01},q_*]$ are ordered and disjoint.
For $h'=\log N'$ the next lower endpoint has logarithm
$(h')^{40+o(1)}\gg b_k h'$. Each of the first two singular values
can therefore exclude at most one candidate. Choose the first
candidate for which neither value lies in the indicated interval.
For $C_q=N_q^{1/2}$ each eigenvalue of $C_{q_*}WC_{q_*}$
has the form $s^2/(1+s^2/q_*)$ for a singular value $s$ of
$R_{q_*}^{-1/2}W^{1/2}$, by $M_{q_*}^*=R_{q_*}+W/q_*$.
It is consequently $\le(U')^{.02}$ or $\ge q_*^{.85}$.

\subsection{Removing large directions}\label{sec:removing-large-directions}
Descend once from $Q_k^{\rm top}$ to $q_*$. Use
\[
 L_q=Y_q(c)\quad(q>T_k),\qquad L_q=W\quad(q\le T_k),
 \qquad E_q=\ind_{[q^{.85},\infty)}(C_q L_q C_q).
\]
Call the incoming cut $S$ good for $q$ if
$\tr(P E_q)\le q^{-.04}$, $P=P_{C_qS}$. Then a shift exists with
\begin{equation}\label{de:shift}
 H_q=(I-E_q)H_q E_q,\qquad \|H_q\|\le2q^{-.02},\qquad
 C_q(I+H_q)E_q\perp S .
\end{equation}
Indeed take $H_q=-(I-E_q)P(I-E_qPE_q)^{-1}E_q$.
Then $(I+H_q)E_q=(I-P)(I-E_qPE_q)^{-1}E_q$ and
$\|PE_q\|\le q^{-.02}$. A bad cut satisfies
\begin{equation}\label{de:bad}
 D_S(c)\ge\tfrac12 q^{.56}
\end{equation}
since $T_q(S)>q^{\gamma-1+.85-.04}=q^{.56}$ in \eqref{de:angular}.
Use the shift of the next good cut through its incoming change,
then advance to the following shift. Keep the last shift thereafter,
using zero if none exists.

\begin{lemma}\label{de:remove}
At insertion time start with $v$ and successively replace the current
vector $v_0$ by
\begin{equation}\label{de:remove-step}
 v_1=v_0-C_q(I+H_q)p_q,\qquad p_q=E_q C_q^{-1}v_0 .
\end{equation}
Throughout, $\|p_q\|\le2$. For the final residual $v_f$, the old
row weights, and the new anchor $c$, one has on the old component
\begin{equation}\label{de:residual}
 \begin{aligned}
 v_f^\top \big(M_{q_*}^*-W/q_*\big)v_f&\le1+O(q_*^{-.03}+N^{-.1}),\\
 v_f^\top Wv_f&\le (U')^{.03},\\
 \|F_c v_f\|_\infty&\le\|F_c v\|_\infty+Cq_*^{-.02}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Since $C_q^{-1}v_1=(I-E_q)C_q^{-1}v_0-H_qp_q$,
\[
 \|C_q^{-1}v_1\|^2\le(1+4q^{-.04})\|C_q^{-1}v_0\|^2,\qquad
 v_1^\top L_qv_1\le q^{.85}\|C_q^{-1}v_1\|^2 .
\]
Halving $q$ can only decrease the extra weights. Except at the
switch from $2U_k$ to $U_k$ when item~2 is present, we have
\[
 M_{q/2}^*\preceq M_q^*+L_q/q \qquad(q>q_*).
\]
Within item~2 the numerator and regularizer are fixed. For ordinary
$q>T_k$ use $Y_{q/2}(c)\preceq Y_q(c)$, including the step
$2T_k\to T_k$ and any crossing of a threshold $q_j^0$.
For $q\le T_k$ only $W/q$ doubles in \eqref{de:band}.
Thus the relative cost on $v_1$ is at most $q^{-.15}$.
At the switch from item~2 to the ordinary range use
\[
 Y_{U_k}(c)\preceq(1+\epsilon)Y_{U_k}(c_k^\circ)
       +C\epsilon^{-1}[x(c)-x_k]^2,\qquad\epsilon=(2U_k)^{-.04},
\]
by bounded column coefficients. Divide by $U_k$ and use the
regularizer and residual estimate at $2U_k$, losing
$O(\epsilon+\epsilon^{-1}(2U_k)^{-.15})$ when item~2 is present.
The product is $1+O(q_*^{-.04})$, proving the first bounds
by \eqref{de:input}.

At exit $v_f^\top Wv_f\lesssim(U')^{.02}$ by the clock choice
and the removal of the high eigenspace at $q_*$.
Finally $q^{.85}E_q\preceq C_qY_q C_q$ and \eqref{pr:cap} give
\begin{equation}\label{de:row}
 \|e_j^\top F_c C_q E_q\|^2\lesssim q^{.11+\zeta-.85},
 \qquad \|F_c C_q\|\lesssim1 .
\end{equation}
Use $2(p-1)<p$ for the second bound. Sum \eqref{de:remove-step}
over the dyadic scales using \eqref{de:shift}.
\end{proof}

\subsection{The extended input}\label{sec:the-extended-input}
Adjoin a copy of $\ran E_q$ for each removal. In this sum set
\begin{equation}\label{de:newinput}
 v'=\big(v_f,(q^{-.005}p_q)_q\big),\qquad y'=(y_0,(y_q)_q),\qquad Uy'=y_0 .
\end{equation}
The auxiliary part of $v'$ has squared norm $O(q_*^{-.01})$.
Telescoping \eqref{de:remove-step} gives a time-dependent readout
\begin{equation}\label{de:read}
 \mathcal U y'=y_0+\sum_q q^{.005} C_q(I+H_q)y_q,\qquad
 \mathcal U v'=v .
\end{equation}
By \eqref{de:row} and \eqref{de:shift},
$\|F_c(\mathcal U-U)\|_{2\to\infty}\lesssim q_*^{-.015}$.
Normalize by $R=(\mathcal J')^{1/2}$ with new anchor and old floors.
The base increases and $\|B_0+[x(c)]^2\|\le C N^2$
by \eqref{de:profile} and \eqref{pr:normalized} or the root bounds.
Thus $\|R^{-1}\|\le2$, $\|R\|\le N^3$, and
$\rho'=(N')^{7000}$ satisfies \eqref{pr:penalty} by \eqref{pr:clock}.
Use $R^{-\top}\mathcal U^\top S$ before the test and the analogous
space with the updated map afterwards, since $U\mathcal U^\top=I$.

\begin{corollary}\label{de:entry}
The input $v_{\rm in}=Rv'$ at the new level satisfies
\begin{equation}\label{de:long}
 v_{\rm in}^\top M_{\rm in} v_{\rm in}\le 1+O((U')^{-.9}),\qquad
 \|F_c^{\rm new}v_{\rm in}\|_\infty\le (N')^{-10^8g_{k-1}},
\end{equation}
using the new top metric at the anchor $c$ with inherited weights. The
first estimate also holds for the identity.
\end{corollary}
\begin{proof}
Work first before the normalization $R$. The new top term is in
item~2 and has zero numerator at the entry label $c$.
The history update also vanishes there. Since $T_{k-1}<U'<T_k$,
all coefficients below $k$ have reached $T_j$ and those above $k$
vanish at $U'$. On the original summand the regularizer is therefore
\[
 \frac{Y^{\rm new}_{U'}(c)}{U'}
 =\mathcal H(c)+\frac{W}{U'}+\ind_{\{U'\ge q_k^0\}}B_k
 \preceq Z+\frac{W}{U'} .
\]
In particular, when $U'$ crosses $q_k^0$ the extra $B_k$ is already
included in $Z$. By Proposition~\ref{pr:descent} the uncut optimizer
at $c$ is inherited. Since $Q_{k-1}^{\rm top}<q_*$, the new top
weights are at most $l_{q_*}$. Comparing with \eqref{de:band} gives
\[
 R^\top M_{\rm in}R\preceq
          \big(R_{q_*}+W/U'\big)\oplus I_{\rm aux}.
\]
On $v'$ the contribution of $W/U'$ is at most $(U')^{-.97}$ by
\eqref{de:residual}, and that of the auxiliary identity is
$O(q_*^{-.01})$ by \eqref{de:newinput}. Thus the excess over one is
$O(q_*^{-.01}+N^{-.1}+(U')^{-.97})=O((U')^{-.9})$.

For the identity use \eqref{pr:anchor} at the new level to get
\[
 \mathcal H^{\rm new}(0)\preceq
 (1+(U')^{-1})\mathcal H(c)+4(U')^{-9}[x(c)]^2 .
\]
Since $J_\flat+\mathcal H(c)\preceq R_{q_*}$ and
$B_0+[x(c)]^2\preceq W$, the same comparison holds for
$R^\top R=\mathcal J'$ up to a factor $1+(U')^{-1}$.
Finally the new row map applied to $Rv'$ gives $F_cv_f$.
Use \eqref{de:residual}, $.02b_k>10^8g_{k-1}$ and
$\log N'=h^{o(1)}$ for the row bound.
\end{proof}

\subsection{Offsets and endpoints}\label{sec:offsets-and-endpoints}
Undo $R$. With offsets $o_q$ and frozen vector $y_{\rm fr}$
initially zero, use the physical state
\begin{equation}\label{de:offset}
 y_0+\sum_q q^{.005}C_q(I+H_q)(y_q-o_q)+y_{\rm fr}.
\end{equation}
After the incoming change, if ending a piece, freeze by adding
$\mathcal U y'$ to $y_{\rm fr}$ and setting $y'=0$, preserving
the physical state. At each good cut reset $o_q=y_q$ even without
an intervention, then switch shifts before the outgoing change.
Resets are perpendicular to $S$ by \eqref{de:shift} and the
switch multiplies zero. The two adjoint spaces ensure legality
and \eqref{de:read} gives the correct insertions.

\begin{lemma}\label{de:offset-lemma}
Suppose $t_*^{-1}\le(\log h)^{.00001}$ and $\|y'\|\le L'\le(N')^{100}$
at tests and resets after averaging schedules. For the auxiliary
sum $y_{\rm off}$ in \eqref{de:offset}, excluding $y_0,y_{\rm fr}$,
\begin{equation*}
 |x(e)^\top y_{\rm off}|+|z^\top y_{\rm off}|
 \le(N')^{-100}c_S(e),\qquad \|F_a y_{\rm off}\|_\infty\le(N')^{-100}.
\end{equation*}
The physical norm at tests is at most $N^{.2}L'+\|y_{\rm fr}\|$.
Auxiliary movement costs at most $N^{.2}$ times the sum of deterministic
bounds on changes, inputs and resets to zero of $y'$.
\end{lemma}

\begin{proof}
Only bad terms contribute, with $\|y_q-o_q\|\le2L'$. Put
$B=c_S(e)/t_*$. By \eqref{de:bad} and \eqref{pr:charge},
$q^{.56}\lesssim B$ and $d(c,a)+\sqrt{E(a,e)}\lesssim\sqrt B$.
The numerator gives $\|C_q x(c)\|+\|C_q z\|\lesssim\sqrt q$
(using also the regularizer for $z,x_k$ in item~2).
Further, $\|A_a^{1/2}C_q\|\lesssim B_*^p q^{\delta/2}$ by
\eqref{pr:vector} and $W_c^\top W_c\preceq N_q^{-1}$.
Use the label norm at $a$ for $a-c$ and for $e-a$ except rows
with $|\Delta b_j|>Q_j(a)/4$. Including $x(c),z$, the cost per
bad term is at most
\[
 CL'B_*^3(q^{.505}+q^{.006}\sqrt B)\lesssim L' B_*^3 q^{-.055}B
\]
by \eqref{pr:row}--\eqref{pr:metric} and \eqref{de:profile}.
Remaining rows have $\sum|\Delta b_j|Q_j(a)^{1-p}\lesssim E(a,e)$
and $\|F_a y_{\rm off}\|_\infty\lesssim L'B_*q_*^{-.015}$
by \eqref{de:row} and \eqref{de:shift}. Sum geometrically using
$q_*\ge(N')^{b_k}$ and $B_*^3/t_*=(N')^{o(1)}$.

Resets sample successive $y_q$, charging each intervening increment
at most once per term. Use $\|C_q(I+H_q)\|\lesssim1$ and
$\sum_q q^{.005}\lesssim N^{.05}$.
\end{proof}

\paragraph{Where to end a piece.}
Compute shifts on the whole list, including suppressed cuts.
Suppose each gap between divisions, also the initial and final gaps,
has at most $n_0$ designated inputs. Without accuracy use one piece.
With accuracy freeze at the last division where the designations end.
If there is none, omit all designated inputs.

For each term freeze at the last division at or before its last good
cut (or the start if necessary) and keep the extended state zero
through that cut's outgoing change, omitting intervening inputs.
Skip terms with no good cut. Merge coincident starts by taking the
furthest end. The resulting zero intervals lie in distinct gaps.
If the last good cut is a division, reset immediately after freezing.
Thus offsets vanish at the end, with $O(1+\log N)$ pieces and
$O((1+\log N)n_0)$ omissions. Normalized terminal errors $N^{-1000g_k}$
give accumulated frozen and final norms at most $N^{-900g_k}$ by
\eqref{de:read}.

\section{One input metric for all profiles}\label{sec:common-input}

At the new level $N,h,k$ of \eqref{de:long} take $\mathcal J=I$,
$c^\circ=c_k^\circ$ and unchanged floors. This includes a fresh start
with $B_0=B_j=0$, $z=F=0$, $J=V=I$, zero anchor, no earlier terms
and zero weights.

Take any family of profiles $a$, including $c$, with
\begin{equation}\label{de:anchor}
 d(c^\circ,a)^2\le N^{.01}.
\end{equation}
Raise the common floors by \eqref{pr:raised}, with $Q_j(a)/Q_j(c)\in[1/B,B]$,
$A\ge4$, $2AB^2\le B_*$ as in \eqref{de:profile}. At the anchor before
the increase assume $F^\top\diag(D_{m_j}(b_j(c^\circ)))F\preceq N^{.001}I$.
This follows for inherited data from the previous \eqref{de:profile},
the clock relation and $\|R^{-1}\|\le2$.

Let $G$ be a common positive penalty of rank at most $N^3$.
Use long inputs $v$ satisfying \eqref{de:long}, possibly scaled by
factors in $[0,1]$, with $v^\top Gv\le N^{-100}$.
The new normalization $\mathcal J_b$ including $G$ and the raised
floors satisfies
\begin{equation}\label{de:newnorm}
 I\preceq\mathcal J_b-G\preceq N^{.1}I .
\end{equation}
Indeed \eqref{pr:excess} and its proof bound row ratios to the anchor
by $N^{.02}$ in either direction. Use the anchor row form bound and
$m'_j\le\max(m_j,Q_j(c))$. Before renormalizing,
\begin{equation}\label{de:newsize}
 \|V\|+\|x(c^\circ)\|+\|z\|\le N^{.001},\qquad
 \|x(a)\|\le N^{.02},
\end{equation}
by \eqref{pr:normalized}, $\|x(c^\circ)\|^2\le U_k^{10}$ and
\eqref{pr:excess} in the anchor norm. Renormalize and extend $V$
by Proposition~\ref{pr:descent}. This gives \eqref{de:profile}.

For each $a$ optimize jointly at $a$ except in ordinary and item~2
columns, which use $c$. Write $M_{{\rm top},a}$ for its top metric
before renormalizing.

We will use the following elementary factorization twice. Given
$B\succ0$ and columns $X=[a_i]_i$, put
\begin{equation}\label{de:parallel}
 L=\big(B+(XX^\top+\tau^2I)^{-1}\big)^{-1/2},\qquad \tau=N^{-5g_k}.
\end{equation}
Then $LBL\preceq I$, $L^2\preceq XX^\top+\tau^2I$ and
$\|L^{-1}a_i\|^2\le a_i^\top Ba_i+1$, since $[a_i]^2\preceq XX^\top$.

\begin{proposition}[A common input map]\label{de:common}
For at most $N^{4g_k}$ inputs set
$\bar a_i=\mathcal J_b^{1/2}a_i/(1+U_k^{-.2})$.
These satisfy \eqref{de:input} and a single map gives
\begin{equation}\label{de:jin}
 \begin{gathered}
 \bar a_i=J_{\rm in}u_i,\qquad\|u_i\|\le3,\qquad
 J_{\rm in}J_{\rm in}^\top
 \preceq\mathcal J_b^{1/2}M_{{\rm top},a}^{-1}\mathcal J_b^{1/2},\\
 \|F_c J_{\rm in}\|_{2\to\infty}\le N^{-2g_k}
 \end{gathered}
\end{equation}
with $F_c$ in the normalized coordinates.
\end{proposition}

\begin{proof}
\emph{Changes of weights.}
Before adding $G$ and raising the floors, the inherited weights
$l^0$ are optimal at the entry anchor $c^\circ$ by
Proposition~\ref{pr:descent}. Indeed, the uncut objective at
$c^\circ$ is unchanged for every admissible weight sequence,
including on scales shared by a held term and a new term.
At a fresh start zero weights are optimal.
Adding $G$ costs $O(N^3(Q_k^{\rm top})^\gamma)\le O(N^{3.1})$
by rank. Move to $a$ by Lemma~\ref{pr:weight-stability}. Raising floors
does nothing there, and switching columns costs
$O(\|a-c\|_a^2)=O(N^{.02})$ in squared distance by
\eqref{pr:column} and its proof. Thus
\[
 d_l(l^0,l^a)^2\lesssim N^4,\qquad
 \|l_{Q_k^{\rm top}}^a-l_{Q_k^{\rm top}}^0\|_2\le N^4 .
\]
Indeed by \eqref{pr:cap}, $\lambda_q^{-1}(1+Cq^\sigma)^{1-\nu}\le N$
at $q=Q_k^{\rm top}$.

Put $B=M_{\rm in}+G$. Uniformly in $a$, for $w^\top Bw\le2$,
\[
 w^\top(M_{{\rm top},a}-B)w
 \lesssim N^{-.06}+N^5\|F_{c^\circ}w\|_\infty .
\]
Indeed $\|w\|+\|W_{c^\circ}w\|=O(1)$ by Lemma~\ref{pr:normal} and
the mandatory weights. The new column costs
$\|x(c)-x(c^\circ)\|^2\|w\|^2/Q_k^{\rm top}=O(N^{-.06})$.
For $s_j=Q_j(c^\circ)$ and row distance $\delta_j$ from the anchor,
\eqref{pr:floor} bounds the mandatory weight change by
$C\delta_j(N^{.02}s_j)^{3p/2-1}$. Split
$s_j^{3p/2-1}=s_j^{p-1}s_j^{p/2}$ and apply Cauchy--Schwarz to
both weight changes. This proves the display. On the $a_i$ it
gives \eqref{de:input} by \eqref{de:long} and $Q_j(c)/s_j\le N^{.02}$.

Now take $L$ from \eqref{de:parallel} in the original coordinates.
Since $\|F_{c^\circ}\|\le\|W_{c^\circ}\|\le N^{.001}$, we have
\[
 \|F_{c^\circ}L\|_{2\to\infty}
 \le N^{2g_k}N^{-10^8g_k}+\tau N^{.001}\le N^{-4g_k}.
\]
Use the metric comparison on $w=Lz$ for every unit $z$. This gives
$L M_{{\rm top},a}L\preceq(1+N^{-.05})I$ simultaneously. Thus
$J_{\rm in}=\mathcal J_b^{1/2}L/(1+U_k^{-.2})$ works with
$u_i=L^{-1}a_i$. The row bound again uses $Q_j(c)/s_j\le N^{.02}$.
\end{proof}


\section{Covariances at large ranks}\label{sec:covariances}

Work in \eqref{de:profile}--\eqref{de:input}, with $t_*^{-1}\le(\log h)^{.00001}$.
Absorb fixed factors into $B_*$ so $W_a^\top W_a\preceq B_*^pW_c^\top W_c$.
The inputs travel through a common covariance $G$.
Adding an independent factor with covariance $R_o$ cancels the
expensive part of $G$ for each profile $o$. The same sum will serve
at arbitrary endpoints.

\subsection{The covariance series}\label{sec:the-covariance-series}

Use the ordinary terms through $U_k$, followed off the root by item~2 through
$Q_k^{\rm top}$. At their joint optimizer without a cut put
\begin{equation}\label{eq:cov-series}
 K=N_1+\sum_{q\le Q_k^{\rm top}}U_q^*,\qquad
 T(S)=\sum_{q\le Q_k^{\rm top}}T_q(S).
\end{equation}
Unmarked quantities use $c$. Hats use $a$ except in the columns of
this series, which keep $c$. Both optimize all terms jointly. Write
$b$ for the row label and split $K=K_{<L}+K_{\ge L}$, keeping
$N_1$ in the first part. For a basis matrix $L_S$ put
\begin{equation}\label{eq:cov-trace}
 E(A,B,C;S)=\|A^{1/2}B L_S(L_S^\top C L_S)^{-1/2}\|_{\rm HS}^2 .
\end{equation}
We use $A\succeq0$ and $C$ positive on $S$, with value zero at $S=0$.
When $B=C=RR^\top$ this equals $\tr(R^\top A R P_{R^\top S})$.

\begin{lemma}\label{lem:cov-series}
In either calculation, omitting hats,
\begin{equation}\label{eq:cov-3}
 N_q\preceq CK,\qquad N_q\preceq CK_{<L}\ (q<L),\qquad
 A_b\preceq C f(Cq)M_q^*\preceq C'q^\delta M_q^* .
\end{equation}
For any row $g^\top$ of $F_b$ and $L\ge2$,
\begin{align}
 \|K_{\ge L}^{1/2}g\|+\|A_b^{1/2}K_{\ge L}g\|&\lesssim L^{-.43},\label{eq:cov-4}\\
 \|A_b^{1/2}K_{<L}^{1/2}\|^2&\lesssim f(CL)\log(2L),\notag\\
 \|W_bK_{<L}^{1/2}\|^2+\|K_{<L}\|&\lesssim\log(2L).\label{eq:cov-5}
\end{align}
Both terms on the left of \eqref{eq:cov-4} are $O(1)$ for the full series.
For a sum $B$ of any subset of the tail and $C_0\succeq\tau K$,
\begin{equation}\label{eq:cov-6}
 E(A_b,B,C_0;S)\lesssim\tau^{-1} L^{\delta-\gamma} T(S).
\end{equation}
For a subset of the full series the bound is
$O(\tau^{-1}(\varrho+T(S)))$, $\varrho=\dim S$. It suffices that $C_0$ dominate
$\tau$ times the initial sum through the last term used, on $S$ only.
\end{lemma}

\begin{proof}
Both $Y_q$ and $M_q^*-Y_q/q$ increase within either part of the series.
Thus $N_{2q}\preceq(M_q^*-Y_q/(2q))^{-1}\preceq N_q+U_q^*$ by
$(1-x/2)^{-1}\le1+x$ on $[0,1]$. At the transition use
$N_{2U_k}\preceq C N_{U_k}$ since
$Y_{U_k}(c)\preceq2Y_{U_k}(c_k^\circ)+C[x(c)-x_k]^2$.
Summing gives the first two comparisons. For the third,
$W_b^\top W_b$ is covered by the base and mandatory weights. For $VV^\top$
apply \eqref{pr:V}, $f(s)\le f(q)(1+s/q)$ and Lemma~\ref{pr:normal},
using $U_k$ in place of $q$ in item~2.

Now $0\preceq U_q^*\preceq N_q$ and, by \eqref{pr:cap} and \eqref{eq:cov-3},
\[
 g^\top U_q^*g\lesssim q^{.11+\zeta-1},\qquad
 U_q^* A_b U_q^*\preceq Cq^\delta U_q^* .
\]
Sum geometrically for \eqref{eq:cov-4}. Sum
$A_b\lesssim f(Cq)M_q^*$ and $I+W_b^\top W_b\lesssim M_q^*$
after conjugating by $N_q^{1/2}$ for \eqref{eq:cov-5}.
Each $U_q^*$ contributes at most
$C\tau^{-1/2}q^{(\delta-\gamma)/2}\sqrt{T_q(S)}$ to the norm
in \eqref{eq:cov-trace} since $C_0\succeq c\tau N_q$ on $S$.
Use Cauchy--Schwarz. The initial $N_1$ costs $O(1)$ per row
and $O(\sqrt{\varrho/\tau})$ in this norm by \eqref{eq:cov-3}.
\end{proof}

Let $T=\lceil(\log h)^{10000}\rceil_{\rm dyadic}$ and
$J_1=\lceil h^{1000}\rceil_{\rm dyadic}$. The first denotes a scale,
whereas $T(S)$ denotes the sum in \eqref{eq:cov-series}. We have
\begin{equation}\label{eq:cov-7}
 T(S)\le2D_S(c),\qquad
 \widehat T(S)\lesssim D_S(a)+t_*d(c,a)^2+T^\gamma.
\end{equation}
Apply \eqref{de:angular}. For the hatted estimate first change the
columns from $a$ to $c$ at $q\ge T$. By \eqref{pr:column} and
Lemma~\ref{pr:normal} the square root of the full cut increment changes by
$O(T^{-.06}\|a-c\|_a)\lesssim\sqrt{t_*}d(c,a)$.
Below $T$ the rank-one column changes cost $O(\sum_{q<T}q^\gamma)
=O(T^\gamma)$ in every trial by Lemma~\ref{pr:tangent}.
At a pair sum ranks and scores over its two spaces.

\subsection{Two common input maps}\label{sec:two-common-input-maps}

Write
\[
 B=K_{<T},\quad C=K_{<J_1}-B,\quad H=K_{\ge J_1},\quad
 D=\widehat K_{<J_1},\quad A_0=B+C+D,\quad H_0=H+\widehat K_{\ge J_1}.
\]
Use the parallel sum $\Pi=A_0:H_0\preceq A_0,H_0$, defined by
$x^\top\Pi x=\inf_y\{(x-y)^\top A_0(x-y)+y^\top H_0y\}$.
With $\chi_0=(\log h)^{.08}$, $\chi=\exp((\log h)^9)$,
\begin{equation}\label{eq:cov-8}
 \begin{aligned}
 \|A_a^{1/2}B^{1/2}\|^2&\lesssim(B_*^p+f(C T))\log(2T)=o(\chi_0),\\
 \|A_a^{1/2}A_0^{1/2}\|^2&\lesssim(B_*^p+f(C J_1))\log(2J_1)=h^{o(1)},\\
 \|A_a\|+\|K\|+\|\widehat K\|&\ll\chi^{.1}.
 \end{aligned}
\end{equation}
Indeed use \eqref{eq:cov-5}, $W_a^\top W_a\preceq B_*^pW_c^\top W_c$,
$f(T)=(\log h)^{o(1)}$, and \eqref{pr:normalized}, \eqref{de:profile} for the last bound.

\begin{lemma}\label{lem:cov-input}
Suppose $[L_0]^2=L_0L_0^\top\preceq C_4 K,C_4\widehat K$.
Set $L_b=BK^{-1}L_0$ and $L_f=(B+C)K^{-1}L_0$. Then
\begin{equation}\label{eq:cov-9}
 \begin{aligned}
 [L_b]^2&\lesssim D+C+\Pi,& [L_b]^2&\lesssim B,\\
 [L_f]^2&\lesssim D+\Pi,& [L_f]^2&\lesssim B+C .
 \end{aligned}
\end{equation}
For $C_0\succeq\tau A_0$, $0<\tau\le1$,
\begin{equation}\label{eq:cov-10}
 E(A_a,\Pi,C_0;S)\lesssim\tau^{-1}J_1^{-.7}(T(S)+\widehat T(S)).
\end{equation}
\end{lemma}

\begin{proof}
For $0\preceq P\preceq K$, $[PK^{-1}L_0]^2\lesssim P$.
Subtracting the complementary map from $L_0$ also bounds the
square by $O(U+H_0)$ with $U=D+C$ for $L_b$, $U=D$ for $L_f$.
It is therefore $O(A_0:(U+H_0))=O(\Pi+U)$ since
$\|U^{1/2}y\|^2\le2x^\top Ux+2(x-y)^\top A_0(x-y)$.

For \eqref{eq:cov-10} use $\Pi A_a\Pi\preceq h^{o(1)}\Pi$ by \eqref{eq:cov-8}.
Compression to $S$ only increases the parallel sum, since
one restricts the infimum to $y\in S$. Thus
\[
 \tr((A_0)_S^{-1}\Pi_S)\le
 \tr\big(((A_0)_S+(H_0)_S)^{-1}(H_0)_S\big),
\]
by $(A:B)=A(A+B)^{-1}B$ with $A\succ0$. The denominator dominates
each compressed $N_q$ up to constants by \eqref{eq:cov-3}.
Thus the right side is $O(J_1^{-\gamma}(T(S)+\widehat T(S)))$.
\end{proof}

\subsection{Cancellation between the factors}\label{sec:cancellation-between-the-factors}

For the rest of this subsection and the next, work off the root.
Set $L_0=J_{\rm in}$ from \eqref{de:jin}, so \eqref{eq:cov-3} gives the
hypothesis of Lemma~\ref{lem:cov-input}. Put $L_h=HK^{-1}L_0$. Thus
$L_0u_i=L_fu_i+L_hu_i$. For small fixed $s>0$ and $\tau=T^{-1/4}$ set
\begin{equation}\label{eq:cov-11}
 \begin{aligned}
 G&=C+\tau B+s[L_b]^2,& R_o&=D+C+\Pi+\tau B-s[L_b]^2,\\
 L&=G+R_o=D+2C+\Pi+2\tau B .
 \end{aligned}
\end{equation}
By \eqref{eq:cov-9}, $R_o$ dominates $(D+C+\Pi+\tau B)/2$ and
$[L_f]^2\lesssim G$ since $L_f=L_b+CK^{-1}L_0$.
Thus $G^{1/2}$ alone carries all free inputs with bounded preimages.
Set
\[
 A^\sharp=I+VV^\top+B_*^p W_c^\top W_c\succeq A_a,\quad
 D_c=2G^{-1/2}CA^\sharp CG^{-1/2},\quad
 \Lambda_1=I+Y_1(c)/J_1 .
\]
For $\varrho=\dim S$ put
\begin{equation}\label{eq:cov-13}
 b_c(S)=\min\{\chi \varrho,\varrho+t_*T(S)\},\quad
 b_o(S)=\min\{\chi \varrho,\varrho+t_*T(S)+\widehat T(S)\}.
\end{equation}

\begin{theorem}\label{thm:cov-shared}
For every $S$,
\begin{equation}\label{eq:cov-14}
 \begin{aligned}
 G^{1/2} A_aG^{1/2}&\preceq D_c+\chi_0I,&
 \tr(D_c P_{G^{1/2}S})&\lesssim b_c(S),\\
 E(A_a,L,L;S)&\lesssim b_o(S).
 \end{aligned}
\end{equation}
For the common and joint forms we have
\begin{equation}\label{eq:cov-15}
 \max\big\{\|D_c\|,\ \|(A^\sharp)^{1/2}G^{1/2}\|^2,\
 \|A_a^{1/2}[G^{1/2},R_o^{1/2}]\|^2\big\}
 \le\chi_f=\exp((\log\log h)^7).
\end{equation}
Writing $\bar X=\Lambda_1^{1/2}X\Lambda_1^{1/2}$,
\begin{equation}\label{eq:cov-16}
 \bar G,\ \bar L
 \preceq C\log(2J_1)I,\qquad A^\sharp\preceq h^{o(1)}\Lambda_1 .
\end{equation}
\end{theorem}

\begin{proof}
For $q<J_1$ both calculations have $Y_q\succeq Y_1(c)$.
Thus $\Lambda_1\lesssim M_q^*$ by Lemma~\ref{pr:normal}.
Here $I$ includes the common floors in normalized coordinates.
Hence $G,L\lesssim A_0\lesssim\log(2J_1)\Lambda_1^{-1}$.
Also $W_c^\top W_c\lesssim B_*^p I$ by \eqref{pr:normalized} and
\eqref{de:profile}, and $VV^\top\lesssim f(CJ_1)(I+B_0/J_1)
\lesssim f(CJ_1)\Lambda_1$ by \eqref{pr:V}. This proves \eqref{eq:cov-16}.
Use \eqref{eq:cov-8}, also with $A^\sharp$ on $B+C$, and
$CG^{-1}C\preceq C$ for \eqref{eq:cov-15}, since
$\log f(CJ_1)=O((\log\log h)^6)$.

Split the numerator of $E(A_a,L,L;S)$ as in \eqref{eq:cov-11}.
The $[L_b]^2$ terms have canceled. Lemma~\ref{lem:cov-series}
charges $D$ to $\varrho+\widehat T(S)$ and $C$ to
$B_*^p\tau^{-1}T^{\delta-\gamma}T(S)\lesssim t_*T(S)$,
using $A_a\preceq A^\sharp\preceq B_*^pA_c$.
The same bound applies to $\tr(D_c P_{G^{1/2}S})=2E(A^\sharp,C,G;S)$.
For $\Pi$ use \eqref{eq:cov-10} since $L\succeq\tau A_0$.
The term $\tau B$ costs $O(\varrho)$ by \eqref{eq:cov-8}. The caps $\chi \varrho$
follow from \eqref{eq:cov-15}. Finally $P=G-C\lesssim B,G$ gives
\[
 G^{1/2}A^\sharp G^{1/2}\preceq D_c+
 2G^{-1/2}PA^\sharp PG^{-1/2}\preceq D_c+\chi_0I,
\]
as $\|B^{1/2}A^\sharp B^{1/2}\|=o(\chi_0)$.
\end{proof}

\subsection{The measurements used in the reference law}\label{sec:the-measurements-used-in-the-reference-law}

For a factor with form $D_*$ seek a measurement matrix $F_*$ with rows
$\ell^\top$ and parameters $2\le j_\ell\le J_*$ satisfying
\begin{equation}\label{eq:cov-17}
 \|\diag(j_\ell^{-1})F_*\|\le1,\qquad
 \|\ell\|\le j_\ell^{-100},\qquad
 \|D_*^{1/2}\ell\|^2\le j_\ell^{-100}.
\end{equation}
By the unit support we mean $\|F_*y\|_\infty\le1$.
Put $\epsilon_h=(\log h)^{-.05}$.

\begin{proposition}\label{prop:cov-rows}
There are measurements \eqref{eq:cov-17} with $J_*\le(\log h)^3 J_1^{.002}$.
\begin{enumerate}
\item On $G$ they are common, have $j_\ell\le(\log h)^2$, are at most
$h^{-100}$ on each $G^{-1/2}L_fu_i$ and bound the rows of
$F_aG^{1/2}$ on the unit support by $O(\epsilon_h)$. They work for
$D_c$ and the joint form.
\item On $R_o$ they bound the rows of $F_aR_o^{1/2}$ by $O(1)$ on the
unit support and work for both this factor's form and the joint form.
\item For $L=G+R_o$ take $s_1>0$ fixed and small so
$s_1[L_f]^2\preceq L/2$. On $P=L-s_1[L_f]^2$ the unit support bounds
the rows of $F_aP^{1/2}$ by $O(1)$.
Use the form $P^{1/2}(A_a+\Lambda_1)P^{1/2}$.
Also $\|F_aL_f\|_{2\to\infty}\le h^{-100}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any row $g^\top$ of $F_c$,
\begin{equation}\label{eq:cov-18}
 \|L_b^\top g\|\lesssim T^{-.43},\qquad
 \|L_f^\top g\|\lesssim J_1^{-.43}.
\end{equation}
Subtract the complementary part from $L_0$ using \eqref{de:jin}, \eqref{eq:cov-4} and
$[PK^{-1}L_0]^2\lesssim P$ for $0\preceq P\preceq K$.
The corresponding row of $F_a$ is a multiple by at most $B_*^{p-1}$,
giving the last assertion.

On $G$ take $(\log h)^{.1}F_cG^{1/2}$. Its operator norm is
$O((\log h)^{.1}\sqrt{\log(2J_1)})$ by \eqref{eq:cov-5}. Before scaling the row
lengths are $O(T^{-1/8})$ by \eqref{eq:cov-4}, \eqref{eq:cov-18} and $\tau=T^{-1/4}$.
With $A'=A^\sharp+\Lambda_1$ we have $\|(A')^{1/2}Gg\|\lesssim T^{-.2}$.
For $C$ use \eqref{eq:cov-4} and its proof with
$\Lambda_1\lesssim M_q^*$ at $q<J_1$. The same comparison gives
$\|\Lambda_1^{1/2}B^{1/2}\|^2\lesssim\log(2T)$, hence
$\|(A')^{1/2}B^{1/2}\|\lesssim\sqrt{\chi_0}$ by \eqref{eq:cov-8}.
Apply this to $\tau B$ and to $s[L_b]^2$ using
$\|B^{1/2}g\|\lesssim1$, \eqref{eq:cov-9} and \eqref{eq:cov-18}. The $D_c$ length is
$\sqrt2\|(A^\sharp)^{1/2}Cg\|$. These estimates give \eqref{eq:cov-17} with
parameter $(\log h)^2$, even for the sum of $D_c$ and the $A'$ form.
Use \eqref{eq:cov-18} for inputs and the row ratio for the support bound.

For $P=R_o$ or $L-s_1[L_f]^2$, put $A'=A_a+\Lambda_1$.
Each signed summand $\pm U$ in $P$ has $0\preceq U\lesssim P$,
so $UP^{-1}U\lesssim U$. For a row $g_o^\top$ of $F_a$ split
\begin{equation}\label{eq:cov-19}
 P^{1/2}g_o=P^{-1/2}Dg_o+P^{-1/2}(P-D)g_o .
\end{equation}
Split the first part further over $\widehat N_1$ and the
$\widehat U_q^*$ at $q<J_1$. For each such $U$ the family of
$P^{-1/2}Ug_o$ has operator norm $O(1)$ since $F_a U F_a^\top\lesssim I$.
Its row lengths and form lengths $\|(A')^{1/2}Ug_o\|$ are $O(q^{-.43})$
by Lemma~\ref{lem:cov-series}, counting $\widehat N_1$ at one. Scale by $c_7 q^{.0002}$
and take $j_\ell=2q^{.002}$. For small fixed $c_7$ these meet \eqref{eq:cov-17}
with at most half the operator allowance, since
$\sum_q q^{-.0036}<\infty$ on the dyadic grid. The support bound
follows by summing $c_7^{-1}q^{-.0002}$.

Keep the second part as one family. Its operator norm is
$O(B_*^p\sqrt{\log(2J_1)})$ by \eqref{eq:cov-5} and $U\lesssim A_0$.
Row lengths are $O(B_*^p T^{-1/8})$ and form lengths $O(T^{-.18})$.
Indeed for $C,\tau B,s[L_b]^2$ use the common estimates with the row
ratio. For $\Pi$ use $\|\Pi^{1/2}g_o\|\lesssim B_*^p J_1^{-.43}$
and $\|(A')^{1/2}\Pi^{1/2}\|\le h^{o(1)}$ by $\Pi\preceq H_0,A_0$.
Use \eqref{eq:cov-18} on $s_1[L_f]^2$.
Thus $j_\ell=(\log h)^2$ suffices. In the joint form a row supported
on one factor uses only its diagonal block.
\end{proof}

\subsection{The root}\label{sec:the-root}

The root input condition $\|Fv\|_\infty\le d^{-1/3}$ need not survive
the splitting in \eqref{eq:cov-19}. Use $P=(I+B_0/J_1)^{-1}$ and split $v$ into
$Pv$ and $(I-P)v$. The first input has reference coordinates $P^{1/2}v$.

\begin{lemma}\label{lem:cov-root}
At the root $I-P\preceq C H$ with $H=K_{\ge J_1}$, so $(I-P)v$
has a bounded preimage under $H^{1/2}$. Also
\begin{equation}\label{eq:cov-20}
 \begin{aligned}
 E(A_c,P,P;S)&\lesssim \varrho+T(S),&
 \|P^{1/2}z\|&\le\sqrt{J_1},\\
 \|FP^{1/2}\|&\le1,&
 \|FPv\|_\infty&\le h^{-100},\qquad
 \|A_c^{1/2}P f_j\|\lesssim1 .
 \end{aligned}
\end{equation}
Thus a small fixed multiple of $FP^{1/2}$ satisfies \eqref{eq:cov-17} with
$j_\ell=2$ and form $P^{1/2}A_cP^{1/2}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:entry} the uncut extra weights vanish, and
$Y_q(0)\succeq B_0$. At $Q_*=\lceil d^{10}\rceil_{\rm dyadic}$,
$\|Y_{Q_*}(0)/Q_*\|=O(d^{-8})$, so $I-N_{Q_*}\preceq2U_{Q_*}^*$.
Telescoping as in Lemma~\ref{lem:cov-series} gives
\[
 B_0(qI+B_0)^{-1}\preceq I-N_q\preceq2\sum_{r\ge q} U_r^* .
\]
Use $q=J_1$ and \eqref{eq:cov-4} to get
$\|(I-P)^{1/2} f_j\|\lesssim J_1^{-.43}$ and the input bound.
Also $\tr(P_S(I-P))\lesssim J_1^{-\gamma}T(S)$ since $N_q\preceq I$.
The bounds for $FP^{1/2}$ and $P^{1/2}z$ follow directly.

As $\|B_0\|\le Q_*$, a scale comparable to each eigenvalue above one
and \eqref{pr:f} give
\[
 f(B_0)\preceq C I+C\sum_{q\le Q_*} q^{.01}B_0(qI+B_0)^{-1}
 \preceq C'I+C'\sum_{r\le Q_*}r^{.01}U_r^* .
\]
Hence $f_j^\top f(B_0)f_j\lesssim1$ by \eqref{eq:cov-4} and
$\tr(P_S f(B_0))\lesssim \varrho+T(S)$. The root choice of $V$ gives
$A_c\preceq C f(B_0)$, since $F^\top F\preceq I$ and
$I+B_0/Q_*\preceq2I$. Commutation of $P$ with $f(B_0)$ proves the
row form bound. For \eqref{eq:cov-trace} diagonalize the compression of $P$ to $S$.
On eigenvalues at least $1/2$ use $P A_c P\preceq C f(B_0)$.
The rest number at most $2\tr(P_S(I-P))$ and each costs at most
$C\|P f(B_0)\|\lesssim f(J_1)$ by concavity. This fits $O(T(S))$.
\end{proof}

\subsection{The prescribed Gaussian projection}\label{sec:the-prescribed-gaussian-projection}

The input $L_hu_i$, or $(I-P)\bar a_i$ at the root, has a bounded preimage
under
\[
 R=[\sqrt\omega(B+C)^{1/2},((U_q^*)^{1/2})_{q\ge J_1}],
 \qquad RR^\top=H+\omega(B+C),\qquad \omega=h^{-10}.
\]
For $q\ge J_1$ let $E_q$ project onto the span of $(U_q^*)^{1/2}x(c),(U_q^*)^{1/2}z$
in its summand and put $K_q=\sum_{r\ge q}E_r$. There are $O(h)$ terms
of rank at most two. For incoming space $S$ put $P_0=P_{R^\top S}$.
A block $q$ is good if $\tr(P_0K_q)\le h^{-12}$. Use the shifts
\[
 H_q=-(I-K_q)P_0K_q(I-K_qP_0K_q)^{-1}E_q,\qquad
 U=I+\sum_q H_q
\]
at good blocks. As in \eqref{de:shift}, use for each block the shift
at its next good cut, switching just after the projection there.
Keep its last shift thereafter, using zero if it has no good cut. Each shift
has norm at most $2h^{-6}$ so $\|U-I\|\lesssim h^{-5}$.
Use readout $RU$, compensating by $U^{-1}$ on inputs. At each test
and the endpoint project before reading onto $\mathcal S=(U^-)^\top R^\top S$
with the incoming map $U^-$. No post-test change is needed.

\begin{lemma}\label{lem:cov-projection}
The projection and switch of map together change the physical state in
$S^\perp$. Let $\varrho\ge h^4\chi^2$ bound $\dim S$,
$y=RU^-P_{\mathcal S}g$, $g$ standard Gaussian. For $1\le p_0\le h^2$,
in $L^{p_0}$,
\begin{equation}\label{eq:cov-21}
 \begin{aligned}
 \|A_a^{1/2}y\|&\lesssim\sqrt{\varrho+t_*T(S)},&
 \|P_{\mathcal S}g\|&\lesssim\sqrt \varrho,\\
 |x(c)^\top y|+|z^\top y|&\lesssim h^{502}+h^{-100}t_*T(S),&
 |(F_a y)_j|&\lesssim h^{-3}.
 \end{aligned}
\end{equation}
One can use $A^\sharp$ in place of $A_a$, and replace $g$ by a centered
Gaussian of covariance at most $I$ or a unit-ball vector.
\end{lemma}

\begin{proof}
For good $q$ the formula gives
$(I+H_q)E_q=(I-P_0)(I-K_qP_0K_q)^{-1}E_q$.
Thus $RU^-E_q\perp S$ and $E_qP_{\mathcal S}=0$. Only good blocks
switch, so $U^+P_{\mathcal S}=U^-P_{\mathcal S}$. Together with
$P_S RU^-P_{\mathcal S}=P_S RU^-$ this proves legality.
Also $E_q U^-P_{\mathcal S}=0$ since every $r\ge q$ is good and
$E_q H_r=0$ for $r<q$. For bad $q$ the projection formula,
$RR^\top\succeq\omega K$ and \eqref{eq:cov-3} give
\begin{equation}\label{eq:cov-22}
 h^{-12}<\tr(P_0 K_q)\lesssim\omega^{-1} q^{-\gamma}T(S).
\end{equation}

The squared Hilbert--Schmidt norm of $(A^\sharp)^{1/2}RP_0$ equals
$E(A^\sharp,RR^\top,RR^\top;S)$. The $H$ part costs
$O(B_*^p\omega^{-1}J_1^{\delta-\gamma}T(S))\lesssim t_*T(S)$
by \eqref{eq:cov-6}. For $\omega(B+C)$ use rank times $O(\omega h^{o(1)})$.
Replacing $P_0$ by $U^-P_{\mathcal S}$ adds a map of bounded norm
and rank $O(h)$ before readout, hence squared cost $O(\chi h)$.
Indeed the two projected spaces intersect in codimension at most
$\operatorname{rank}(U^--I)$ in each, by restricting to
$\ker(U^--I)^\top$. Here and below we use
\begin{equation}\label{eq:linear-moment}
 \big\|\|LX\|\big\|_{L^p}\lesssim\|L\|_{\rm HS}+\sqrt p\,\|L\|
 \qquad(p\ge1)
\end{equation}
for centered $X$ with uniformly subgaussian unit linear functionals.
Integrate the tail bound of Hsu, Kakade and Zhang~\cite[Theorem~1]{HKZ},
using $\|L^\top L\|_{\rm HS}\le\|L\|\|L\|_{\rm HS}$.

On summand $q$ the scalar pullbacks have length $O(\sqrt q)$ as in
Lemma~\ref{de:offset-lemma}. On the first summand they cost $O(\sqrt{\omega J_1})$ by
geometric summation. For each bad $q$ multiply $\sqrt q$ by the
upper bound on its indicator from \eqref{eq:cov-22}, then use
$\sum_{q\ge J_1} q^{1/2-\gamma}\lesssim J_1^{-1/4}$.
The rows of $F_aR$ have length $O(B_*^{p-1}(J_1^{-.43}+\sqrt\omega))$
by \eqref{eq:cov-4}, and the projected norm follows by rank. The same estimates
apply to the stated replacements.
\end{proof}

\section{One state for all labels}\label{sec:oriented}

We collect properties of the tests from Section~\ref{sec:tasks}.
Write $E_{\rm sm}(a,e)=E(a,\bar e)$ for the divergence with the
large rows removed. By \eqref{pr:charge} and Lemma~\ref{pr:lip},
\begin{equation}\label{eq:label-2}
 \begin{aligned}
 \varrho+R+D_*(a)+t_*(D_*(c)+d_0^2)+E(a,e)&\lesssim c(e),\\
 c(e)&\lesssim \varrho+R+D_*(a)+E(a,e)+tE(c,e),\\
 E(c,a)&\lesssim d_0^2+d_0^{2/(2-p)} .
 \end{aligned}
\end{equation}
For the last bound use local
comparison on each change of size at most $Q_j(c)/4$. On any larger
change $k$, the squared row distance is $\gtrsim|k|^{2-p}$ and its
divergence is $O(|k|)$ even if the sign changes. Sum using the exponent
$1/(2-p)>1$. By $\|a-c\|_a\lesssim B_*^p d_0$ and the curvature bound
on nonlarge rows,
\begin{equation}\label{eq:label-3}
 \begin{aligned}
 |L_y(e)|\le{}&|x(c)^\top y|+|z^\top y|
 +C\big(B_*^p d_0+\sqrt{E_{\rm sm}(a,e)}\big)\|A_a^{1/2}y\|\\
 &+\|F_a y\|_\infty\sum_{j\ {\rm large}}|\Delta_j|Q_j(a)^{1-p}.
 \end{aligned}
\end{equation}

\subsection{Removing large changes}\label{sec:removing-large-changes}

Write $c_\infty=\lim_{u\to\infty}\psi'(u)$, and for $\sigma=\pm1$ put
\begin{equation}\label{eq:label-4}
 s_{j\sigma}=K_0 c_\infty-\sigma\partial_{b_j}P_G(a)
                   +t(c_\infty-\sigma\psi'(b_j(c))).
\end{equation}
These slopes are independent of the two cuts and
$s_{j\sigma}\gtrsim K_0 Q_j(a)^{1-p}$ by \eqref{pr:convex} and the tail curvature.
If $L_y(e)\le M c(e)$ for all labels, then
\begin{equation}\label{eq:label-5}
 \sigma f_j^\top y\le M s_{j\sigma}.
\end{equation}
Indeed divide the test along that signed row ray by its length and
let the length tend to infinity. The derivative error in \eqref{pr:convex}
vanishes at both ends.

\begin{lemma}\label{lem:cov-remove}
For any subset $J$ of the large rows let $e'$ return those rows to
their values at $a$. For an absolute $c_8>0$,
\begin{equation}\label{eq:label-6}
 c(e)-c(e')\ge c_8\sum_{j\in J}
 \big(E_\psi(b_j(a),b_j(e))+|\Delta_j|Q_j(a)^{1-p}\big).
\end{equation}
For $0<\epsilon<1/10$ put $T_\epsilon=(C/\epsilon)^{2/(p-1)}$
with large fixed $C$. If $|\Delta_j|>T_\epsilon Q_j(a)$ on $J$, then
\begin{equation}\label{eq:label-7}
 c(e)-c(e')\ge(1-\epsilon)\sum_{j\in J}
                  s_{j,\sgn\Delta_j}|\Delta_j|.
\end{equation}
When $|\Delta_j|\le T_\epsilon Q_j(a)$,
$\Delta_j^2 Q_j(a)^{-p}\le C\epsilon^{-C}E_\psi(b_j(a),b_j(e))$.
\end{lemma}

\begin{proof}
The bounds are identical for either cut, so prove them one row at
a time at a fixed cut. Write $u=b_j(a)$, $k=\Delta_j$,
$\sigma=\sgn k$, $E_j=E_\psi(u,u+k)$. The main term is $K_0 E_j$.
By \eqref{pr:taylor} the optimized trace part including its supporting slope
costs at most $C(|k|^{2-p}+|k|Q(u)^{1-p})$ in absolute value.
The change in $tE(c,\cdot)$ equals
\[
 t(c_\infty-\sigma\psi'(b_j(c)))|k|
       +O(|k|^{2-p}+|u|\ind_{\{uk<0\}}).
\]
Indeed on the half-line of sign $\sigma$ the integral of the slope
deficit is $O(|k|^{2-p})$. The other portion has length at most $|u|$.
For large changes all these errors are $O(E_j)$ by \eqref{pr:row}. In particular
$E_j\gtrsim |k|$ when $uk<0$ by integrating on the last quarter, where
the sign is $\sigma$ and the magnitude exceeds one. Take $K_0$ large
to get \eqref{eq:label-6}.

For \eqref{eq:label-7} retain the full supporting slope. Replacing the remaining
integral by its limiting slope costs at most
$C(K_0+1)(|k|^{2-p}+|u|\ind_{\{uk<0\}})$.
The first part costs $O(T_\epsilon^{1-p}s_{j\sigma}|k|)$.
For the second use $s_{j\sigma}\gtrsim K_0$ on sign reversal and
$|u|\le |k|/T_\epsilon$. The last assertion follows from the minimum
curvature on the segment.
\end{proof}

\subsection{Restricting the labels}\label{sec:restricting-the-labels}

In arbitrary physical coordinates suppose
\begin{equation*}
 VV^\top\succeq I,\qquad
 \|x(a)\|^2+c(a)+E(c,a)+1\le L,\qquad L\ge1 .
\end{equation*}
If $L_y(e)\le M c(e)$ on $E(a,e)\le L'$ with $L'\ge CL/\epsilon$, then
\begin{equation}\label{eq:label-9}
 \|y\|+\|V^\top y\|\lesssim M\sqrt L,\qquad
 L_y(e)\le(1+\epsilon)M c(e)\quad\text{for all }e.
\end{equation}
Indeed a vector change $v$ costs $O(L+\|v\|^2)$ in the full price
by \eqref{eq:label-2} and the triangle inequality in the vector part.
Take $v$ along $V^\top y$ of length $2\sqrt L$.
The negative contribution at $a$ costs at most
$\sqrt L\|y\|\le\sqrt L\|V^\top y\|$, proving the norm bound.
For a larger label take $0<\theta<1$ with
$E(a,(1-\theta)a+\theta e)=L'$. Convexity of the price and linearity
of the directional change give
\[
 L_y(e)-M c(e)\le\frac{1-\theta}{\theta}(M c(a)-L_y(a))
 \lesssim M L E(a,e)/L',
\]
since $L'\le\theta E(a,e)$. Apply \eqref{eq:label-2}.

\section{Passing from a reference law to decisions}\label{sec:decisions}

Write $X\preceq_{\rm cx}Y$ if $\E f(X)\le\E f(Y)$ for all convex
$f$ for which both expectations are finite. This order preserves means and is stable under linear maps,
independent sums and conditional averaging of the smaller variable.
All variables below have finite second moments.

\begin{lemma}[Conditional martingale coupling {\cite[Theorem~1.4(i)]{LV}}]\label{lem:ref-lift}
If $X$ is known given the past and $X\preceq_{\rm cx}Y$, one can draw
$Y$ with conditional mean $X$ given the past. This holds also given
additional data when the order holds for the conditional laws.
\end{lemma}
We always draw from the coupling kernel given $X$ and the additional
data with fresh randomness, independently of the future given the past.

\begin{lemma}[A scalar move]\label{lem:ref-line}
Suppose $0<\alpha\le1/2$ and an atomless scalar $g$ puts at most
$\alpha^2/25$ mass on each interval of length ten. For any jointly
distributed $|s|\le1$, choose $q$ so that $c(g)=(1+\alpha)\sgn(g-q)$
has mean $\E s$. Then $g+s-c(g)\preceq_{\rm cx}g$.
\end{lemma}

\begin{proof}
Each side of $q$ has mass at least $\alpha/3$. For $a\ge q$ the test
$(g-a)_+$ can increase only on $[q-3,q]$ and only if $a<q+3$. In that
case it decreases by at least $\alpha$ on $g\ge q+6$. The expected change
is at most $3\alpha^2/25-\alpha(\alpha/3-\alpha^2/25)<0$. Reflect for
$(a-g)_+$ with $a\le q$. Since the means agree, these tests suffice
by~\cite[Proposition~2.3]{LV}.
\end{proof}

In particular, lift the state to a reference sample $Y+gv$ with $Y$ fixed
by the line data, drawing all auxiliary data independently of the next
observation $s$ given the past. Apply the lemma conditionally on good
lines, with indicator $I$, and leave other lines unchanged. The quantile
is measurable. Averaging back to the new information adds
\begin{equation}\label{eq:ref-move}
 (\theta s-c_0)v,\qquad
 \theta=\E[I\mid\text{past}],\qquad
 c_0=\E[Ic(g)\mid\text{past}].
\end{equation}
The coefficient is centered, $|c_0|\le1+\alpha$,
$\E(1-\theta)=\Pr(I=0)$, and comparison with the reference persists
by conditional Jensen. The same argument applies on each initial atom.

\begin{lemma}[Uniform transfer]\label{lem:ref-transfer}
On a finite initial atom with full-support law $Q$ use
$P=(1-\lambda)Q+\lambda Q'$ for $0<\lambda<1$ and arbitrary $Q'$.
Suppose for each $P$ some decision in a common compact convex set has
expected loss at most $\delta$, with nonnegative continuous convex loss
on each history. One decision has loss at most $\delta/\lambda$ everywhere.
For a sum of positive excesses of seminorms of linear outputs,
assume the seminorms, thresholds and nonnegative weights are fixed
on the initial atom and the outputs commute with $Q$-centering.
Subtracting the $Q$-means of the decisions then gives loss at most
$2\delta/\lambda$ above doubled thresholds.
\end{lemma}

\begin{proof}
Apply Sion's theorem~\cite[Theorem~3.4]{Sio} to the decision set
and the simplex of laws $Q'$, then take point masses for $Q'$. For centering a seminorm $p$, use
$(p(Y-\E_QY)-2a)_+\le(p(Y)-a)_++\E_Q(p(Y)-a)_+$.
\end{proof}

Homogeneous linear constraints survive centering. We may impose
$|\E_Q\xi|\le(2+\alpha)\lambda/(1-\lambda)$ when
$\xi=s-\beta$ has temporary mean zero and $|\beta|\le1+\alpha$.
Uniform first moments suffice for common compact boxes because
$P\ge(1-\lambda)Q$ and the history space is finite.

\begin{lemma}[Terminal projection]\label{lem:ref-terminal}
Consider deterministic unit-ball inputs separated by prescribed linear
contractions. For a terminal projection $P$ of rank $r$, $0<\delta<1$
and $0<\sigma<1/4$, there are deterministic positive definite contractions
$H_t$ with $\|P H_{\rm end}^{1/2}\|\le\delta$. In coordinates
$H_t^{-1/2}x_t$ all prescribed contractions remain contractive.
At each insertion $H_t$ stays fixed and the input has transformed norm
at most two, except at $2r\log(1/\delta)/\sigma$ or fewer designated
positions. At such a position one may replace $x$ by $x-vc$, with $c$
linear in the entering state, contractively even with $c/\sqrt\sigma$
as an extra output.
\end{lemma}

\begin{proof}
Work backwards from $H_{\rm end}=I-(1-\delta^2)P$.
Before a contraction $L$ with later metric $H$ put
$H_-^{-1}=I+L^\top(H^{-1}-I)L$. This dominates $L^\top H^{-1}L$,
and $\det H_-\ge\det H$ by reversing factors and using $LL^\top\preceq I$.
Keep $H$ if $v^\top H^{-1}v\le4$. Otherwise clip the eigenvalues of
$B=H+\sigma vv^\top$ above one to form $H_-$. At most one eigenvalue
is clipped, from at most $1+\sigma$, so
$\det H_-/\det H\ge(1+4\sigma)/(1+\sigma)\ge e^\sigma$.
This gives the count. Minimizing
$\|H^{-1/2}(x-vc)\|^2+c^2/\sigma$ gives
$x^\top B^{-1}x\le x^\top H_-^{-1}x$ and a linear minimizer.
\end{proof}

\par\noindent\textbf{Movement under projections.}\quad
Start at zero and suppose there are $n$ increments of norm at most $A$
and $l$ orthogonal projections of rank at most $r$. Suppose projected
states have norm at most $D$ and readout maps at projections have norm
at most $B$, with switches agreeing on the projected range. Deterministic
upper bounds on physical change lengths can be chosen with sum at most
\begin{equation}\label{eq:ref-distance}
 B\big(An+D(n+1)+D\sqrt{r(n+1)l}\big).
\end{equation}
In each gap between increments, including the two ends, pay for the first
projection by the preceding norm and intervening increments. On the
first projected space let $L_i$ map a vector to its loss at each later
projection of the gap. For each basis vector the squared losses telescope,
so $\sum_i\|L_i\|_{\rm HS}^2\le r$. Sum $BD\|L_i\|_{\rm HS}$ by
Cauchy--Schwarz.

\section{The last scale}\label{sec:lastscale}

The bottom level and a norm estimate used later have a common
Gaussian proof. Write $p_0=\lceil10^4g_k h\rceil\le h^2$.

\begin{lemma}[Gaussian tests]\label{lem:gauss}
Start at zero. Take $\le N^{4g_k}$ operations, consisting of
insertions along deterministic unit-ball inputs and deterministic
orthogonal projections $P$ of rank $\le2N$. At projections prescribe
up to $N^{5g_k}$ seminorm tests in total, fixed on each initial atom.
There is a centered play with
\[
 f(x)\lesssim\|f(Pg)\|_{L^{p_0}}
\]
simultaneously for all these tests on the projected states $x$,
where $g$ is standard Gaussian. This includes the Euclidean norm.
Corrections are predictable and bounded by $1.02$.
If requested, the last projection has output norm $\le N^{-20g_k}$,
allowing replacement of at most $N^4$ insertions at common deterministic
positions by predictable coefficients of magnitude $\le1$.
\end{lemma}

\begin{proof}
For accuracy use Lemma~\ref{lem:ref-terminal} with $\delta=N^{-100g_k}$,
$\sigma=N^{-2}$. It designates at most $4N^3\log(1/\delta)\le N^4$
positions. Otherwise use identity metrics and no designations.

On each initial atom use Lemma~\ref{lem:ref-transfer} with
$\lambda=10^{-3}$. Under its temporary law maintain convex
domination by $C_0 g$ in the transformed coordinates.
Contractions preserve this by adding Gaussian noise. Use the
linear correction at designated positions. At any other insertion
$\|u\|\le2$, an independent standard scalar $g_0$ given $g-ug_0$
has variance at least $1/5$. Thus \eqref{eq:ref-move} works on
every line with $\alpha=\lambda$ for $C_0$ large.

In the original coordinates at a projection the comparison
Gaussian has covariance at most $C_0^2 P$, with a further
factor $\delta^2$ at the accurate end. Designated coefficients
are dominated at scale $C_0\sqrt\sigma$. Divide each test
and absolute designated coefficient by its Gaussian $L^{p_0}$
bound, imposing zeros exactly. The sum of their $p_0$-th powers
has expectation at most $2N^{5g_k}$ by convex order.
After transfer and centering the individual bounds grow by at most
$2(2N^{5g_k}/\lambda)^{1/p_0}\le4$. This gives the asserted accuracy
and designated bound since $\sqrt{p_0\sigma}=o(1)$. The ordinary
coefficients' original means are at most $.004$ in absolute
value by the temporary centering. Impose this during transfer.
\end{proof}

\begin{lemma}\label{lem:ref-last}
At a nonroot level Lemma~\ref{lem:gauss} gives the short-list
assertion with multiplier $\chi^4$.
\end{lemma}
\begin{proof}
In the readout $[(B+C)^{1/2},RU]$ split $v$ into $(B+C)K^{-1}v$
and $HK^{-1}v$, with bounded preimages since $vv^\top\lesssim K$,
$H\preceq RR^\top$ and $U$ is near the identity. At cuts and the
end project onto $(B+C)^{1/2}S\oplus(U^-)^\top R^\top S$.
This preserves pairings on $S$ by Lemma~\ref{lem:cov-projection}.

For a Gaussian of covariance bounded by a constant times this projection,
the readout $y$ satisfies in $L^{p_0}$, $p_0=\lceil10^4g_kh\rceil\le h^2$,
\begin{equation}\label{eq:ref-lasttests}
 \begin{aligned}
 \|A_a^{1/2}y\|&\lesssim\chi\sqrt{\varrho+1},&
 \|F_a y\|_\infty&\lesssim\chi,\\
 |x(c)^\top y|+|z^\top y|&\lesssim h^{502}+h^{-100}t_*T(S).
 \end{aligned}
\end{equation}
Indeed the projected norm costs $O(\sqrt \varrho+\sqrt{p_0})$ and
the readout norm is $O(\sqrt h)$. Use \eqref{eq:cov-8} for energy.
Squared projected row lengths sum to $O(\chi^{.2}N)$, so only
polynomially many exceed $N^{-2}$. Take the maximum of their Gaussian
moments at constant cost and bound the rest by $N^{-2}$ times the projected norm. The last two pullbacks cost $O(\sqrt{J_1})$
on the first factor, and Lemma~\ref{lem:cov-projection} bounds them
on the second without a lower rank assumption. For $S=0$ the state vanishes.

Scale inputs to norm at most one, compensating in the readout.
Apply Lemma~\ref{lem:gauss} to these three seminorms. Its projections
and designated positions use common data. Equations
\eqref{eq:label-3}, \eqref{eq:label-2}, \eqref{pr:row} and
\eqref{de:angular} now give the label test since
$(\sqrt \varrho+1)d_0\lesssim t_*^{-1/2}c(e)$ at positive pairs.
The projected norm is $O(\sqrt N)$, hence physical norms are
$\le N^2$, with $\le N^{-10g_k}$ at the accurate end.
Equation~\eqref{eq:ref-distance} with rank $2N$ and readout norm
$O(\sqrt h)$ suffices for movement. At a designated input take
$\theta_i=0,\epsilon_i=1$ in \eqref{eq:short-coeff}.
\end{proof}

Thus at $k=k_*$ one may use the uniform constant
\begin{equation}\label{eq:ref-last}
 M_{\rm last}=\exp\big(10(10^7 L_{k_*})^9\big).
\end{equation}
Indeed $L_{k_*}<L_*^2$, and as $L_*$ increases this choice is smaller
than any fixed positive power of $\exp((\log\underline N_{k_*})^{.7})$.

\section{A reference law with bounded measurements}\label{sec:reference}

We use the same law for every form $D$. Its covariance fixes the
main term in the projection bound. The largest row parameter enters
only the fluctuation term.

\begin{lemma}[The reference distribution]\label{lem:ref-law}
Let the rows $f_i^\top$ of $F$ have parameters $2\le j_i\le J$ as in
\eqref{eq:cov-17}. Let $d_1\ge2$ bound the dimension and row count, and set
$\Lambda=\log(2d_1)$. There is an even isotropic uniformly strongly
log-concave law of $X$ with $\|FX\|_\infty\lesssim1$ and
$X\preceq_{\rm cx}2g$ for a standard Gaussian $g$. For every positive
semidefinite form $D$ allowed by \eqref{eq:cov-17}, rank-$r$ orthogonal projection
$P$ and $p_0\ge\max(2,2\Lambda)$ the same law satisfies
\begin{equation}\label{eq:ref-energy}
 \big\|D^{1/2}\E[X\mid PX]\big\|_{L^{p_0}}
 \lesssim\sqrt{r+\tr(PD)}+Jp_0^{3/2}\sqrt{\|D\|}.
\end{equation}
If $X$ is a product with independent standard Gaussian noise on $E^\perp$,
and all rows and the form $D$ are supported on $E$, the same estimate holds
with $r$ replaced by $\tr(P_E P)$.

For $\|v\|\le1$, $\|Fv\|_\infty\le J^{-4}\Lambda^{-15}$ and an
independent standard normal $z$, the conditional density of $z$ given
$X-vz$ is bounded by an absolute constant except on a set of conditioning
values of probability $O(e^{-c'\Lambda^{3/2}})$.
The conclusions hold for independent products with direct sums of the
row maps, including Gaussian factors with no rows.

For two spaces $S,T$ let $\varrho=\varrho_S+\varrho_T$ with $\varrho_S\ge\dim S$,
$\varrho_T\ge\dim T$ and $\varrho\ge J^2\Lambda^3\|I+D\|$. There is a vector $Z$
coupled to incoming and outgoing samples of the reference law, agreeing
with the first on $S$ and the second on $T$ after projection.
We have $\|FZ\|_\infty\lesssim1$ and all unit linear functionals of $Z$
are centered and uniformly subgaussian. Given any fixed $b>0$, one can
ensure, except on a set of probability at most $d_1^{-b}$,
\begin{equation}\label{eq:ref-match}
 \|Z\|^2\lesssim_b \varrho,\qquad
 \|D^{1/2}Z\|^2\lesssim_b \varrho+\tr(P_S D)+\tr(P_T D).
\end{equation}
We may enlarge $d_1$ to cover nominal ranks. The coupling can be
sampled backwards, starting with the outgoing sample.
\end{lemma}

\begin{proof}
\textbf{The density.}\quad
Fix a large absolute $R$ and write
\[
 a(q)=(1-q^2/R^2)^{-4},\qquad \phi''=a-1,\quad
 \phi(0)=\phi'(0)=0,\qquad |q|<R .
\]
On $|q_i|=|f_i^\top x|<R$ put
\[
 \Phi=\tfrac12x^\top Bx+\sum_i\phi(q_i),\quad
 H=\nabla^2\Phi,\quad T=H^{-1},\quad
 V=x^\top\nabla\Phi-\Phi-\log\det H
\]
for $I/2\preceq B\preceq I$. Use density proportional to $e^{-V}$
on this domain and zero elsewhere. Indeed
$q\phi'(q)-\phi(q)=R^2(a(q)^{3/4}-1)/6-q^2/2$,
so all fixed-order derivatives vanish at the faces, with Gaussian decay
at infinity. Write $\Phi^*$ for the Legendre transform. The gradient
$\nabla\Phi$ maps the domain diffeomorphically onto the whole space,
since $\Phi$ is strongly convex and diverges at every finite face.
By change of variables, $Y=\nabla\Phi(X)$ has density proportional to
$e^{-\Phi^*}$.
Thus $X=\nabla\Phi^*(Y)$ and $\nabla^2\Phi^*(Y)=T(X)$.
Fathi's moment-map identity~\cite[Theorem~2.3]{Fat} gives
\begin{equation}\label{eq:ref-stein}
 \E[Xh(X)]=\E[T\nabla h(X)],\qquad \E XX^\top=\E T .
\end{equation}

\par\noindent\textbf{Curvature and isotropy.}\quad
Write $\lambda_i=a(q_i)$ and set
\[
 w_i=j_i^{-2},\quad b_i=w_i+\lambda_i-1,\quad d_i=\lambda_i^{3/4},\qquad U_i=\sqrt{d_i}\,Tf_i,
\]
\[
 K_{ij}=c^{-1}\sqrt{d_i d_j}\,f_i^\top T f_j,\qquad L_{ij}=K_{ij}^2
\]
with $c$ a large absolute constant. We have $F^\top\diag(b_i)F\preceq2H$.
Since $w_i d_i\le b_i$ and $f_i^\top T f_i\le\min(2j_i^{-200},1/(\lambda_i-1))$,
\[
 (Lw)_i\le 2c^{-2}d_i f_i^\top T f_i
 \lesssim c^{-2}\min(j_i^{-200}\lambda_i^{3/4},\lambda_i^{-1/4})
 \lesssim c^{-2}j_i^{-50}\le w_i,\qquad
 \sum_i w_i U_iU_i^\top\preceq2T .
\]
Thus $\|L\|\le1$ by symmetry.
Direct differentiation gives
\[
 |\lambda_i'|+|d_i'|\lesssim R^{-1}d_i\sqrt{b_i},\quad
 |\lambda_i''|\lesssim R^{-2}\lambda_i^{3/2},\quad
 0\le q_i \lambda_i'\lesssim \lambda_i^{3/2}-1.
\]
Both terms of $\partial_v^2\log\det H$ are $O(R^{-2}v^\top Hv)$.
For $\tr(T\partial_v^2H)$ use
$|\lambda_i''|f_i^\top T f_i\lesssim R^{-2}b_i$.
For $\tr((T\partial_v H)^2)$ use $\|L\|\le1$ on the vector
$(\sqrt{b_i}|f_i^\top v|)_i$. Hence
\begin{equation}\label{eq:ref-curvature}
 \tfrac12 H+\sum_i q_i \lambda_i' f_i f_i^\top
 \preceq \nabla^2 V\preceq C\big(I+F^\top\diag(\lambda_i^{3/2}-1)F\big).
\end{equation}
In particular $\nabla^2V\succeq I/4$. Our density relative to $N(0,4I)$
is log-concave, so Harg\'e's theorem~\cite[Theorem~1.1]{Har} gives
$X\preceq_{\rm cx}2g$. More generally, on each affine fiber on which the
restricted density has positive integral, subtracting
the conditional mean gives the same domination by twice a standard
Gaussian on the parallel subspace. This follows by restricting the
curvature bound to the fiber. Both conclusions hold for independent
products, including standard Gaussian factors.

Relative to deleting row $i$, the unnormalized density gains a factor
\[
 e^{-q_i\phi'(q_i)+\phi(q_i)}
 (1+(\lambda_i-1)f_i^\top T_{-i}f_i)\ind_{\{|q_i|<R\}},
\]
where $T_{-i}$ omits that row. The factor is bounded below for
$|q_i|\le4$, an event of probability $\gtrsim1$ by \eqref{eq:ref-stein}.
For $|q_i|\ge R/2$ it is at most $2\lambda_i e^{-c_0 R^2\lambda_i^{3/4}}$.
Combined with subgaussianity of $q_i$ and
$\lambda_i-1\lesssim q_i^2/R^2$ on $|q_i|\le R/2$ this gives
\begin{equation}\label{eq:ref-tails}
 \Pr(\lambda_i>s)\lesssim e^{-c_1s^{3/4}}\ (s\ge4),\quad
 \|\lambda_i^{3/2}\|_{L^s}\lesssim s^2,\quad
 \|\lambda_i^{3/2}-1\|_{L^s}\lesssim_s R^{-2}j_i^{-200}\ (s\ge1).
\end{equation}
For the last bound on the outer region use H\"older and the tail of $q_i$.
Now
\[
 0\preceq B^{-1}-\E T\preceq
 B^{-1}F^\top\diag(\E(\lambda_i-1))F B^{-1}\preceq O(R^{-2})I .
\]
Thus $B\mapsto(I+B^{-1}-\E T)^{-1}$ is a continuous self-map of
$[I/2,I]$, by the density decay. A Brouwer fixed point gives $\E T=I$.
For products take $T$ block diagonal with identity on Gaussian factors.

\par\noindent\textbf{A weighted moment inequality.}\quad
Give the open domain the Hessian metric $H=\nabla^2\Phi$ and write
$\mu=\mathcal L(X)$. The metric is complete. Indeed $H\succeq I/2$,
and near each face the length element dominates
$c(R-|q_i|)^{-2}|dq_i|$. Since $\nabla\Phi$ transports $\mu$ to the
density proportional to $e^{-\Phi^*}$, the curvature formula of Kolesnikov
and Milman~\cite[Theorem~2.4, (2.6)]{KM} gives
\[
 \operatorname{Ric}_{H,\mu}\succeq
 \tfrac12\big(\nabla^2V+H\nabla^2\Phi^*(\nabla\Phi)H\big)
 =\tfrac12(\nabla^2V+H)\succeq H/2 .
\]
The Bakry--\'Emery criterion~\cite[Theorem~2.1]{KM} yields
$\operatorname{Ent}_\mu(h^2)\le4\E|\nabla h|_T^2$, where
$|v|_A^2=v^\top Av$ and
$\operatorname{Ent}_\mu(Z)=\E[Z\log Z]-(\E Z)\log\E Z$.
Linearization gives the variance bound. Apply the entropy inequality
to $|h|^{p/2}$, then use H\"older and integrate for $p\ge2$ to obtain
\begin{equation}\label{eq:ref-moment}
 \partial_p\|h\|_{L^p}^2\lesssim
 \frac{\E(|h|^{p-2}|\nabla h|_T^2)}{(\E|h|^p)^{1-2/p}},\qquad
 \|h\|_{L^p}\le\|h\|_{L^2}+C\sqrt p\,\big\||\nabla h|_T\big\|_{L^p}.
\end{equation}
All applications follow by regularizing norms and truncating
values, then cutting off at infinity and near the faces. The costs
vanish by density decay, $T\preceq2I$, and the finite moments from
\eqref{eq:ref-tails} or the fiber estimates below.

\par\noindent\textbf{Controlling all rows at once.}\quad
For a fixed map $A$ let $z_i=\|A U_i\|^2$. We prove
\begin{equation}\label{eq:ref-weight}
 \sum_i w_i\|z_i\|_{L^3}\lesssim\|A\|_{\rm HS}^2,\qquad
 \max_i w_i^{-1}\|z_i\|_{L^3}\lesssim\max_i w_i^{-1}\E z_i .
\end{equation}
Set $G=(I-tL)^{-1}$ and $y=Gz$, $0<t<1/4$. We also allow constant
$z\ge0$ for the next two estimates. Differentiate formally in the row
variables with $\mathcal D_s=b_s^{-1/2}\partial_{q_s}$. Then
$|\nabla h|_T^2\le2\sum_s|\mathcal D_sh|^2$ by the bound on
$F^\top\diag(b_i)F$. For
$\xi_s=\lambda'_s/(d_s\sqrt{b_s})$ and $\theta_s=d'_s/(d_s\sqrt{b_s})$,
both $O(1/R)$, differentiation gives
\begin{align*}
 \mathcal D_sT&=-\xi_s U_sU_s^\top,&
 \mathcal D_s U_i&=\tfrac12\theta_s\ind_{i=s}U_i-c\xi_sK_{is}U_s,\\
 \mathcal D_s K_{ij}&=\tfrac12\theta_s(\ind_{i=s}+\ind_{j=s})K_{ij}
                         -c\xi_s K_{is}K_{js}.
\end{align*}
The point of the resolvent is to pay for derivatives by
differentiation in $t$. Uniformly on compact subintervals of $(0,1/4)$,
\begin{equation}\label{eq:ref-resolvent}
 |\nabla\sqrt{y_i}|_T^2\lesssim_t R^{-2}(Gy)_i
      =R^{-2}(y_i+t\partial_t y_i).
\end{equation}
Fix $i,s$, put $u=Ge_i$, $M=I-tL$, $q=u^\top My=y_i$,
$r^2=u_s y_s$. Since $\sum_s u_s y_s=(Gy)_i$, it suffices to bound
$|u^\top\mathcal D_s z+t u^\top(\mathcal D_s L)y|$ by $C_t r\sqrt q/R$.
For the first term the formula for $\mathcal D_s U_i$ gives
\[
 |u^\top\mathcal D_s z|\lesssim
 R^{-1}\big(u_s z_s+\sqrt{z_s(u^\top z)(Lu)_s}\big)
 \lesssim_t R^{-1}r\sqrt q
\]
since $z_s\le y_s$, $tLu\le u$, $u^\top z=q$.
To bound the $L$ derivative, when $r>0$ rescale $u,y$
reciprocally to make $u_s=y_s=r$ (zeros follow by continuity,
adding multiples of $G\mathbf1$). With $h=\min(u,y)$ entrywise
put $\alpha=u-h$, $\beta=y-h$. By $Mu,My\ge0$ and disjointness,
\[
 q=h^\top Mh+\alpha^\top My+u^\top M\beta-\alpha^\top M\beta
 \ge(1-t)\|h\|^2+t\alpha^\top L\beta .
\]
Hence $r^2\lesssim q$. Indicator terms cost $O_t(r^2/R)$
by $tLu\le u$ and $tLy\le y$. In
$\sum_{j,k}u_jy_k|K_{jk}K_{js}K_{ks}|$ use
$u_jy_k\le\alpha_j\beta_k+h_jy_k+u_jh_k$.
Cauchy--Schwarz bounds the first two sums by
\[
 \sqrt{(\alpha^\top L\beta)(L\alpha)_s(L\beta)_s},\qquad
 \sum_j h_j|K_{js}|\sqrt{(Ly)_j(Ly)_s}
 \le\|h\|\sqrt{(L^2y)_s(Ly)_s}.
\]
Both are $O_t(r\sqrt q)$, as is the third by symmetry. This proves
\eqref{eq:ref-resolvent}, also with $y_i$ regularized away from zero.

For $B(p,t)=\|y_i\|_{L^{p/2}}$, multiply \eqref{eq:ref-resolvent}
by $y_i^{p/2-1}$ and use \eqref{eq:ref-moment} on $\sqrt{y_i}$.
This gives $\partial_p B\lesssim_{t_0} R^{-2}(B+t\partial_tB)$
on $[2,6]\times[t_0,4t_0]$. Along $t(p)=2^{(6-p)/4}t$
the decreasing parameter absorbs the nonnegative $\partial_tB$
term for $R$ large. Hence
\begin{equation}\label{eq:ref-smoothing}
 \|(G(t)z)_i\|_{L^3}\le2\E(G(2t)z)_i,\qquad t_0\le t\le2t_0 .
\end{equation}
Use \eqref{eq:ref-tails} and $\|G(t)\|\le(1-t)^{-1}$ for the limits.
As $G(2t)w\le w/(1-2t)$, summing against $w$ proves the first bound
in \eqref{eq:ref-weight}. At $t=t_0$ write $J_0=G(2t)-I$.
Applying \eqref{eq:ref-smoothing} to each coordinate vector off the
diagonal and using $\|J_0\|\le2t/(1-2t)$ on it gives
\[
 \sum_j w_j\|(J_0)_{ij}\|_{L^2}
 \lesssim \E[((G(4t)-I)w)_i]+t w_i\lesssim t w_i.
\]
Expand $G(2t)=I+J_0$ in \eqref{eq:ref-smoothing}. By H\"older,
$\max_i w_i^{-1}\|z_i\|_3$ is bounded by twice the maximum of
$w_i^{-1}\E z_i$ plus $O(t)$ times itself. Choose $t_0$ small
before fixing $R$.

\par\noindent\textbf{The second moment.}\quad
Put $\chi_i=\|D^{1/2}U_i\|^2$ and
$N_0=\max_i w_i^{-1}\|\chi_i\|_{L^3}$, zero for no rows.
For $Y=D^{1/2}(T-I)v$ use weighted Poincar\'e on its centered entries
and \eqref{eq:ref-moment} on its norm. The derivative of $T$, H\"older and \eqref{eq:ref-weight}
with $A=v^\top$ give
\[
 \big\|\|Y\|\big\|_{L^3}^2
 \lesssim\sum_i\big\|\|\mathcal D_iY\|^2\big\|_{L^{3/2}}
 \lesssim R^{-2}N_0\sum_iw_i\big\||U_i^\top v|^2\big\|_{L^3}
 \lesssim R^{-2}N_0\|v\|^2 .
\]
For $v=f_i$, using $\E T=I$, \eqref{eq:cov-17} and \eqref{eq:ref-tails} gives
\[
 \E\chi_i=\E\|D^{1/2}Tf_i\|^2+\E[(1-d_i^{-1})\chi_i]
 \le j_i^{-100}+CR^{-2}j_i^{-200}(1+w_i)N_0 .
\]
The maximum in \eqref{eq:ref-weight} gives $N_0\lesssim1$ for large $R$. In particular
\begin{equation}\label{eq:ref-fixed}
 \big\|\|D^{1/2}Tv\|^2\big\|_{L^{3/2}}\lesssim v^\top(I+D)v .
\end{equation}

For the projection estimate let $E$ be the whole space or the block
carrying the rows and the form as in the statement. Since $T$ preserves
$E$ and $D$ vanishes on $E^\perp$, we may use $P_Ev$ in place of $v$
on the right of \eqref{eq:ref-fixed}. Write $\delta b=b^\top\nabla V-\operatorname{div}b$ row by row.
The adjoint identity $\E h\delta b=\E b^\top\nabla h$ and \eqref{eq:ref-stein}
tested against smooth functions of $PX$ give
$m=\E[X\mid PX]=\E[\delta(TP)\mid PX]$. Applying the identity twice
gives $\E(\delta b)^2=\E[b^\top(\nabla^2V)b+\tr((\nabla b)^2)]$.
By Jensen,
\[
 \E\|D^{1/2}m\|^2\le
 \E\tr(DTP\nabla^2VPT)+\sum_k\E\|D^{1/2}(\partial_k T)P\|_{\rm HS}^2.
\]
The identity part of \eqref{eq:ref-curvature} costs
$O(\tr(P_E P)+\tr(PD))$ by \eqref{eq:ref-fixed} on an orthonormal
basis of $\ran P$. For the remainder use \eqref{eq:ref-tails},
H\"older and \eqref{eq:ref-fixed} on $P f_i$, then
$\sum_i j_i^{-200}f_i f_i^\top\preceq P_E$.
For the derivative write $\partial_kT=\sum_i f_{ik}\sqrt{b_i}\,\mathcal D_iT$.
Use $\|\sum_i x_i f_i\|^2\le\sum_i j_i^2 x_i^2$ entrywise. The resulting
bound is
\[
 C\sum_i j_i^2\E[b_i\chi_i\|P U_i\|^2]
 \lesssim \sum_i w_i\big\|\|P U_i\|^2\big\|_{L^3}\lesssim \tr(P_E P)
\]
by H\"older with powers $3,3,3$, $j_i^2\|b_i\|_3\lesssim1$ from
\eqref{eq:ref-tails}, $N_0\lesssim1$ and \eqref{eq:ref-weight}
with $A=P P_E$.

\par\noindent\textbf{Fluctuations.}\quad
By the fiber comparison above, conditional variances of unit linear
functionals are at most four.
For the marginal density $\rho$ of $PX$, $m(y)=\E[X\mid PX=y]$ and
a unit $u\in\ran P$, differentiate on translated fibers with
$s=u^\top\nabla V(X)$ to get
\[
 \partial_u m=u-\operatorname{Cov}(X,s\mid PX),\qquad
 \partial_u^2\log\rho=\operatorname{Var}(s\mid PX)-
                    \E[u^\top\nabla^2 V u\mid PX]\le0 .
\]
The last sign follows by log-concavity of the marginal. Thus by
Cauchy--Schwarz and \eqref{eq:ref-curvature},
$\|dm\|^2\lesssim1+J^2\E[\max_i \lambda_i^{3/2}\mid PX]$.
Its $L^{p_0/2}$ norm is $O(J^2p_0^2)$ by \eqref{eq:ref-tails} and $d_1^{2/p_0}\le e$.
Apply \eqref{eq:ref-moment} to $\|D^{1/2}m(PX)\|$ with $T\preceq2I$ and the second
moment just proved. This yields \eqref{eq:ref-energy}.

\par\noindent\textbf{Line condition.}\quad
Set $p=2\Lambda^{3/2}$ and $W=\sum_i |f_i^\top v|^2(\lambda_i^{3/2}-1)$.
By \eqref{eq:cov-17} and \eqref{eq:ref-tails}, $\E W\lesssim1$ and,
since $|(a^{3/2})'|\lesssim a^{7/4}$,
$\big\|\|\nabla W\|\big\|_p\lesssim
J^2\|Fv\|_\infty\|\max_i \lambda_i^{7/4}\|_p
\lesssim J^2\|Fv\|_\infty p^{7/3}\lesssim p^{-1/2}$.
Thus $\|W\|_p\lesssim1$ by Poincar\'e and \eqref{eq:ref-moment}.
Given $Y=X-vz$, the density $g(s)\propto e^{-V(Y+sv)-s^2/2}$ satisfies
\[
 \|g\|_\infty^2\le\int (g')^2/g
 =1+\E[v^\top\nabla^2V(X)v\mid Y]\lesssim1+\E[W\mid Y]
\]
by \cite[Proposition~2.2]{BCG}, integration by parts and
\eqref{eq:ref-curvature}. Apply conditional Jensen and Markov at order $p$.

\par\noindent\textbf{Matching two projections.}\quad
Pad the smaller space to equal dimension by independent Gaussian
coordinates with zero rows and form. By singular value decomposition
choose isometries $U,V$ onto the spaces with $J_0=U^\top V\succeq0$.
Write
\[
 W_s=(1-s)U+sV,\qquad G=V^\top-U^\top,\qquad C=(U+V)(I+J_0)^{-1}.
\]
Then $U^\top C=V^\top C=I$, $W_s^\top W_s\succeq I/2$ on $[0,1]$,
and $W_s W_s^\top,G^\top G,CC^\top\preceq2(P_S+P_T)$.
Independently of $X$, construct $\eta$ by the same density argument
with measurement matrix $FC/2$, unchanged $j_i$ and zero form.
The row conditions follow from $\|C\|\le2$.

Write $(m_s,n_s)$ for the jointly Borel conditional means of $(X,\eta)$
given $B_s(X,\eta)=(W_s^\top X,GX+\eta)$. Differentiating smooth test
expectations gives the continuity equation for these observation laws
with integrable velocity $(Gm_s,0)$. By weak continuity and the
superposition principle~\cite[Theorem~7.4]{AT17}, they are the marginals
of a random absolutely continuous path $(y_s,h)$ with $\dot y_s=Gm_s$ a.e.
Evaluate the means on this path and set
\[
                  Z=\int_0^1(m_s-(2s-1)Cn_s)\,ds .
\]
Jensen gives the row and subgaussian bounds since $\|FC\eta\|_\infty\lesssim1$. Since $W_s^\top m_s=y_s$
and $n_s=h-\dot y_s$, the two projections of the integrand are
$y_s+(s-1)\dot y_s$ and $y_s+s\dot y_s$, each minus $(2s-1)h$.
Hence $U^\top Z=y_0$ and $V^\top Z=y_1$.

Solving the two equations in order gives a bounded right inverse
for $B_s$. Its row projection therefore has rank $\le2\varrho$ and
first diagonal block $\lesssim P_S+P_T$.
For $A=I,D$ apply \eqref{eq:ref-energy} with $A\oplus0$ and dimension
bound $4d_1$ to $m_s$, and \eqref{eq:linear-moment} and Jensen to
$Cn_s$. Both $L^{p_0}$ norms after applying $A^{1/2}$ are
$O_b(\sqrt{\varrho+\tr((P_S+P_T)A)})$ for $p_0=C_b\log(4d_1)$
since $J^2p_0^3\|A\|\lesssim_b\varrho$. Minkowski and Markov give
\eqref{eq:ref-match}. Remove padding and sample the endpoints given
their projections. Disintegrate over the outgoing sample to run
backwards. Conditional centering preserves the projection identities.
\end{proof}

\subsection{Restricting the dimension}\label{sec:ref-dim}

At index $k$ take $u=10^9 g_k h$ and $d_1=\lceil N^{100g_k}\rceil$.
Here $u=h^{1+o(1)}$, so each fixed multiple of $u$ is at most $h^2$
for large clocks. There are at most $N^{4g_k}$ operations,
$N^{24000}+1$ profiles and ranks at most $N$.

For readout $L$ choose a dominating form $D$ of norm $\le\chi^2$
satisfying \eqref{eq:cov-17} up to constants. Span the inputs and
pullbacks $L^\top S$ of both sides of cuts and the end space, costing
at most $N^{4g_k+3}$ dimensions. Let $E'$ span their projections onto
dyadic bands of $D$ above one and the single band below. For $P=P_{E'}$,
\begin{equation}\label{eq:ref-dim}
 PDP\preceq I+2D,\qquad \dim E'\le N^{4g_k+4},
\end{equation}
since rounding bands up gives a form commuting with $P$. Thus a fixed
rescaling of $Pf_i$ on $E'$ preserves all row conditions and input bounds.

Use $D_c+G^{1/2}(A^\sharp+\Lambda_1)G^{1/2}$ on the common factor
by Proposition~\ref{prop:cov-rows}, the joint diagonal block on each
profile factor and the form of Lemma~\ref{lem:cov-root} at the root.
Each measurement uses just one block. The pullbacks and hence all
required traces are unchanged. Restrict Lemma~\ref{lem:cov-projection}
to the span of inputs and prescribed projection ranges.

Two truncations suffice for uniform row bounds.
\begin{enumerate}
\item Discard measurement rows shorter than $N^{-12}$. The rest fit
$d_1$ since squared lengths sum to at most $h^6\dim E'$ by
\eqref{eq:cov-17}. By Proposition~\ref{prop:cov-rows} each actual row
uses coefficients of bounded $\ell_1$ norm, so its discarded part costs
$O(\sqrt{p_0}N^{-12})$ in $L^{p_0}$ on reference samples, matches and
conditional means.
\item Let $H'$ span all physical readout ranges, including inputs and
prescribed ranges at all positions and profiles, so
$\dim H'\le N^{4g_k+24020}$. For each profile retain only
\[
 \#\{j:\|P_{H'}F_a^\top e_j\|\ge N^{-6}\}
 \le N^{12}\|F_a P_{H'}\|_{\rm HS}^2
 \lesssim N^{12}B_*^{2p}\dim H'\le N^{5g_k}
\]
actual rows by \eqref{de:profile}. The others cost $N^{-6}$ times the
physical norm, at most $N^2$ before repairs. Bound repairs separately by
$\|F_a\|\lesssim B_*^p$. The same estimates in moments preserve the
$O(\epsilon_h)$ bound. Use exact projections for specially selected rows.
\end{enumerate}

For $L=G+R_o$ in Proposition~\ref{prop:cov-rows}(3), apply the restriction
to $P=L-s_1L_fL_f^\top$ with readout $\Lambda_1^{1/2}P^{1/2}$ in the
$\Lambda_1$ coordinates. Use as common space the span of all restricted
images, the inputs $\Lambda_1^{1/2}L_f u_i$ and the transformed cut
spaces $\Lambda_1^{-1/2}S$. Its dimension is at most $N^{6g_k}$ and
the pullback identity again preserves the traces. Since $\Lambda_1\succeq I$,
\eqref{de:profile} and \eqref{pr:normalized} bound the actual row operators
$F_a\Lambda_1^{-1/2}$ by $O(B_*^p)$. Thus this space
also suffices for the additional Gaussian coordinates.


\section{An arbitrary terminal subspace}\label{sec:tail}
\providecommand{\avgt}{\operatorname*{avg}_{t}}
\providecommand{\tailE}{\mathbb E}
\providecommand{\tailK}{\mathsf K}

At a large endpoint we may omit some observations but the fractions
kept must agree on all initial atoms. We enforce this with a single
precision matrix chosen for all atoms. Use the nonroot data of
Section~\ref{sec:covariances}, \eqref{de:jin} and Section~\ref{sec:ref-dim}.
At each pair sum $T,b_o$ as in \eqref{eq:cov-series}, \eqref{eq:cov-13},
write $\varrho=\dim S+\dim S^+$, and put $d_0=d(a,c)$. Let $\dim S_*\le N$.

\begin{proposition}[A terminal space of arbitrary rank]\label{prop:tail}
Suppose $\varrho\ge h^{100}\chi^{10}$ at every ordinary pair. There is a play,
centered given the initial information, with insertions
$(\vartheta_i s_i-\beta_i)\bar a_i$ and
\[
  0\le\vartheta_i\le1,\qquad
  \sum_i(1-\vartheta_i)\le N^4,\qquad
  |\beta_i|\le1.01\vartheta_i+N^{.1}(1-\vartheta_i).
\]
Here the fractions are deterministic and common, and $\beta_i$ is predictable.
One change in $S^\perp$ before each test suffices. At the test,
\begin{align*}
 \|A_a^{1/2}y\|^2&\lesssim b_o+\varrho+t_*T,&
 \|F_a y\|_\infty&\lesssim 1,\\
 |x(c)^\top y|+|z^\top y|&\lesssim h^{503}+h^{-100}t_*T,&
 |(x(a)-x(c))^\top y|&\lesssim\chi^2 d_0 .
\end{align*}
Test states have norm at most $N^2$. After a change in $S_*^\perp$ the
endpoint has norm at most $e^{-u}$. With $n$ insertions and $l$ pairs,
the sum of deterministic bounds on the individual changes, uniform within
each profile, is at most $N^8(n+1+\sqrt{(n+1)(l+1)})$.
\end{proposition}

\subsection{The reference variables and their tests}\label{sec:the-reference-variables-and-their-tests}

In this section $p$ denotes a moment order. Set
\[
 p=\lceil10^5u\rceil=(\log N)^{1+o(1)},\qquad
 \tailK=p^{.05},\qquad \epsilon=p^{-2/3},\qquad
 a_0=10^5\log p .
\]
Both operation and measurement counts are $\le e^{p/100}$.
Use Lemma~\ref{lem:cov-projection} on $L_hu_i$ in a prescribed
Gaussian block. In the free block use a fixed readout with a
different distribution for each profile. Put
\[
 \Lambda=\Lambda_1,\quad L=G+R_o,\quad P=L-s_1[L_f]^2,\quad
 c_1=C_1\sqrt{\log(2J_1)},\quad
 \mathcal L(w,v)=\sqrt{s_1}L_f w+c_1\Lambda^{-1/2}v .
\]
Sample $w,g_1$ standard Gaussian and $Z$ by Lemma~\ref{lem:ref-law}
for $P$ in Proposition~\ref{prop:cov-rows}(3), all independently, and set
$v=c_1^{-1}\Lambda^{1/2}P^{1/2}Z+h^{-5000}g_1$.
Use Section~\ref{sec:ref-dim}, retaining for $w$ the span of the $u_i$
and all cut and endpoint pullbacks by $L_f^\top$.

The free input $(u_i/\sqrt{s_1},0)$ reads out to $L_fu_i$.
Divide the combined inputs by a common constant, compensate in
the readouts, and complete to unit length with one Gaussian
coordinate discarded at each projection. Thus all inputs are
common unit vectors in independent standard Gaussian coordinates.
At a cut use the common space $S'=\mathcal L^\top S\oplus T_0$,
where $T_0$ is the prescribed projection space, and set
$\Pi=I_f\oplus P_{T_0}$, $r=2\varrho\ge\dim S'$.
Use the corresponding projection of rank at most $2N$ at the end.
We have $p^4\le r\le4N$.

Write $Y_o$ for the full sample. By \eqref{eq:cov-16} and the convex order bound in
Lemma~\ref{lem:ref-law}, taking $C_1$ large gives
\begin{equation}\label{eq:tailgauss}
 Y_o\preceq_{\rm cx} g,\qquad Y_o=Y'_o+\sigma g',
 \qquad \sigma=h^{-5000},\qquad \sigma^{-2}\le e^{a_0},
\end{equation}
with standard Gaussians $g,g'$ and $g'$ independent of $Y'_o$.
Indeed the map $C_o$ from the independent factors to $Y_o$ is a contraction
even after doubling the map on $Z$.

Set $V_o^\top V_o=I+\mathcal L^\top A_a\mathcal L$ on the free block,
zero elsewhere. By \eqref{eq:cov-16},
$\|\Lambda^{1/2}\mathcal L\|^2\lesssim\log(2J_1)$, so
$\|V_o\|^2\le\tailK$. For $b=\min(2b_o,\tailK r)\ge r$
test the maximum of
\begin{equation}\label{eq:tailtest}
 \|V_o y\|/\sqrt b,\qquad \max_j |f_{jo}^\top y_f|,\qquad
 \mathcal M_o(P_{T_0}y_{\rm pr}).
\end{equation}
The middle term uses retained rows of $F_a\mathcal L$ and pullbacks
of $x(c),z,x(a)-x(c)$ divided, for these scalars, by $\sqrt p$
times their norm. Omit zero functionals here and below.
The prescribed test $\mathcal M_o$ takes the maximum in
\eqref{eq:cov-21} divided by the indicated bounds, using retained
rows, and adds $x(a)-x(c)$ at the same scalar normalization
with its projected pullback.

Both row and prescribed tests on $Y_o$ are $O(1)$ in $L^p$.
For actual free rows this uses the support and deletion bounds,
since the two Gaussian contributions have standard deviations
$O(h^{-100})$ and $O(h^{-4999})$ by \eqref{eq:cov-18},
\eqref{de:profile} and \eqref{eq:cov-16}. Use \eqref{eq:tailgauss}
for the scalars and Lemma~\ref{lem:cov-projection} for the prescribed
block. The maxima cost bounded factors. Supporting vectors have
norm $O(\tailK)$ by the operator bounds and Gaussian second moments.

\paragraph{Energy after a noisy observation.}
For $D\succeq I$ write
\[
 H_o=A Y_o+g_0,\quad A^\top A=D-I,\quad
 q(D,S')=\tr e\big(P_{(S')^\perp}(D-I)P_{(S')^\perp}\big),\quad
 e(s)=\frac{s}{1+s},
\]
with independent standard Gaussian $g_0$. By singular value
decomposition the data depend only on $A^\top A$, up to isometry
and independent noise. Taking the square root keeps dimensions
within $d_1$. We claim
\begin{equation}\label{eq:tailbias}
 \big\|V_o\big(\tailE[Y_o\mid H_o,P_{S'}Y_o]
                  -\tailE[Y_o\mid H_o]\big)\big\|_{L^p}
 \lesssim \sqrt{b+\tailK q(D,S')}.
\end{equation}
Write $Y_o=C_o X$ with $X$ the independent factors. In the joint
observation let $Q$ project onto its row space in $(X,g_0)$ and
$Q_{11}$ be the $X$ block. For $B=P_{C_o^\top S'}$, $B'=I-B$,
\[
 Q_{11}=B+e(B'C_o^\top(D-I)C_o B').
\]
Indeed the noisy rows orthogonalized against the exact rows are
$[AC_o B',I]$. The second term has trace at most $q(D,S')$ by
reversing factors since $C_o B'C_o^\top\preceq P_{(S')^\perp}$.
Observing $H_o$ alone gives a smaller projection.

Apply \eqref{eq:ref-energy} with effective rank $\tr Q_{11}\le r+q$
and form $(C_o^\top V_o^\top V_o C_o)\oplus0$ of norm at most $\tailK$.
On the $Z$ block the form is bounded by
$P^{1/2}(A_a+\Lambda)P^{1/2}$, so Proposition~\ref{prop:cov-rows}(3)
applies. The fluctuation term is $o(\sqrt r)$ and the second term
of $Q_{11}$ costs $\le\tailK q$ in the trace.
On $B$ the identity part costs $O(r)$, and the physical free
readout $[\sqrt{s_1}L_f,P^{1/2},c_1 h^{-5000}\Lambda^{-1/2}]$
has covariance $\widetilde L$ agreeing on $S$ with $L+H_1$,
$H_1=c_1^2 h^{-10000}\Lambda^{-1}$, since all cut pullbacks survive.
Thus the remaining trace is
\[
 E(A_a,\widetilde L,\widetilde L;S)
 \le 2E(A_a,L,L;S)+2\varrho\|A_a^{1/2}H_1A_a^{1/2}\|\lesssim b_o
\]
by \eqref{eq:cov-14} and \eqref{eq:cov-16}. Split the numerator
and bound the denominator on $S$ by $L$ and $H_1$ from below
respectively. The trace on $B$ is also at most $\tailK r$,
proving \eqref{eq:tailbias} by the triangle inequality.

\subsection{The dual of a centered play}\label{sec:live-dual}

Here and in Section~\ref{sec:return} we use the same version of
the game in Section~\ref{sec:game}. Minimize the maximum of linear
tests on states, plus $\omega\sum_i(1-\theta_i)$. Allow deterministic
projections between operations. Use centered insertions
$(\theta_i s_i-\beta_i)a_i$, $|\beta_i|\le c\theta_i+a(1-\theta_i)$
with $c\ge1$, $a\ge0$, predictable $\beta_i$ and $\theta$ in a
fixed polytope in the unit cube. A free change at $j$ is centered
and belongs to $U_j$. Either it is unrestricted there or we impose
\[
       \sum_j\max_{\text{histories in }I}\|\text{change at }j\|\le M
\]
on each class $I$ of initial atoms. Centering always refers to the
given law $Q$ conditional on the initial field.

\begin{lemma}[Remaining tests]\label{lem:dual}
Fix any probability on tests and test histories. From each test
vector subtract the same vector mass at the same time on fresh
$Q$-histories of the same initial atom. Choose any full-support
law $P$. Let $X$ be the remaining signed vector mass per unit of
$P$ on the current field, propagated backwards by adjoint projections.
Thus $\E_P[X\mid\mathcal F_0]=0$. At a disclosure
$X^-=\E_P[X^+\mid\mathrm{past}]$.

For each insertion take any initial-field scalar $\ell_i$ and put
\[
 Z_i=a_i^\top X_i^++\ell_i,\qquad
 \mu_i^+=\E_P|Z_i|,\qquad \mu_i^-=\E_P|\E_P[Z_i\mid\mathrm{past}]|.
\]
On each initial atom let the sum of absolute differences of the
conditional probabilities under $P$ and $Q$ be at most $\rho$. Use $c'\ge1,a'\ge0$ with
$(1+\rho)c'+\rho\le c$, $(1+\rho)a'\le a$. An upper bound for
the game is any uniform upper bound, over test laws and shifts, on
\begin{equation}\label{eq:dual}
 \min_\theta\sum_i
   \big[\theta_i(\mu_i^+-c'\mu_i^-)
      +(1-\theta_i)(\omega-a'\mu_i^-)\big]-M\nu/2,
 \quad
 \nu=\sum_I\max_j\E_P[\ind_I\|P_{U_j}X_j\|].
\end{equation}
Use $X_j$ at the change, including any test immediately after it.
For unrestricted changes consider only laws with $\nu=0$ and
omit the last term. The choice of $P$ may depend on the test law.
\end{lemma}
\begin{proof}
By minimax~\cite[corollary to Theorem~3.4]{Sio}, fix the test law first.
For compact test families their convex hull in the finite array of test masses is compact.
The subtraction preserves the pairing with every centered play.
By linearity, a decision pairs with $X$ at its own time under $P$.

At a maximizing change in each class take the negative unit
direction of $P_{U_j}X_j$ (zero at zero), subtract its conditional
$Q$-mean and multiply by $M/2$. This gives $-M\nu/2$ and proves
the unrestricted claim by scaling. For insertions first center
under $P$ with bounds $c',a'$, then subtract the conditional
$Q$-mean of the coefficient. This costs at most
$\rho((1+c')\theta_i+a'(1-\theta_i))$ in the predictable allowance
and leaves the pairing unchanged. The remaining finite linear program
has unrestricted multipliers $\ell_i$ for $P$-centering. For fixed
multipliers, bound $s_i Z_i$ by $|Z_i|$ and minimize over corrections
by taking the predictable sign of $\E_P[Z_i\mid\mathrm{past}]$.
This gives \eqref{eq:dual}. An empty maximum of lengths is zero.
\end{proof}

\subsection{Separation and the live vector}\label{sec:separation-and-the-live-vector}

Allow changes $r_j$ perpendicular to $\mathcal L^\top S_j$
on the free block. For each profile class $I$ require
\begin{equation}\label{eq:tailmove}
 \sum_j\max_{o\in I,\ {\rm histories}}\|r_j\|\le M=N^6(n+1).
\end{equation}
Minimize the largest of the tests \eqref{eq:tailtest} and
$e^{p/100}$ times the endpoint projection norm, plus
$N^{-3}\sum_i(1-\vartheta_i)$. Require centering under the original
laws $Q_o$ and $|\beta_i|\le1.01\vartheta_i+
C\sqrt p(1-\vartheta_i)$. This compact convex problem is feasible
by subtracting initial means.

Apply Lemma~\ref{lem:dual}. For the fixed test law write $m_o$
for the mass on initial atom $o$ and $R_o'$ for its conditional
history law, extended by the original conditional future (use
$Q_o$ if $m_o=0$). Choose initial probabilities $p_o\ge m_o/2$
of full support and conditional laws
\[
 P_o=(1-\delta)Q_o+\delta R_o',\qquad
 \delta=10^{-4},\qquad \alpha=10^{-3} .
\]
Write $\tailE_o,\tailE$ for expectations on the atom and their
mixture. Since $\rho\le2\delta$ we may use $c'=1+\alpha$,
$a'=C\sqrt p/2$. With $\ell_i=c_o$ on atom $o$ and
$Z^\pm=v^\top X^\pm+c_o$, $\mu^\pm=\tailE|Z^\pm|$, each insertion
of \eqref{eq:dual} therefore contributes
\begin{equation}\label{eq:tailoptions}
 \min\{\mu^+-(1+\alpha)\mu^-,\ N^{-3}-(C/2)\sqrt p\,\mu^-\}.
\end{equation}
The choice between zero and one is made after averaging over atoms.

The mixture gives $\|X\|\le e^{p/10}$ since all test vectors have
norm $\le e^{p/100}$ for large $p$ and projections are contractions.
It ends in the terminal space. At a cut $X^-=\Pi X^++B_0$,
where $B_0$ belongs to $w$ times the convex hull of the test vectors.
Here $w\le e^{p/10}$ is the unsigned density, with
$\sum_j\tailE w_j\le2$. Free changes pair with $X^-$.
For $p_I=\sum_{o\in I}p_o$ use conditional norms on class $I$ and put
\[
 \nu_I=p_I\max_j\tailE_I\|P_{(S'_j)^\perp}X_j^-\|,\qquad
 \lambda_I=C_0(\nu_I+p_I e^{-p/2}),\qquad \lambda_*=\sum_I\lambda_I .
\]
The projected vector lies in the free block, so $\nu=\sum_I\nu_I$
in \eqref{eq:dual}. For $p'=p/(p-1)$, interpolation gives at every cut
\begin{equation}\label{eq:tailerr}
 p_I\|P_{(S')^\perp}X^-\|_{L^{p'}(I)}\le\lambda_I/4
\end{equation}
for large $C_0$, since $x^{1-1/p}\lesssim x+e^{-p/2}$ for $x\ge0$.

\subsection{A potential with one observation for all atoms}\label{sec:a-potential-with-one-observation-for-all-atoms}

On each atom couple the current history $\mathcal A$ with $(Y_o,H_o)$
keeping $H_o$ independent of the history. Couple the same history
separately with a standard Gaussian $g$. For
$N^{-3}\le\theta=e^{-t}\le N^{-2}$ put
\[
 y_o=\tailE_o[Y_o\mid\mathcal A]+\epsilon D^{-1}\tailE_o[g\mid\mathcal A],
\]
\begin{equation}\label{eq:tailpotential}
 J_\lambda(X;D)=\tfrac\theta2\log\det D+
 \sup\left\{\tailE\langle X,y\rangle-\sum_I\lambda_I
              \|V_o y_o\|_{L^p(I)}\right\},\qquad
 J_\lambda(X)=\inf_{D\succeq I}J_\lambda(X;D).
\end{equation}
Write $J$ at zero penalties. The supremum is attained by tightness
and uniform integrability on finite histories. Independent couplings
give the determinant term. At a disclosure extend old couplings by
independent conditional sampling, so $J_\lambda(X^-)\le J_\lambda(X^+)$.
If $X$ lies in an $r_0$-dimensional space,
\begin{equation}\label{eq:tailend}
 J_\lambda(X)\le J(X)\lesssim r_0\theta p .
\end{equation}
Take $D=I+e^{8p}P_{\rm space}$ and subtract $e^{-4p}H_o$ in
the first pairing by independence. The two pairings cost at most
$2e^{-4p}\sqrt{r_0}\,e^{p/10}$.

\paragraph{Prescribed projections.}
We have $J_\lambda(\Pi X)\le J_\lambda(X)$. Given $D$ on
the right take $D'=(\Pi D^2\Pi|_U)^{1/2}\oplus I_{U^\perp}$
on the left, $U=\ran\Pi$. By compression $\det D'\le\det D$
and $D'|_U\succeq \Pi D\Pi|_U$ (square the latter).
Given a left coupling on $U$, simulate the weaker observation
$A|_U$ by a contraction and fresh noise restoring identity noise
covariance. Add fresh independent prescribed coordinates on $U^\perp$
and their contribution to the observation. It stays independent
of the history. For the Gaussian correction the conditional covariance
of $D^{-1}g$ on $U$ given the complement is $(\Pi D^2\Pi|_U)^{-1}$.
Thus use $(D')^{-1}g$ on $U$ as the residual and add the linear
prediction from a fresh complement. This preserves means on $U$,
zeros them outside and leaves the penalty unchanged.

\paragraph{Insertions.}
Let $\Delta J_\lambda=J_\lambda(X^+)-J_\lambda(X^-)$.
For some $0<c\le1/10$ we have
\begin{equation}\label{eq:tailincr}
 \Delta J_\lambda\ge
 \min\{c(\mu^+-(1+\alpha)\mu^-),\ \tfrac\theta2\log 2-C'\sqrt p\,\mu^-\}
 -O(\lambda_*\sqrt{\tailK p}+e^{-p/2}).
\end{equation}
Fix $D=I+R$ after the insertion and put $P=I-vv^\top$.
If $v^\top Rv\le1$, extend maximizing old couplings at $D$
independently of the disclosure given the past. Given $H_o,PY_o$
the input coordinate is Gaussian of variance $(1+v^\top Rv)^{-1}$.
Apply Lemma~\ref{lem:ref-line} after dilation $1/c$ with
$s=\sgn Z^+$, then Lemma~\ref{lem:ref-lift} on the same line
to restore the conditional law. The observation and history stay
unchanged. The move $cv(s-\gamma)$ has zero atom means, with
$|\gamma|\le1+\alpha$ depending only on the old sample and
observation. Thus $c_o$ may be added in the pairing, giving
\[
 \tailE[(s-\gamma) Z^+]=\mu^+-\tailE[\gamma Z^-]
 \ge\mu^+-(1+\alpha)\mu^- .
\]
The increase of the penalty is $O(\lambda_*\sqrt{\tailK})$.

Otherwise start with old couplings at
\[
 D'=I+P\left(R-\frac{Rvv^\top R}{1+v^\top Rv}\right)P.
\]
Elimination gives $\det D'=\det D/(1+v^\top Rv)$ and
$(D')^{-1}=PD^{-1}P+vv^\top$. In the observation at $D$ the
deleted input coordinate and noise have covariance
$I+(Av)(Av)^\top$. Whitening gives exactly the observation at $D'$
on $v^\perp$. Keep $PY_o$ and the whitened observation, undo the
whitening and draw the deleted coordinate conditionally.
For the correction use $Pg+zv$ with fresh standard $z$. Before
multiplying by $\epsilon$, the change in its conditional mean is
$v(v^\top D^{-1}P-v^\top)\tailE_o[g\mid\mathcal A^-]$.
Thus all changes point along $v$ and have $L^p$ norm $O(\sqrt p)$.
They are differences of conditional means of standard or smaller
Gaussians. Truncating these at $2\sqrt p$ costs in total
$O(\sqrt p\,\mu^-+e^{-p/2})$ in the pairing by
$\tailE|v^\top X^-|\le2\mu^-$ and $\|X^-\|_\infty\le e^{p/10}$.
Extend to the disclosure as before. The determinant gain gives
the second alternative. Infimizing over $D$ proves \eqref{eq:tailincr}.
Since $\theta\ge N^{-3}$ and $c\le1/10$, \eqref{eq:tailoptions}
is at most $c^{-1}\Delta J_\lambda+
O(\lambda_*\sqrt{\tailK p}+e^{-p/2})$ for large $C$.

\subsection{How much precision lies outside a cut?}\label{sec:how-much-precision-lies-outside-a-cut}

We need one estimate on the unpenalized potential. For fixed $X$ in a
space $S'$ of dimension at most $r$, let
\[
 U(B)=\sum_o p_o\sup\tailE_o\langle B X_o,g\rangle
      =\max_{C\in\mathcal C}\tr(BC)=\max_{C\in\mathcal C}\|BC\|_* .
\]
Here $\mathcal C$ consists of the matrices
$\sum p_o\tailE_o X_o g^\top$ over all couplings, and $\|\cdot\|_*$
denotes the nuclear norm. This compact convex set is invariant under
right orthogonal multiplication, giving the last equality. The function
$U$ is subadditive and increasing in $B^\top B$ by adding independent
Gaussian noise. Write $T_D$ for the first coupling value in $J(X;D)$.
Then
\begin{equation}\label{eq:tailsandwich}
 U((D+c_0 I)^{-1/2})\le T_D\le U(D^{-1/2}),\qquad
 c_0=\sigma^{-2}-1.
\end{equation}
For the lower bound impose independence of the history from both $Y'_o$
and $H_o$ in \eqref{eq:tailgauss}. Conditional on these, the residual is
Gaussian of covariance $(D+c_0 I)^{-1}$ and can be coupled optimally.
For the upper bound subtract $D^{-1}A^\top H_o$ in the pairing,
using independence of the history and $H_o$. The
remainder $D^{-1}(Y_o-A^\top g_0)$ is dominated in convex order by
$D^{-1/2}g$ by \eqref{eq:tailgauss}. Apply Lemma~\ref{lem:ref-lift}.

\begin{lemma}\label{lem:tailangle}
For this $X$ there is $\Delta_t\ge0$ with
$\int_{\mathbb R}\Delta_t\,dt\lesssim r a_0$ such that for every
$D\succeq I$,
\[
 \epsilon q(D,S')\lesssim
   \frac{J(X;D)-J(X)}{\theta}+r e^{-a_0}+a_0\Delta_t .
\]
\end{lemma}

\begin{proof}
We use just one Gaussian optimization, at the shifted parameter
$w=t+4a_0$. It will give both a trial precision and a certificate
that any substantial precision off $S'$ has an extra cost. Set
\[
 F(w)=\min_{0<B\preceq I}\{-\log\det B+e^w U(B)\}
     =\max_{C\in\mathcal C}\sum_i \rho(e^w s_i(C)),
\quad
 \rho(x)=\begin{cases}x&x\le1,\\1+\log x&x>1.\end{cases}
\]
Apply~\cite[Theorem~3.4]{Sio} to $-\log\det B+e^w\tr(BC)$, restricting
$B$ away from singularity by boundedness of $\mathcal C$.
In the left singular basis of $C$ each diagonal entry is at most
the corresponding singular value. Trying diagonal $B$ gives the
scalar sum as an upper bound on the minimum, with equality for
$(CC^\top)^{1/2}\in\mathcal C$ by Hadamard's inequality. Thus
we may take a positive semidefinite dual optimizer $C_w$. Put
$M=e^t C_w$ and let $u_i$ be the eigenvalues of $e^{4a_0}M$.
The primal optimizer satisfies
\[
 B^{-1}=\max(I,e^{4a_0}M),\qquad m_w=e^w U(B)=\sum_i\min(1,u_i).
\]
In particular $F$ is convex and $m_w$ is a subgradient in $[0,r]$.

Put $L_0=8a_0$ and $\Delta_t=m_{w+3L_0}-m_{w-3L_0}$.
Its integral is at most $6rL_0$. At most $4\Delta_t$ of the
$u_i$ lie in $[e^{-L_0},e^{L_0}]$. Indeed the second difference
of $F$ at spacing $3L_0$ is at most $3L_0\Delta_t$, while using
$C_w$ at both neighbors gives at least $3L_0/4$ per such eigenvalue.

\paragraph{One spectral split.}
Let $P$ project onto $u_i>e^{L_0}$, $V=I-P$ and write subscripts
for compressions. Define $G=\tr P+\log\det M_P$. The trial
\[
                    D=M_P^2\oplus B_V^{-2}
\]
has $D^{-1/2}\preceq e^{4a_0}B$ and $D^{-1}\preceq B$, since
$M_P\succeq e^{4a_0}I$. Thus by \eqref{eq:tailsandwich},
\[
 J(X)/\theta\le\log\det M_P-\log\det B_V+
                     (1+\epsilon e^{-4a_0})m_w
             \le G+O(a_0\Delta_t+r e^{-a_0}).
\]
Only the middle eigenvalues contribute to $-\log\det B_V$, and
$m_w-\tr P\le4\Delta_t+r e^{-L_0}$.

For the opposite bound write any $D$ on $P\oplus V$ as
\[
 D=\begin{pmatrix}
 A_1&A_1^{1/2} Z^\top\\ Z A_1^{1/2}&H+ZZ^\top
 \end{pmatrix},\qquad A_1,H\succeq I .
\]
Use $C_w$ restricted to the columns of $P$ in both Gaussian
lower bounds. The compression of $(D+c_0 I)^{-1}$ dominates
$(A_1+c_0 I)^{-1}$ and the lower left block of $D^{-1}$ is
$-H^{-1}ZA_1^{-1/2}$. Thus
\begin{align*}
 J(X;D)/\theta\ \ge\ &
 \tfrac12\log\det A_1+\|(A_1+c_0 I)^{-1/2}M_P\|_*\\
 &+\tfrac12\log\det H+\epsilon\|H^{-1}ZA_1^{-1/2}M_P\|_* .
\end{align*}
For singular values $s_i$ in the first norm put
$E_*=\sum_i(s_i-1-\log s_i)$. The first line equals
$G+E_*-\tfrac12\log\det(I+c_0A_1^{-1})$.
Eigenvalues of $A_1$ above $e^{3a_0}$ cost at most $re^{-2a_0}$ in
the last logarithm. For each of the others there is a singular value
at least $e^{4a_0}/\sqrt{e^{3a_0}+e^{a_0}}$ since $M_P\succeq e^{4a_0}I$.
Half the corresponding excess pays the logarithm.

Since $(S')^\perp\subseteq\ran V$, compression and Rotfel'd's
inequality~\cite[(2.1)]{BH} for the concave $e(s)=s/(1+s)$ give
\[
 q(D,S')\le\tr e(H-I+ZZ^\top)\le\log\det H+\tr e(ZZ^\top).
\]
From $Z$ remove output directions where $H>2$ and input directions
where $A_1^{-1/2}M_P$ has left singular values below $1/2$.
The lost rank is $O(\log\det H+E_*)$ since these singular values
dominate the corresponding $s_i$. The residual nuclear norm is at
most $4\|H^{-1}ZA_1^{-1/2}M_P\|_*$ by restricted inversion.
Use interlacing, losing at most one per removed direction,
and $e(x^2)\le x$ for $x\ge0$. This pays $c_2\epsilon q$.
\end{proof}

\subsection{Paying for a cut and finishing the proof}\label{sec:paying-for-a-cut-and-finishing-the-proof}

Fix a cut. Write $X=P_{S'}X^-$, $E_0=X^--X$,
$X'=\Pi X^+$, $q=q(D,S')$, and $\alpha_0=\tailE w+e^{-p/3}$.
The penalty absorbs $E_0$ by \eqref{eq:tailerr} since this error is in
the free block. Thus $J_\lambda(X^-)\le J(X)$.
For fixed $D$ we claim
\begin{align}
 J_\lambda(X^-;D)-J_\lambda(X';D)
   &\lesssim \alpha_0(1+\sqrt{\tailK q/r}),\label{eq:tailcutone}\\
 J(X;D)-J_\lambda(X';D)
   &\lesssim \alpha_0(1+\sqrt{\tailK q/r})
                    +\lambda_*\sqrt{\tailK(r+q)}.\label{eq:tailcuttwo}
\end{align}
In any coupling resample $Y_o$ given $(H_o,P_{S'}Y_o)$
and $g$ given $P_{S'}D^{-1}g$, forgetting the history given those data.
The new means $\widetilde y_o$ preserve the $S'$ component and obey
\[
 \|V_o\widetilde y_o\|_{L^p(P_o)}\lesssim\sqrt{b+\tailK q}
\]
by \eqref{eq:tailbias}, independence of history and $H_o$, and Jensen.
The Gaussian correction costs $O(\epsilon\sqrt{\tailK}(\sqrt r+\sqrt p))$.

For a penalized optimizer at $X^-$ replace only class $I$.
Writing $L_I,\widetilde L_I$ for its old and new energy norms,
optimality and \eqref{eq:tailerr} imply
\[
 \lambda_I(L_I-\widetilde L_I)
 \le p_I\tailE_I\langle E_0,y-\widetilde y\rangle
 \le (\lambda_I/4)(L_I+\widetilde L_I).
\]
Thus $L_I\le5\widetilde L_I/3$. Since $b$ is constant per class,
the normalized energy has joint $L^p$ norm $O(1+\sqrt{\tailK q/r})$.
Other tests are bounded in $L^p$ by Jensen and the marginal estimates,
using $\epsilon\tailK\sqrt p\lesssim1$ and Gaussian contraction.
Pair $B_0$ against these means by $\|w\|_{p'}\lesssim\alpha_0$
and use the same couplings at $X'$. This gives \eqref{eq:tailcutone}.
For \eqref{eq:tailcuttwo}, resample all classes of an unpenalized
optimizer at $X$. Its value at $X$ persists and the penalty and
$E_0$ pairing cost the additional term.

Average uniformly in $t\in[2\log N,3\log N]$. We show
\begin{equation}\label{eq:tailavg}
 \avgt\big(J_\lambda(X^-)-J_\lambda(X')\big)_+
 \lesssim \alpha_0\left(1+p^{.53}\mathbf1_{\{\lambda_*>N^{-4}\}}\right).
\end{equation}
On positive differences approximate the infimum at $X'$ closely
enough that $J_\lambda(X';D)\le J_\lambda(X^-)\le J(X)\lesssim r\theta p$.
Thus $q\le\log\det D\lesssim rp$ and \eqref{eq:tailcutone} gives
$O(\alpha_0p^{.53})$ pointwise in the limit.
If $\lambda_*\le N^{-4}$ split the average as follows.
\begin{itemize}
\item Below $\theta=\alpha_0/(rp)$ integrate $O(r\theta p)$,
giving $O(\alpha_0)$ even before division by $\log N$.
\item Up to $\theta=p^6\alpha_0/r$ the interval has length
$\le7\log p$, so the pointwise bound suffices.
\item Above that threshold \eqref{eq:tailcuttwo} yields
\[
 J(X;D)-J(X)\lesssim\alpha_0p^{.53}
       +N^{-4}\sqrt{\tailK rp}\lesssim r\theta p^{-3}.
\]
By Lemma~\ref{lem:tailangle}, $\tailK q/r\lesssim
\tailK\epsilon^{-1}(p^{-3}+e^{-a_0}+a_0\Delta_t/r)$.
The average of this majorant is $o(1)$ since
$\tailK\epsilon^{-1}a_0^2=o(\log N)$. Substitute into
\eqref{eq:tailcutone} before taking the limit and apply
Cauchy--Schwarz.
\end{itemize}
This proves \eqref{eq:tailavg} without selecting optimizers.
The potentials are measurable as infima of affine functions of $\theta$.

\paragraph{Summation.}
By the prescribed projection inequality \eqref{eq:tailavg} also
bounds the actual cut loss. Telescope \eqref{eq:tailincr}, using
monotonicity at passive disclosures, $\sum_j\alpha_{0,j}\le3$ and
terminal cost $O(p/N)$ by \eqref{eq:tailend}. The averaged dual bound is
\[
 C_3\big(1+p^{.53}\ind_{\{\lambda_*>N^{-4}\}}
             +n\lambda_*\sqrt{\tailK p}\big)-M\nu/2\le O(1)
\]
since $\lambda_*=C_0(\nu+e^{-p/2})$ and $M=N^6(n+1)$.
Thus minimax gives the tests, centering and $\sum_i(1-\vartheta_i)=O(N^3)$.

\paragraph{Return to the physical space.}
The free tests and \eqref{eq:cov-21} give the energy and row bounds.
Use $\Lambda\succeq ([x(c)]^2+[z]^2)/J_1$ and \eqref{de:profile} to obtain
\[
 \|\mathcal L^\top x(c)\|+\|\mathcal L^\top z\|
 \lesssim\sqrt{J_1\log(2J_1)},\qquad
 \|x(a)-x(c)\|\lesssim\chi d_0 .
\]
Even with prescribed readout norm $O(\sqrt h)$ the last scalar costs
$O(\sqrt{ph}\,\chi d_0)\lesssim\chi^2d_0$.
The norm bound $N^2$ follows from $b\le\tailK r$ and the prescribed
projected norm, covering discarded rows. Project at the end onto
$\mathcal L^\top S_*\oplus T_{0,*}$, preserving the physical pairings.
The bound $O(e^{-p/100})$ gives norm $\le e^{-u}$ after readout.

Finally $\|\mathcal L\|\lesssim\sqrt{\log(2J_1)}$, so \eqref{eq:tailmove} costs
at most $h^{o(1)}N^6(n+1)$ physically. For the prescribed block apply
\eqref{eq:ref-distance} with projected rank at most $N$, projected norm $O(\sqrt N)$,
insertion size $O(\sqrt p)$ and readout norm $O(\sqrt h)$. This costs
$O(N^3(n+1+\sqrt{(n+1)(l+1)}))$, since the two maps agree on
the projected range. The last projection costs at most the previous
state bound plus $O(N^{.1}n)$ for intervening inputs. As
$C\sqrt p\le N^{.1}$, this proves Proposition~\ref{prop:tail}.
\hfill$\square$


\section{Solving a segment}\label{sec:segments}

The order of decisions matters. We mark insertions once, on a common
reference process. The recursive play on these marks may then tell us
which rows to protect. A second, independent factor in the reference
law lets us honor this request without revisiting the marks.

Use the data of Sections~\ref{sec:covariances} and~\ref{sec:ref-dim},
$u=10^9g_kh$, $\eta=k^{-3}$, $\epsilon_h=(\log h)^{-.05}$. At all
ordinary pairs suppose $\varrho>r\ge h^{200}\chi^{20}$. Let the terminal
space $S_*$ have rank at most $b$, where $r\le b\le N$.
Off the root use $b=r$, $D=r^{1000}$, and call a pair large if
$\varrho>D$. At the root classify all pairs as small.

\begin{proposition}[A segment with a prescribed end]\label{prop:segments}
Using only common data, mark at most $Cb^{1.1}\eta^{-2}u$ insertions.
On each maximal stretch of large pairs, possibly separated by inputs,
allow a set $J$ of at most $r^{34}$ retained rows of
Section~\ref{sec:ref-dim} to be specified by any fixed rule using
the history at the first pair. Then there is a centered play with
terminal norm at most $e^{-u}$. Its coefficients are predictable of
magnitude at most $\eta$ at marks, and $s_i-\beta_i$ elsewhere with
$\beta_i$ predictable, $|\beta_i|\le1.01$.
At every pair its state $Y$ satisfies
\begin{equation}\label{eq:segment}
\begin{aligned}
 \|F_a Y\|_\infty&\lesssim1,\qquad
 |(x(a)-x(c))^\top Y|\lesssim\chi^2d(a,c),\\
 |x(c)^\top Y|+|z^\top Y|&\lesssim h^{503}+h^{-100}t_*T .
\end{aligned}
\end{equation}
At the root $\|A_a^{1/2}Y\|^2\lesssim \varrho+T$. Elsewhere
\begin{align}
 \|A_a^{1/2}Y\|^2&\lesssim \varrho+t_*T+b_o+
      \chi_0 \varrho\,\ind_{\{\varrho\le D\}}+\chi_f D\,\ind_{\{\varrho>D\}},
      \label{eq:close-energy}\\
 |(F_aY)_j|&\lesssim\epsilon_h
       \qquad(\varrho\le D\ \text{or}\ j\in J).\label{eq:close-rows}
\end{align}
Sum scores over the pair. At tests and after changes
$\|Y\|\le N^2$. Movement per profile for $n$ inputs and $l$ pairs
is at most $N^6(n+1+\sqrt{(n+1)(l+1)})$.
\end{proposition}

\subsection{Two conditioning estimates}

\begin{lemma}[Local resampling]\label{lem:resample}
Let $W$ have a log-concave density and let $H$ be a finite-valued variable coupled to
it. With $z$ an independent standard normal and $A=W-vz$, put
\[
 t=\E\,\mathrm{TV}\big(\mathcal L(z\mid A,H),\mathcal L(z\mid A)\big).
\]
For $0<\delta\le1$ there is a transition from $W$ to $W^-$, independent of $H$ given
$W$, preserving the law of $W$, with
\[
 W-W^-=v\Delta,\qquad |\Delta|\le2\delta,\qquad
 I(W\mathbin{;}H)-I(W^-\mathbin{;}H)\gtrsim\delta^2t^2 .
\]
Here $I$ is mutual information and $\mathrm{TV}$ is half the $L^1$ distance.
\end{lemma}

\begin{proof}
Take $C=z+U$ with independent $U$ uniform on $[-\delta,\delta]$
and resample $z^-$ given $A,C$ alone. Then $W^-=A+vz^-$ has the required
law and displacement. Data processing gives a loss of at least
$I(z\mathbin{;}H\mid A,C)$.

Given $A$, the kernel $z\to C\to z^-$ is a conditional expectation
composed with its adjoint, hence positive and reversible. For starting
points within $\delta$, the uniform intervals overlap by at least half.
The law of $z$ given $A$ is a log-concave tilt of a standard Gaussian,
so it inherits the Gaussian isoperimetric bound by contraction
\cite[Theorem~2.2]{Har}. Thus \cite[Theorem~18(3) and Lemmas~26--27]{ALPW}
gives a spectral gap $\gtrsim\delta^2$.
For $p=\sqrt{\Pr(H=\cdot\mid A,z)}$ the Dirichlet form is the expected
variance given $A,C$, summed over coordinates. Apply the Hellinger
inequalities~\cite[Lemmas~2.3--2.4]{Tsy} to an independent copy given
$A$ and to $\sqrt{\Pr(H=\cdot\mid A,C)}$, respectively, for the first
and last steps below.
\[
 t^2\le2\E\operatorname{Var}(p\mid A)
 \lesssim\delta^{-2}\E\operatorname{Var}(p\mid A,C)
 \le\delta^{-2}I(z\mathbin{;}H\mid A,C).\qedhere
\]
\end{proof}

\begin{lemma}[A projection chosen by a message]\label{lem:fiber}
Let $X$ be a product of the laws of Lemma~\ref{lem:ref-law}, possibly
including standard Gaussian factors, and let $g$ be independent of $X$.
A message $I$ with at most $m$ values may depend on both. Fix an
orthogonal projection $P_i$ for each value and write
$u_i(P_iX)=\E[X\mid P_iX]$. For $p\ge2$,
\[
 \left\|\E[X\mid g,I,P_I X]-u_I(P_I X)\right\|_{L^p}
          \lesssim\sqrt{p+\log m}.
\]
\end{lemma}
\begin{proof}
Fix $i$ and condition on $g,P_iX$. The fiber comparison in the proof of
Lemma~\ref{lem:ref-law} bounds the moment generating function of every
centered unit linear functional by $\exp(2s^2)$. On the event $I=i$ of conditional
probability $q_i>0$, Jensen in the direction of the mean shift
and optimization in $s$ bound its length by $C\sqrt{\log(1/q_i)}$.
Each $i$ contributes at most $e^{-t}/m$ to
$\Pr(\log(1/q_I)>\log m+t)$ by conditioning on its own fixed
projection. Sum over $i$ and integrate the tail.
\end{proof}

\subsection{The backward pass}\label{sec:one-common-free-component}

\begin{proof}[Proof of Proposition~\ref{prop:segments}]
The free part of the state has readout $L_1X+L_2Z_o$. Use independent
laws of Lemma~\ref{lem:ref-law} with the measurements in
Section~\ref{sec:covariances} restricted as in Section~\ref{sec:ref-dim}.
The table gives the input in $X$, the form used for matching and the
score of a small pair.
\[
\begin{array}{c|cc|c|c|c}
 &L_1&L_2&\text{input}&\text{form}& B_f\\ \hline
 \text{root}&P^{1/2}&0&P^{1/2}\bar a_i&P^{1/2}A_cP^{1/2}
 &\min(\chi \varrho,\varrho+T)\\
 \text{otherwise}&G^{1/2}&R_o^{1/2}&G^{-1/2}L_f u_i&D_c
 &b_c+\chi_0 \varrho
\end{array}
\]
Only $X$ receives free inputs. Together with the prescribed Gaussian
part of Lemma~\ref{lem:cov-projection} these inputs have bounded
length and read out to the given input. Realize each prescribed
projection $P_T$ by changing the current isometry $I_-$ into a larger
space to $I_-P_T+I_{\rm new}(I-P_T)$ with fresh orthogonal coordinates.
Insert by this isometry and read by its adjoint. The effect on an actual
state is projection since unused coordinates are zero. One copy per
pair fits $d_1=\lceil N^{100g_k}\rceil$. Let $g$ be an independent
standard Gaussian there and write $W=(X,g)$. Write a combined input
as $\gamma v$ with $\gamma\ge1$ fixed and $\|v\|\le1$.

\paragraph{What we record.}
At the end round the projections of $X$ on $L_1^\top S_*$ and of $g$
on the final prescribed space in orthonormal coordinates with mesh
$e^{-30u}$ and overflow beyond $e^{2u}$. This message $H$ has
$\log|\ran H|\lesssim bu$. Carry it backwards, using kernels that
depend only on $W$, keeping $Z_o$ fixed and independent throughout.
Center every reference output by its own conditional mean given $H$.
Linear identities survive, and the terminal projections after readout
have negligible expected excess over $e^{-10u}$ by subgaussianity.

Here negligible means at most $e^{-Cu}$ for any required fixed $C$.
A moment bound $O(A)$ at order $\lceil C'u\rceil$ with $A\le e^u$
gives negligible expected excess above a large multiple of $A$.
This allows summation over all tests. In \eqref{eq:ref-match} take
a sufficiently large fixed exponent and use Cauchy--Schwarz with
subgaussianity on the exceptional event.

\paragraph{Between insertions.}
In each gap consider the small pairs in order. Group together the
first through the last with score below twice the minimum, including
all pairs between them. Recurse to the left and right. Each group's
endpoint scores sum to at most four times every inside score. The
minimum doubles at each descent, so there are at most twice the
score ratio, hence $O(N^2)$ groups.

Through each group use one match from \eqref{eq:ref-match} on $X$
between the pullbacks of the first incoming and last outgoing
spaces by $L_1^\top$. Sample backwards from the outgoing reference,
keeping $g$ fixed. Use the endpoint pair ranks as nominal ranks.
If large pairs separate successive groups, cover just those pairs
with one more match between the adjacent outgoing and incoming
spaces. At a shared side combine the two changes, which preserve
the same projection. Elsewhere use identity kernels.

These matches cover the interval from the first small pair to the
last. At small pairs their squared energy is $O(B_f)$ by
\eqref{eq:cov-14}, \eqref{eq:cov-20} and \eqref{eq:ref-match}.
The term $\chi_0\varrho$ pays for the identity in \eqref{eq:cov-14}.
The rank condition follows from $\varrho>r$, $J_*\le h^3$ and the form
norm bounds. Off the root each match has nominal rank at most $2D$,
so at all intervening large pairs it costs $O(\chi_f D)$ by
\eqref{eq:cov-15}. On this entire interval the actual second component
will be zero.

\paragraph{Which insertions to mark.}
At each input apply Lemma~\ref{lem:resample} backwards to $W$ with
$\delta=c_3\eta$. Information loss telescopes, since all intervening
kernels obey data processing. Thus
$\sum_i t_i^2\lesssim(c_3\eta)^{-2}bu$. Mark $t_i>b^{-1/20}$.
Also mark the recording positions in Lemma~\ref{lem:ref-terminal}
for precision $e^{-30u}$ and parameter $1/8$, dividing inputs by
$\gamma$, projecting the prescribed part as usual and the free part
only at the end. This recording has terminal rank at most $2b$,
so the combined count fits. We will use it to restore the full
observed coefficients.

Put $\alpha=10^{-3}$. For the later sample at each input put
$A=W-vz$ with $z$ independent standard normal. Except with negligible
probability the law of $z$ given $A$ places at most $\alpha^2/100$
in every interval of some fixed length $\delta_0$. Indeed the input
measurements are $O(h^{-100})\le J_*^{-4}\log^{-15}(2d_1)$ by
Section~\ref{sec:covariances}, so Lemma~\ref{lem:ref-law} applies.
Call $(A,H)$ good if this holds and revealing $H$ changes the law by
at most $\alpha^2/100$ in total variation. The law remains atomless
because $H$ is finite. The failure probability $p_i$ is $O(t_i)$
up to negligible error. For $m_0=4000$ independent copies, on the
unmarked set $\mathcal U$,
\[
 \sum_{i\in\mathcal U}p_i^{m_0}
 \lesssim b^{-(m_0-2)/20}(c_3\eta)^{-2}bu+\text{negligible error}
 \le b^{-100}.
\]
Choose a dilation $C_4$ with $C_4\delta_0/\gamma\ge10$, then
$c_3$ small enough for $4C_4m_0c_3\eta/\gamma\le\min(\eta/8,\alpha)$.

\subsection{The forward pass}

On each initial atom with law $Q$ temporarily use
$P=(1-\lambda)Q+\lambda Q'$ for arbitrary $Q'$ and
$\lambda=\min(\alpha,\epsilon_h)$. Maintain convex domination in
the separate coordinates by $C_4$ times the sum of the centered
copies. To lift, sample that sum given the history with mean equal
to the state by Lemma~\ref{lem:ref-lift}, then draw all its component
data conditionally. This preserves the product law before conditioning
on the history and uses no future observations. Start at zero.
Run each matched chain forward from a lift and average back to the
entry history. The matching identities make the changes legal,
and Jensen preserves domination. At the end project as in the recording.

\paragraph{Inputs.}
Sample the later reference given the earlier one and average back
to the past. The change in a centered copy is
$v(\Delta-\E[\Delta\mid H])$ with $|\Delta|\le2c_3\eta$.
This gives a centered predictable coefficient of magnitude at most
$4C_4m_0c_3\eta/\gamma$. At a mark take
$\theta_i=0$ and stop here. Otherwise lift again,
choose the first good copy and condition on all $(A,H)$ and the other
scalars. Before conditioning on history the chosen scalar still has
its law given its own pair. Thus $C_4 z/\gamma$ satisfies
Lemma~\ref{lem:ref-line}. Use \eqref{eq:ref-move}, doing nothing if
all copies fail. Including the preliminary change, we have a centered
coefficient $\theta_i s_i-\beta_i^0$ with predictable parameters
\[
 0\le\theta_i\le1,\qquad |\beta_i^0|\le1+2\alpha,\qquad
 \E_P(1-\theta_i)=p_i^{m_0}.
\]

\paragraph{Large pairs outside the matched intervals.}
In each unmatched portion of a gap update at its first pair, then
when $b_o$ falls below half its value at the last update. Hold the
free state in between. There are $O(1+\log N)$ updates at locations
fixed per profile. Throughout a stretch of large pairs let $S_{\rm next}$
be the next small incoming space or, failing that, $S_*$. Put
\[
 E_J=L_2^\top S_{\rm next}+
       \operatorname{span}\{L_2^\top F_a^\top e_j:j\in J\},
 \qquad \dim E_J\le2D.
\]
At each update lift and take the conditional mean of the lifted sum
given $J$ and, for every copy,
\[
 g,\quad H,\quad P_S(L_1X+L_2Z_o),\quad P_{E_J}Z_o .
\]
Average this mean back to the current history. Since $J$ is known
there and $H$ determines all centering terms, this preserves the
incoming projection, the prescribed coordinates and the second
component on $E_J$. The latter projection stays zero, as it starts
zero and no input changes it. Thus the second component contributes
nothing on $J$ and can be set to zero at the next small pair or
endpoint. This reset preserves domination by independence and centering
of the second factor. Both averages preserve it by Jensen.

To estimate the energy write $A=[L_1,L_2]^\top A_a[L_1,L_2]$.
For fixed $J$ the free observations enlarge $[L_1,L_2]^\top S$ by
at most $2D$ directions. The trace on that space is
$O(b_o+\chi_f D)$ and $\|A\|\lesssim\chi_f$ by
\eqref{eq:cov-14}--\eqref{eq:cov-15}. Ignoring $H$ and the choice
of $J$, Lemma~\ref{lem:ref-law} gives the conditional mean an
energy norm bounded in $L^{p_1}$, $p_1=\lceil r^{40}\rceil$, by
\[
 C(\sqrt{b_o+\chi_f D}+h^3p_1^{3/2}\sqrt{\chi_f})
 \lesssim\sqrt{b_o+\chi_f D}.
\]
There are at most $\exp(Cr^{34}g_kh)\le\exp(r^{36})$ possible sets,
so taking their maximum costs a bounded factor. Apply
Lemma~\ref{lem:fiber} to all free copies, with message consisting of
$J$ and all grid values, and the direct sum of their projections.
The extra energy norm is $O(\sqrt{\chi_f(p_1+r^{36}+ru)})$.
Subtracting the grid means costs no more by the same lemma with
zero projection. This proves the free energy estimate throughout
the portion by the update rule.

\paragraph{Other tests and outgoing states.}
The support estimates of Proposition~\ref{prop:cov-rows} and
Lemma~\ref{lem:cov-root} apply to the samples and matches. Use
\eqref{eq:cov-16}, \eqref{eq:cov-20} for the $O(\sqrt{J_1\log(2J_1)})$
pullbacks of $x(c),z$, and \eqref{de:profile}, \eqref{pr:normalized}
for $\|x(a)-x(c)\|\lesssim\chi d(a,c)$. Subgaussianity,
\eqref{eq:cov-21} and the discarded-row estimate of
Section~\ref{sec:ref-dim} now give the remaining bounds, including
the small row bound on $J$. Jensen preserves these estimates under
averaging and subtraction of grid means up to fixed factors.

At match exits the outgoing sample may be large. Project its first
component before centering onto the span of the pullbacks of the
last outgoing and next incoming spaces, using the next joint update
or the endpoint if appropriate. Carry the difference through inputs
and undo it at that next change, calculating all decisions on the
unmodified trajectory. It lies in both kernels and crosses no test.
By~\cite[Theorem~1]{HKZ} the rank-$\le2N$ projection has norm
$O(\sqrt N)$ with exponentially small expected excess. At joint updates the same bound
follows from the energy argument with the identity form, since an
update requires $D<\varrho\le2N$.

\paragraph{Transfer and repair.}
Include component and physical norm tests at threshold $N^{1.5}/4$
and the endpoint at $e^{-4u}$. Sum the positive excesses divided by
their thresholds, multiply by $e^{6u}$, and add
$\sum_{i\in\mathcal U}(1-\theta_i)$. Impose zero thresholds as
equalities. The sum of positive excesses is convex on each history with fixed
tests. The preceding bounds, Jensen's inequality for the two averages
at each update and the estimate on $\sum p_i^{m_0}$ give expected
loss at most $2b^{-100}$. Also impose
\[
 |\E_Q(\theta_i s_i-\beta_i^0)|\le.004,\qquad
 \|\E_Q F_aY\|_\infty\lesssim\epsilon_h.
\]
The first follows from $(2+2\alpha)\lambda/(1-\lambda)<.004$.
For the second, $P$-centering and the uniform row estimate bound
the left side by $(C\lambda+\text{negligible error})/(1-\lambda)$.
The projection rules, fixed change locations, predictability and mean
constraints are convex, since $J$ is fixed on each history.
Common finite boxes follow from uniform first moments and
$P\ge(1-\lambda)Q$. Lemma~\ref{lem:ref-transfer} bounds the loss
on every history by $2b^{-100}/\lambda\le b^{-80}$.
Subtract the $Q$-means of changes and coefficients. This at most
doubles the uniform bounds and leaves the endpoint below $e^{-3u}$.
Even when $J$ varies, the row mean constraint preserves
\eqref{eq:close-rows}.

Feed $(1-\theta_i)s_i-\E_Q[(1-\theta_i)s_i]$ at unmarked inputs to
the linear recording fixed above, correcting only at recording marks
and undoing the scaling by $\gamma$. The sum of absolute inputs is at
most $2b^{-80}$. By contraction the state and corrections are
$O(b^{-80})$, gaining $e^{-30u}$ at the endpoint. The same pullback
bounds and the unit-vector part of Lemma~\ref{lem:cov-projection}
cover this repair. It preserves centering and restores the full
coefficient with $|\beta_i|\le1+2\alpha+.004+O(b^{-80})$.
At marks the centered preliminary move costs at most $\eta/4$ and
the repair $o(\eta)$.

Finally there are $O(N^2)$ possible free changes per gap, at fixed
locations per profile. The state bounds and $O(\sqrt\chi)$ per
intervening input give $O(N^4(n+1))$ movement. For the prescribed
part \eqref{eq:ref-distance} gives
$O(N^3\sqrt h\,(n+1+\sqrt{(n+1)(l+1)}))$.
\end{proof}

\section{Describing a tested state}\label{sec:tags}
At a later visit we know the profile but may have forgotten the
initial atom. We encode the state by a representative shared across
atoms, with a small correction that restores the required projections
and the mean on each atom.

Fix a profile and positive-rank pairs with the same price data except for the spaces.
Denote their maximum prices by $C_i(e)$ as in Section~\ref{sec:oriented}. Put
\[
 |y|_a^2=\|V^\top y\|^2+\|W_a y\|^2.
\]
We have $VV^\top\succeq I$ and $|x(e)^\top y|\le\|e\|_a |y|_a$ with the norm in \eqref{pr:metric}.

\begin{lemma}[A finite set of representatives]\label{lem:code}
Let $y$ have mean zero on each initial atom $\beta$ and satisfy $L_y(e)\le C_i(e)$ for
all $i,e$. Fix $U\ge2$, $0<\epsilon\le1/10$ and a subspace $E_0$ of dimension at most
$2U$. From $\beta,y$ one can determine a new state $y'$ and a tag from a set of size
at most $\exp((CU/\epsilon)^C)$. The state stays centered on each atom,
$P_{E_0}y'=P_{E_0}y$ and $L_{y'}(e)\le(1+C\epsilon)C_i(e)$ for all $i,e$. One tag, the
flag, leaves $y'=y$ and guarantees $L_y(e)\le-2U$ whenever $C_i(e)\le U$. Every other
tag specifies, given just the profile, a representative $y_*$ with
\begin{equation}\label{eq:rep}
 |x(e-a)^\top(y'-y_*)|\le C\epsilon C_i(e),\qquad
 \|y'\|+\|y_*\|\le(CU/\epsilon)^C.
\end{equation}
\end{lemma}

\begin{proof}
If no cheap test $C_i(e)\le U$ exists, flag everything. Otherwise fix one,
$(i_0,e_0)$. By \eqref{pr:metric} and \eqref{eq:label-2}, every cheap label satisfies
$\|e-e_0\|_a\le C_5U$. Moreover
\[
 \max_{\|v\|_a\le T} C_{i_0}(e_0+v)\le L(T)=C(U+T)^C\qquad(T\ge1).
\]
Indeed apply \eqref{pr:convex} to each of the two nonnegative single prices at $e_0\pm
v$ and add to cancel their slopes. On the segments the row displacement from $a$ is
$O((U+T)Q_j(a)^{p/2})$. If this exceeds $Q_j(a)/2$ then $Q_j(a)\lesssim
(U+T)^{2/(2-p)}$. Otherwise the row sizes are comparable. Either way the curvature
relative to the norm at $a$ is polynomially bounded.

Write $h_y=L_y(e_0)\le U$. Maximizing over $v$ gives $T|y|_a\le L(T)-h_y$. Put
$v_0=\epsilon/(100(1+C_5)U)$, $T=10U/v_0$, and flag if $h_y<-H$, where $H\ge10L(T)$ is
a sufficiently large polynomial in $U/v_0$. At any cheap $e$, interpolate between
$e_0$ and $2e-e_0$ to obtain the flag bound. Denote the unflagged event by $G$. Since
$\E_\beta h_y\ge0$, the flag has probability at most $U/H$ and
$\E_\beta[|h_y|\ind_{G^c}]\le U$. Consequently
\[
 |\E_\beta[y\mid G]|_a\le v_0,\qquad
 |y|_a\le R_0=L(1)+H\quad\text{on }G.
\]
For the first inequality integrate the $T$-bound on $G^c$ and use centering.

On $G$ partition by the sign of $z^\top y$, by intervals of length $v_0$ for $h_y$,
and by cells of diameter $v_0$ for $Ay=(P_{E_0}y,x(e_0)^\top y,z^\top y)$ in the
quotient norm $\min_{Aw=t}|w|_a$. Its dimension is at most $2U+2$ and the image has
radius $R_0$. A volume packing gives at most $(CU/v_0)^{C(U+1)}$ cells in all. In the
convex hull $K_t$ of the states of each cell $t$ across all atoms, all the tests, the
bound $R_0$, and the closed sign and interval constraints persist.

We need a single finite catalogue that works for every atom.
Put $m=\lceil4R_0^2/v_0^2\rceil$. For every tuple of $m$ occupied
cells choose $g_i\in K_{t_i}$ minimizing the norm of their average.
The catalogue consists of all averages of $m$ such entries from
arbitrary tuples. With $B$ cells it has size at most $(mB^m)^m$.

Fix an atom. Draw $m$ independent states given $G$ and look up their
tuple. By minimality and the variance identity,
\[
 \E\left|m^{-1}\sum_i g_i\right|_a
 \le \E\left|m^{-1}\sum_i y_i\right|_a
 \le v_0+R_0/\sqrt m .
\]
For uniform independent $I\in[m]$, each conditional mean
$\E[g_I\mid t_I=t]$ is within $R_0/\sqrt m$ of some catalogue
entry $y_*(t)\in K_t$ by the same variance bound applied to that
conditional law. Hence $|\E_\beta[y_*(t(y))\mid G]|_a\le2v_0$.

Send the index of $y_*=y_*(t(y))$. With $A^\dagger$ the linear
right inverse of minimum $|\cdot|_a$-norm on the range, set
\[
 w=y_*+A^\dagger A(y-y_*),\qquad y'=w-\E_\beta[w-y\mid G].
\]
The first correction costs at most $v_0$ by cell diameter. The
second costs at most $4v_0$ and belongs to $\ker A$. This preserves
$Ay$ and centering. Since $h_{y'}=h_y$ differs from $h_{y_*}$ by
at most $v_0$,
\[
 L_{y'}(e)-L_{y_*}(e)\le v_0+5v_0\|e-e_0\|_a
 \lesssim\epsilon C_i(e)
\]
by \eqref{pr:metric} and \eqref{eq:label-2}.
Finally $|y'-y_*|_a\le5v_0$ and \eqref{pr:metric} give \eqref{eq:rep}.
\end{proof}

\begin{corollary}\label{cor:tags}
Suppose a short list in Section~\ref{sec:return} meets
\eqref{eq:short} and \eqref{eq:short-move}, with $1\le M_k\le N^{.01}$. If
$N^{-.01}\le\epsilon\le1/10$ and $(CU/\epsilon)^C\le\sqrt{\log N}$ with a sufficiently
large fixed constant, tags with at most $N$ values suffice at every pair with equal
nonzero spaces. For the state divided by $M_k$ the tests hold within factor
$1+C\epsilon$ everywhere, the flag gives $L_y(e)\le-U$ at cost at most $U$, and
otherwise \eqref{eq:rep} holds with decoding by profile, location and tag alone. The
unscaled norm bound becomes $2N^{2.5}$ and the movement prefactor becomes $N^{20}$.
Coefficients, centering and endpoint are unchanged.
\end{corollary}
\begin{proof}
Keep information constant between insertions, revealing any intervening information
just before the next insertion. This is possible since the list assertion applies to
every filtration. Flag ranks $>U$ at eligible pairs, where the condition is vacuous.
For each profile greedily partition each gap so the movement between tested states
within a block is at most $N^{-4}$, using deterministic bounds. The number of blocks
is at most one per gap plus $N^4$ times total movement.

Restrict a block to the interval from the first to the last eligible pair of rank at
most $U$, skipping an empty interval. If it contains a zero pair, use zero as
representative and leave the states unchanged. Otherwise the first normalized state
satisfies all tests in this interval within factor $1+N^{-2}$, because changing it by
$w$ changes the pairing by at most $CN\|w\|(1+E(a,e))$ by \eqref{pr:metric},
\eqref{pr:normalized} and \eqref{de:profile}. The same estimate justifies the zero
representative.

Apply Lemma~\ref{lem:code} to that first state after division by $1+N^{-2}$, with
$E_0$ the sum of the first incoming and last outgoing spaces. Undo the division and
add the same correction throughout the interval, undoing it at the final outgoing
change. Both changes are legal, centered and adapted. The old differences cost
$O(N^{-3})(1+E(a,e))$ in the representative estimate and $O(N^{-3})(1+U)$ on a cheap
test, within the stated bounds. Two changes of length at most $3N^{2.5}$ per interval
fit the new movement bound. The polynomial bound in \eqref{eq:rep} and
$\exp(\sqrt{\log N})+2<N$ give the norm and tag counts. An initially zero interval
remains zero by construction.
\end{proof}

\section{From short lists to arbitrary lengths}\label{sec:return}
The marks left by a short list form a sparser list at the next
smaller scale, but it can still be arbitrarily long at that scale.
Here we prove the implication we need at a \emph{fixed} level $k$.
We separate a failed bound, apply the shortening argument to the
separating law, and pay for its tests by telescoping the prices.

\subsection{The long-list version}\label{sec:long-version}
Off the root use the entry coordinates of Section~\ref{sec:common-input}, with
$\mathcal J=I$, anchor $c^\circ$, the stipulated row form at the anchor and
\eqref{de:long} with reference row weights inherited under Proposition~\ref{pr:descent} or
initialized at zero as in Section~\ref{sec:common-input}. Include inherited penalties
in the base matrices. Allow any finite number of operations. At $S_i$ make only the
first change, with price $C_{\rm in}(e)$ the maximum for $S_i$ and the next space,
even across insertions, using the final space if next and zero if absent. Use penalty
$N^{7000}P_S$. All ranks are at most $N^{.01}$.

Use the two types at $k+1$, with common $c_0$ and no bound on the number of initial
profiles $a_0$, $R_s\le N^{.001}$, allowable row ratio $2B_s$ and coefficient
$t_{s,k+1}$ in the indexed case. Test compact sets of labels which bound the state in
norm at a fixed multiplier, possibly varying by test and initial atom. For all such
labels and for $a_0,c_0,c^\circ$ require
\begin{equation}\label{eq:long-label}
                   \|e-c^\circ\|_{c^\circ}\le N^{.0001}.
\end{equation}
The balls $E(a_0,e)\le r^{100}$ used below bound the state by \eqref{eq:label-9}. We
allow terminal precision $e^{-Z}$ with $1\le Z\le N^{.1}$.

\begin{proposition}[From short to long lists]\label{prop:return}
Assume the short-list assertion at $k$. The long list admits a centered play at
multiplier $(1+C/k^2)M_k$, with
\begin{equation*}
 \xi_i=\theta_i s_i-\beta_i,\qquad
 |\beta_i|\le(c_k+3/k^2)\theta_i,\quad
 0\le\theta_i\le1,\quad\sum_i(1-\theta_i)\le N^{3g_k}.
\end{equation*}
The fractions are deterministic and common. They are all one unless the final accuracy
is required, in which case the play achieves that accuracy.
\end{proposition}

\subsection{A separating distribution}\label{sec:a-separating-distribution}
Split at zero spaces and reset there, centering on the initial field of each piece.
Only the last piece can need accuracy. Divide the inputs by $1+U_k^{-.5}$ to put them
in the unit ball by Corollary~\ref{de:entry}. We undo this factor at the end. For the
ordinary tests the linear labels are
\[
              B=\frac{x(e)+qz}{C_{\rm in}(e)},\qquad |q|\le1 .
\]
They have norm at most $N^{.1}$ by \eqref{de:newsize}, \eqref{eq:long-label} and
$C_{\rm in}\ge1$. For terminal accuracy test the final norm multiplied by
$\exp(2Z+10\log N)$.

Use Lemma~\ref{lem:dual} with $P=Q$, $c'=c=c_k+3/k^2$,
$a'=a=\omega=0$, changes unrestricted in $S_j^\perp$ and fractions
as in Proposition~\ref{prop:return}. Thus $X_j\in S_j$ at every
intervention. For arbitrary initial shifts it remains to bound
\begin{equation}\label{eq:longdual}
 \min_\theta\sum_i\theta_i(\E_Q|Z_i|-c\E_Q|A_i|),\qquad
 Z_i=a_i^\top X_i^++\ell_i,\quad
 A_i=\E_Q[Z_i\mid\mathcal F_{\rm before}].
\end{equation}
These bounds give actual plays by compactness. At a bounded
multiplier the tested states are bounded by assumption, hence so
are the single changes since the coefficients are bounded.
A free terminal change without a test may be zero.

\paragraph{Applying the clock.}
Sample a test with vector $B=B_{\rm orig}$ under the fixed test law,
extending the history by the original conditional future. Without
accuracy work separately on initial atoms before separation since
all fractions are one. Otherwise work on them jointly.
At each intervention delete the current test mass in one transition
without adding information. Up to the left cut the remaining vector
lies in $S_j$ by conditioning back, and at the right cut it belongs
to the next space, including any final space, or is zero.

Use \eqref{eq:clock-33} with $R=N^{.1}$, $K=2R$, dividing the
centered vector of Lemma~\ref{lem:dual} and the shifts by $K$.
In particular $\ell_i^0=\ell_i/K$ in the appendix.
Then $v_j^0=\E_Q[b_j^0\mid\mathcal F_0]/K$,
$z_i=Z_i/K$, $\mu_i^+=\E_Q|Z_i|$ and $\mu_i^-=\E_Q|A_i|$.
The shift bound follows by conditioning on $\mathcal F_0$.
Since $\sum_j\E_Q\|b_j^0\|\le R$ on ordinary tests and the
terminal label has norm $\le e^N-1$, all first moment bounds
hold by Jensen. Apply \eqref{eq:clock-38}--\eqref{eq:clock-39}
at an ordinary death with $S=S_j$, or with its successor for
the outgoing choice at an isolated deletion.

Use Proposition~\ref{prop:app-return} with $D=N$, $J_0=k^2$,
$G_0=g_k$, $\zeta=1/(2k^2)$ and $\sigma=1-1/J_0$. The list
sizes and preliminary omissions fit the asserted bounds. Use \eqref{eq:clock-34} with history law $Q$. At each parent let $G_i$ be \eqref{eq:app-penalty}. It
has rank at most $N^3$, norm at most $N^{6002}$ and satisfies the input estimate of
Lemma~\ref{lem:app-spaces}. The normalization $\mathcal J_b$ from
Section~\ref{sec:common-input} satisfies $I\preceq\mathcal J_b-G_i\preceq N^{.1} I$ by
\eqref{de:newnorm} and its proof. For each divided input $a_i$ use
\begin{equation}\label{eq:return-map}
 \bar a_i=(1+U_k^{-.2})^{-1}\mathcal J_b^{1/2}a_i,\qquad
 Y=(1+U_k^{-.2})P_{U_b}\mathcal J_b^{-1/2}y .
\end{equation}
The short pair comprises $\mathcal J_b^{-1/2}T_e,\mathcal J_b^{-1/2}T_e^+$, and the
final space is $\mathcal J_b^{-1/2}P_{U_b}$ applied to the endpoint live span. These
maps preserve legal changes and centering.

Apply the short assertion and Corollary~\ref{cor:tags}, taking the accurate version on
long blocks. Since $10g_k>6G_0$ and
$\sigma c-2\zeta=c-(c+1)/k^2\ge c_k$, we
get \eqref{eq:clock-40} and the endpoint bounds. Taking maxima over at most
$N^{24000}$ profiles in the movement bound fits \eqref{eq:clock-29}. Keep the state
zero until the first assigned insertion by omitting any earlier pairs, retaining all
the information. We still need to specify the predictions used by each short list and
prove \eqref{eq:clock-41}.

\subsection{Which prediction is available?}\label{sec:which-prediction-is-available}
Condition on a sampled ordinary test
of positive probability. Weight the routed law by the reciprocal price,
\[
                  d\mu=\frac{d\Pr}{C_{\rm in}(e)}
\]
where $e$ is the actual label at death. Then $\mu[1]\le1$ and $\mu[C_{\rm in}(e)]=1$.
Conditional on the underlying outcome the routing law is unchanged.

Write $\mathcal H_i$ for the compressed parent field and $\widehat{\mathcal H}_i$ for
its enlargement by the initial information and all earlier $O_j$ of
Section~\ref{sec:total-costs-and-the-information-on-a-route}. At each played pair
with equal nonzero spaces, form the provisional tag from $O_i$ by
Corollary~\ref{cor:tags} with $\epsilon=k^{-3}$ and $U=2(k+1)^3R_{k+1}$.
Elsewhere use a dummy tag without a flag. Partition the first-cut atoms
by these tags before drawing the next tuple and schedule. Count a flag
only on continuation. At a stop $\mathcal H_{i+1}$ is full, so $d_i=f_i=e$
regardless of the tag. Start
with $\mathcal L_1=\mathcal H_1$ for the first type of price and $\mathcal
L_1=\widehat{\mathcal H}_1$ for the indexed type. Set
\begin{align}
 \mathcal L_{i+1}
 &=\mathcal H_{i+1}\vee\widehat{\mathcal H}_i\vee
 \sigma(\text{tag at }i)\vee\sigma(O_i\text{ on the flag at }i),\label{eq:prediction-fields}\\
 \alpha_i&=\E_\mu[e\mid\mathcal L_i],\qquad
 d_i=\alpha_{i+1},\qquad f_i=\E_\mu[e\mid\widehat{\mathcal H}_{i+1}].\label{eq:predictions}
\end{align}
Use a dummy value off the flag and full information at stops. Then
$\mathcal L_i\subseteq\widehat{\mathcal H}_i\subseteq\mathcal
L_{i+1}\subseteq\widehat{\mathcal H}_{i+1}$, and $d_i=f_i$ on flags and stops. In
particular $a_0$ is known at $\mathcal L_1$. Null atoms may use fixed bounded
extensions.

\paragraph{Ideal prices.}
At the first visit inherit the price type, using $c_1=c_0$ in the indexed case. After
a flag use index $s=k+1$ and common label $c_{i+1}=\alpha_i$. All other later visits use
the first type. For that type put $c_i=\widehat \alpha_i=\alpha_i$. For the indexed type keep
the vector part and row signs of $\alpha_i$ (positive at zero), clipping each row size
$Q_j(\alpha_i)$ to $[Q_j(c_i)/B_s,B_sQ_j(c_i)]$ to obtain $\widehat \alpha_i$. The cost of this
clipping is
\begin{equation}\label{eq:clip}
 P_G(\alpha_i)-P_G(\widehat \alpha_i)-P_G'(\widehat \alpha_i)(\alpha_i-\widehat \alpha_i)
                \lesssim B_s^{-(p-1)}E(c_i,\alpha_i).
\end{equation}
Indeed by \eqref{pr:convex} it suffices to compare row divergences. Write
$u=Q_j(c_i)$, $v=Q_j(\alpha_i)$. For $v>B_su$ integration of the tail curvature costs
$O(v(B_su)^{1-p})$ against a divergence $\gtrsim vu^{1-p}$ by \eqref{pr:row}. For
$v<u/B_s$ the cost is $O((u/B_s)^{2-p})$ against $\gtrsim u^{2-p}$. Only the clipped
and original row at $\alpha_i$ must have agreeing signs.

Let $C_i$ be the larger of the two prices before raising the floors, at supporting
label $\widehat \alpha_i$, common label $c_i$, with the above reserves and $G_i$. Use cut
penalties $N^{2000}P_{T_e}$ and $N^{2000}P_{T_e^+}$ as in \eqref{eq:app-penalty}.

\paragraph{Admissibility.}
The means inherit \eqref{eq:long-label}. If $\|w-c^\circ\|_{c^\circ}\le R$ with
$R\ge1$, then $d(w,c^\circ)^2\lesssim R^2$ and the two row sizes have ratio in either
direction at most $C(1+R)^{2/(2-p)}$. For a change $\Delta$ small relative to
$Q_j(c^\circ)$ this is local comparison. Otherwise use
$d_j^2\lesssim|\Delta|^{2-p}\lesssim\Delta^2/Q_j(c^\circ)^p$. Clipping changes a row
by at most a constant times the original difference from $c_i$ on that row. This
verifies \eqref{de:anchor} also after clipping.

Use the common floor rule following Lemma~\ref{pr:raise} with $A=k^{20}$ and $B=B_s$
or $1$. Then $2AB^2\le(\log h)^{.00001}$ by \eqref{eq:reserves} and \eqref{pr:clock}.
For any fixed required $C$, \eqref{pr:clock} gives
\begin{equation*}
              (C(k+1)^3R_{k+1}k^3)^C\le(\log N)^{1/2}
\end{equation*}
since $(k+1)^{10^{12}}=o(\log L_k)$ uniformly for sufficiently large lower cutoffs.
This allows the new index and the chosen tag alphabet.
Proposition~\ref{de:common} now gives the input conditions
for \eqref{eq:return-map}.

\paragraph{Actual prices.}
Conditional tables at a parent use only routing weights through that parent. Later
weights average to the present one and the change of measure uses only the
original label. Thus we can play the list and form its tags before drawing the next
tuple and thresholds, as in Section~\ref{sec:total-costs-and-the-information-on-a-route}.

Without a final test work separately on initial atoms. Otherwise the first tuple
supplies $N^{24000}$ guesses for the initial atom. Use a matching entry when possible,
with fixed tie breaking, and any entry otherwise. From its later index the initial
atom can be read with failure probability at most $2N^{-40}$. Similarly,
Lemma~\ref{lem:app-delay} recovers $\widehat{\mathcal H}_i$ at $\mathcal H_{i+1}$ with
error $O(N^{-39})$ by a union bound over earlier indices. It also recovers the current
tag. Off a flag this gives all of $\mathcal L_{i+1}$. After a flag it supplies the
common $\alpha_i$, leaving only $O_i$ to specify the new profile. The new tuple offers $N^{24000}$ guesses for it. Use a matching entry as
before. The choice of profile uses only the enlarged parent field. The common data use
only the compressed one.

Use these decoding rules on every history. Fill missing table entries
with the common label. If the common data fail the size conditions
use the first type with the anchor. Check the profiles individually,
replacing an invalid one by the common label. Use this default also on unvisited
parents. The procedure never has to detect an incorrect guess.
The integrated $\mu$-mass of errors at each layer is $O(N^{-39})$
by the conditional routing estimates. Crucially, the actual state at a played positive visit is known at
$\widehat{\mathcal H}_{i+1}$, and on an unflagged visit its representative is known at
$\mathcal L_{i+1}$, even if decoding failed. Indeed the profile used is known at
$\widehat{\mathcal H}_i$ and the representative needs no other information from the
initial atom. Use zero on missing tests. The fields in \eqref{eq:prediction-fields}
use actual tags throughout.

\subsection{Telescoping and the cost of a message}\label{sec:telescoping-and-the-cost-of-a-message}
Let $F_0$ be the integrated number of flags. Sum over played positive pairs. We claim
\begin{align}
 \mathcal B:=\mu\left[\sum_i C_i(d_i)\right]
 &\le 1+Ck^{-4}+R_{k+1}F_0+O(N^{-50}), \label{eq:pred-cost}\\
 \mu\left[\sum_i C_i(f_i)\right]&\le\mathcal B+C\mu[E(a_0,e)] .\label{eq:pred-cost-full}
\end{align}

First omit clipping and reserves. Use the incoming cut $T$, except at an isolated
final cell where we use the larger price at $d_i$. This also maximizes the ideal price
since only rank and cut increment distinguish the choices. The contribution beyond
rank is
\[
      P_{G_i+N^{2000}P_T}(d_i)-P_{G_i}(\alpha_i)-P_{G_i}'(\alpha_i)(d_i-\alpha_i).
\]
Include unplayed visits with their nonnegative costs, using the incoming cut there.
Stopped paths stay fixed. The linear term integrates to zero on each whole layer. The
first term is at most $P_{G_{i+1}}(\alpha_{i+1})$ by monotonicity. At entry the supporting
plane of $P_0$ at $a_0$ bounds $\mu[P_{G_1}(\alpha_1)]$ from below by
$\mu[P_0(a_0)+P_0'(a_0)(e-a_0)]$. At termination
\eqref{eq:clock-39}--\eqref{eq:clock-38} give
\[
          \sum_i\dim T_i\le\dim S^\circ,\qquad
          G_{\rm end}\preceq N^{7000}P_{S^\circ}+E_0,\qquad
          E_0\succeq0,\quad \tr E_0\le N^{-100}.
\]
Here $S^\circ$ is the original death space, or its successor for the final outgoing
choice. We used $\|G_{\rm end}\|\le N^{6002}$. The error costs $O(N^{.2}\tr E_0)$ by
Lemma~\ref{pr:tangent} and the active scale bound. This proves the comparison against
$C_{\rm in}$ with its reserves removed.

On an indexed visit the integrated clipping cost is at most $Cs^{-10}\mu[E(c_i,\alpha_i)]$
on that event by \eqref{eq:clip} and $\E_\mu[d_i\mid\mathcal L_i]=\alpha_i$. At entry the
constant reserve is paid once. Both $E(c_0,\alpha_1)$ and $E(c_0,d_1)$ are bounded after
integration by $E(c_0,e)$. The decrease $t_{s,k+1}-t_{s,k}=C_6s^{-5}$ therefore pays
for entry clipping. Each new constant reserve follows a flag. Remaining clipping and
reserve costs together are at most
\[
 C\mu\left[\sum_{i\ge2} k^{-10}E(\alpha_{i-1},\alpha_i)
                    + k^{-4}E(\alpha_{i-1},d_i)\right]
       \lesssim k^{-4}\mu[E(a_0,e)] .
\]
In fact each expected divergence of successive conditional means is the expected
increase of $\Psi$, counted at most twice here. Use \eqref{pr:convex} to obtain
\eqref{eq:pred-cost}. For \eqref{eq:pred-cost-full} the two spaces coincide at
continuing visits and $d_i=f_i$ at stops. Apply the upper Taylor bound at $d_i$, using
that the data and played status are known at $\mathcal L_{i+1}$. The linear term
vanishes and $\mu[\sum_i E(d_i,f_i)]\le\mu[E(a_0,e)]$ by the interlacing fields.

\begin{proof}[Proof of Proposition~\ref{prop:return}]
Write $x_i=\mathcal J_b^{-1/2}x$, $z_i=\mathcal J_b^{-1/2}z$, and $y_i$ for the tagged
state divided by $M_k$. Put $\ell_i(w)=x_i(w)^\top y_i+|z_i^\top y_i|$. On correctly
decoded visits $\ell_i(w)\le(1+Ck^{-3})C_i(w)$. Indeed Lemma~\ref{pr:raise} pays for
the floor increase within $1+O(k^{-10})$, \eqref{eq:clock-19} dominates the normalized
cut penalty, and completion preserves the old labels. On flags we have
\[
              \ell_i(d_i)\le(1+C'k^{-3})C_i(d_i)-4R_{k+1}.
\]
For $C_i(d_i)\le(k+1)^3R_{k+1}$ use the negative flag bound. Above this threshold enlarge $C'$.

Since the state is known at the full observation, remove the conditioning inside the
integrated pairing \eqref{eq:clock-41}. Dropping $P_{U_b}$ costs $O(N^{-100})$ by
\eqref{eq:clock-19}, the $N^{.1}$ label bound and $O(N)$ visits. Thus the pairing is
at most
\[
          (1+U_k^{-.2})M_k\,\mu\left[\sum_i\ell_i(e)\right]+O(N^{-100}).
\]
Condition first on $\widehat{\mathcal H}_{i+1}$ to replace $e$ by $f_i$ under the
integral. Off flags and stops, subtract the representative $y_{*,i}$ in the difference
$x_i(f_i-d_i)^\top y_i$, since that representative and the map are known at $\mathcal
L_{i+1}$. These cancellations precede any restriction to correct decoding. On correct
visits \eqref{eq:rep} bounds the resulting difference by $Ck^{-3}(C_i(f_i)+C_i(d_i))$.
On failures use the size bounds directly, at most $N^5$ per pairing including the
representative or flag allowance. The total error is $O(N^{-30})$. Enlarging
nonnegative ideal charges to the full measure gives
\[
 \mu\left[\sum_i\ell_i(e)\right]
  \le (1+Ck^{-3})\mathcal B-4R_{k+1}F_0
          +Ck^{-3}\mu[E(a_0,e)]+O(N^{-30})
  \le 1+C'k^{-3}.
\]
This proves \eqref{eq:clock-41}. If there are no sampled ordinary tests, use the
default data. In \eqref{eq:longdual} take fraction zero on the
preliminary omissions and one elsewhere. By \eqref{eq:app-cube},
$\sigma^{-1}=1+O(k^{-2})$ gives the desired bound after undoing
the input division. Lemma~\ref{lem:dual} returns one vector of
fractions, even though omissions could depend on the test law and
shifts in this estimate. The terminal test gives the claimed precision.
\end{proof}

\subsection{Two useful variants}\label{sec:variants}
\begin{lemma}[A direct norm bound]\label{lem:norm}
In the long-list problem assume only unit inputs, ranks at most $r$ with $h^{10}\le
r\le N^{.001}$, and a common row map $\|F'\|\le N^{.01}$ with $\|F'a_i\|_\infty\le
N^{-10^7g_k}$. Without induction, the coefficient, centering and optional endpoint
conclusions of Proposition~\ref{prop:return} hold with $\|y\|\le r^2$,
$\|F'y\|_\infty\le r^{-2}$ at tests.
\end{lemma}
\begin{proof}
Use the same clock with ordinary tests $\max(r^{-2}\|y\|,r^2\|F'y\|_\infty)$. On each
short list put $J=I+G_i$ and form the columns $p_j=J^{1/2}a_j$. Each has norm at most two by Lemma~\ref{lem:app-spaces}. Apply
\eqref{de:parallel} with $B=I$, $X=[p_j]_j$ and $\tau=N^{-5g_k}$.
Writing $D$ for that map, put $L=P_{U_b}J^{-1/2}D$.
Then $p_j=Du_j$ with $\|u_j\|^2\le4+1$.
Since $D^2\preceq XX^\top+\tau^2 I$, each row of $F'J^{-1/2}D$
has length at most
\[
             N^{2g_k}N^{-10^7g_k}+\tau\|F'\|\le N^{-1000}.
\]
The projection in $L$ adds at most $N^{-3000}\|F'\|$ by \eqref{eq:clock-19}.

Apply Lemma~\ref{lem:gauss} to $u_j/3$ with readout $3L$.
Project onto $L^\top T_e$ at incoming cuts, using zero second change, and onto the
analogous final space. Their ranks are at most $r$ by the live span at the first cut
and the minimized seminorm of Section~\ref{sec:subspaces-lifts-and-depth}. The
projected norm is $O(\sqrt r)$ by \eqref{eq:linear-moment} since $p_0\le h^2$.
Use \eqref{eq:ref-distance} for movement and $\theta_i=0,\epsilon_i=1$
at designations. Each normalized pairing costs $O(r^{-3/2}+r^{5/2}N^{-1000})$. At
most $r$ visits have positive incoming rank by \eqref{eq:clock-39}, so
\eqref{eq:clock-41} holds with $U_0=O(r^{-1/2})$. Proposition~\ref{prop:app-return}
gives multiplier at most one for large clocks.
\end{proof}

\paragraph{Combining two classes of initial atoms.}\label{sec:combine}
Suppose the same positions use two different long-list estimates on disjoint classes.
Within each class choose fractions working for every adapted observation sequence.
Indeed any finite collection can be solved at once by disjoint union with the copy
index revealed initially. Feasible fractions form closed subsets of a compact cube by
bounded states, coefficients and the single change rule, so use the finite
intersection property. With universal fractions $\theta_i^1,\theta_i^2$ apply each
estimate to observations multiplied by the other fraction. For
$\theta_i=\theta_i^1\theta_i^2$ and $c'=c_k+3/k^2$ the predictable bound is at most
\[
              c'\theta_i+c'(1-\theta_i^1+1-\theta_i^2).
\]
Lost fractions and additional allowances sum to at most $6N^{3g_k}$. We use this only
when returning to the larger clock. Proposition~\ref{prop:return} itself retains the exact proportional bound.


\section{The insertions passed to the next scale}\label{sec:low}

Assume the short-list assertion at $k-1$, where $k>k_*$.
Write $M=M_{k-1}$, $\epsilon=k^{-3}$, $h=\log N$ and
$h'=\log N'$ for the clock chosen by Section~\ref{sec:descent}. Use \eqref{eq:low-rank}.
In particular, for each fixed $C$,
\begin{equation}\label{eq:low-size}
 \chi,U_{k-1}(N'),P_{k-1},M,B_*,t_*^{-1},h,k\le r^{o(1)},
                       \qquad r^C\le(N')^{o(1)}.
\end{equation}
Indeed $\log h'\asymp\sqrt{\log h}$ and the multipliers starting at
\eqref{eq:ref-last} have bounded product. In the first step above the
last level, $\log M_{\rm last}=O(L_{k_*}^9)$ while
$\log r\ge\exp(.7L_{k_*})$. The inequalities only improve thereafter.

This part of the play receives a deterministic subset of the
insertions, and all ordinary pairs. A pair divides the list if
$\varrho=\dim S+\dim S^+\le r$. Assume at most $r^{1.3}$ assigned
inputs between divisions, including the first and last gaps.
We may assume $S\ne0$ by the splitting rule in Section~\ref{sec:assemble}.
Without accuracy use one piece. With accuracy assume the assigned
inputs end by the last division, with none if no division occurs.
Use the pieces and zero intervals at the end of Section~\ref{sec:descent}.
Use the chosen child clock and fix the shifts and changes of
coordinates on the full parent list. Use all cuts in the
reset rule even after the last division, where the extended state is
already zero. Each piece starts with all information then available.

\subsection{The new tests}\label{sec:the-new-tests}

Let $R_{\rm in}$ denote the normalization in \eqref{de:long}, $U=[I,0]$
the main coordinate projection, and $y_{\rm e}$ the normalized
extended state. Write
\[
 y_0=UR_{\rm in}^{-1}y_{\rm e},\quad
 \widetilde x(e)=R_{\rm in}^{-\top}U^\top x(e),\quad
 \widetilde z=R_{\rm in}^{-\top}U^\top z .
\]
The new test on old labels extended by zero is exactly $L_{y_0}(e)$.
In particular $V^\top y_0$ is the restriction of
$\widetilde V^\top y_{\rm e}$ for the completed vector map.
The new spaces are
$S'=R_{\rm in}^{-\top}(\mathcal U^-)^\top S$ and
$(S^+)'=R_{\rm in}^{-\top}(\mathcal U^+)^\top S^+$, before and after
the resets, with unchanged ranks. Here $\mathcal U^\pm$ are the two readout maps of
\eqref{de:read}. Put $c^\circ=c$. Denote
cut increments with strength $(N')^{7000}$ by $\widetilde D_E$.
The enlarged vector map, $\widetilde z$ and $\widetilde x(c)$
have norm $r^{o(1)}$ by \eqref{pr:normalized}, and
$\|W_aUR_{\rm in}^{-1}\|+\|F_aUR_{\rm in}^{-1}\|\le CB_*^p$.

First restrict to old labels, before completing the vector map.
Proposition~\ref{pr:descent} gives \eqref{pr:compare} and equality
of the uncut values and slopes at $c$. With $c_0=c$ and $t,R$
unchanged, Lemma~\ref{pr:match} gives a common $a_0=a_*$ with
$\widetilde P'(a_*)=P'(a)$ on these labels. In particular,
$a_*=c$ when $a=c$. Complete the vector map and extend the old
labels by zeros. This preserves the restricted slopes.
Write $\widetilde c_E$ for the new price and $\widetilde c$ for
the pair maximum. On old labels,
\begin{equation}\label{eq:low-match}
 \widetilde c(e)\le(1+o(\epsilon))c(e),\qquad
 \widetilde s_{j\sigma}=s_{j\sigma},
\end{equation}
since $U'=U_{k-1}(N')$ satisfies $(U')^{-.001}/t_*=o(\epsilon)$ and the slopes in
\eqref{eq:label-4} are preserved. Define
\[
 b(E)=\dim E+\widetilde D_E(c),\qquad
 B_i=\max\{b(S_i'),b((S_i^+)')\}.
\]
At any fixed trial the held terms receive no new cut and the new
terms above $U_{k-1}$ have zero numerator at $c$. The rank bounds
for the remaining terms sum to $O(U_{k-1}^\gamma\dim E)$ uniformly
over trials. Maximizing gives $b(E)\le r^{o(1)}\dim E$. Moreover
$t_*B_i\lesssim c_i(e)$ by \eqref{pr:charge} and \eqref{eq:low-match}.

\subsection{Retaining the inexpensive tests}\label{sec:retaining-the-inexpensive-tests}

Use the threshold $L=r^{20}$.
First consider the class of starting atoms with
\begin{equation}\label{eq:low-small}
                  R+t_*d_0^2\le r^6,\qquad d_0=d(a,c).
\end{equation}
Retain the pairs with $B_i\le L$, using the terminal intervention
of a piece only at its end. Every division outside a zero interval
is therefore retained or terminal. The row ratios for $a_0,c_0$
are between $1/(2B_s)$ and $2B_s$ in the indexed case, and
$R_s\le r^6$ there. For $b(E)\le2L+1$,
\begin{equation}\label{eq:low-bounds}
 \|\widetilde x(a_0)\|^2+E(c_0,a_0)+\widetilde c_E(a_0)+1
                           \lesssim L .
\end{equation}
Indeed $d_0^2\le r^{6+o(1)}$ and \eqref{pr:slope} gives the
same bound for $d(c,a_0)^2$. Use \eqref{eq:label-2} for the divergence,
\eqref{pr:excess} for the linear image in the anchor norm and Lemma~\ref{pr:lip}
for the cut. The bounds hold also for the maximum of two
such prices. Test only the compact set
\begin{equation*}
                              E(a_0,e)\le r^{100}.
\end{equation*}
Here $d(c,e)^2\lesssim r^{100}$, so \eqref{pr:excess} and
\eqref{eq:low-size} give \eqref{eq:long-label} at $N'$.
The vector variations of \eqref{eq:label-9} bound the states in norm there
and extend the inequalities to all labels at factor $1+O(\epsilon)$.

\paragraph{Schedules.}
Apply Proposition~\ref{pr:interval} to the incoming spaces of
the retained pairs in each gap between assigned inputs. Use the
long-list prices, current $h$, $A=10^4\log N'$,
$\eta=(N')^{-10^6}$ and $\epsilon=k^{-3}$.
Condition \eqref{pr:tolerance} follows from \eqref{pr:clock} and the
bound on $t_*^{-1}$. Take $\lceil\exp(h^{.1})\rceil$ schedules
from Lemma~\ref{pr:schedule}. Bridge spaces have score at most
$2L+1$ by that proposition. Singletons use both actual spaces.
All ranks fit $(N')^{.01}$, and a final dividing intervention
uses only its incoming space of rank at most $r$.

Apply Proposition~\ref{prop:return} at $k-1$ to each schedule,
testing each intervention together with its successor even
across insertions. The inputs meet \eqref{de:long} and the entry
conditions of Section~\ref{sec:common-input}. For an accurate end use $Z=1000g_k h$,
which fits $(N')^{.1}$. Reset at zero interventions. Keep
the field constant between insertions as in
Corollary~\ref{cor:tags}, so realizations are adapted and
conditionally centered.

At every completed ordinary intervention, including a separately
scheduled second change, \eqref{eq:label-9} and \eqref{eq:low-bounds} give
\begin{equation}\label{eq:low-intervention}
                 \|y_{\rm e}\|+\|\widetilde V^\top y_{\rm e}\|
                                    \le CM\sqrt L .
\end{equation}
The second bound uses the all-label test directly. Before the next
intervention inputs cost $O(r^{1.3})$ in norm, since each
nonempty gap of retained pairs has an intervention and divisions
are retained. Thus $CM\sqrt L$ also bounds entrance states.
By Section~\ref{sec:gaps}, total deterministic movement in each gap is at
most $\exp(h^{.15})$, and the average norm from exceptional
schedules at a fixed test is at most $\exp(-h^{.1}/2)$.
Every other schedule pays for the test with two consecutive
interventions of prices at most $(1+C\epsilon)\widetilde c_i(e)$
by \eqref{pr:bridge} or the singleton rule.
For a normalized error vector $v$,
\begin{equation*}
 |\widetilde x(e)^\top v|+|\widetilde z^\top v|
                  \le r^{10}\|v\|(1+E(a_0,e))
\end{equation*}
by \eqref{pr:metric}, \eqref{eq:low-bounds} and the operator bounds at $a_0$.
As $1+E(a_0,e)\lesssim\widetilde c_i(e)$ at positive pairs,
the exceptions cost $o(\epsilon)$ relatively. Average the states,
fractions and corrections. On every retained pair, for old labels,
\begin{equation}\label{eq:marked-12}
                    L_{y_0}(e)\le(1+C/k^2)M c_i(e).
\end{equation}

At all locations, including both sides of suppressed pairs,
\begin{equation}\label{eq:low-between}
 \|y_{\rm e}\|+\|V^\top y_0\|\le CM\sqrt L,\qquad
 \sigma f_j^\top y_0\le(1+C/k^2)M s_{j\sigma}\quad(\sigma=\pm1).
\end{equation}
Indeed completed interventions give \eqref{eq:label-5} and
\eqref{eq:low-intervention} by exact matching of slopes.
An unfinished bridge can be charged to its preceding retained
location by marking its entire block exceptional as in
Lemma~\ref{pr:schedule}. It uses only selected pre-test
locations and lies within one gap. Its averaged error remains
negligible after applying the vector and row maps since
$\log r\le(h')^{.8}=h^{o(1)}$.
The intervening inputs cost at most $O(r^{1.3}\|\widetilde V\|)\le r^2$
in the vector estimate. In the $F_a$ rows their contribution is
$O(r^{1.3}B_*^{p-1}(N')^{-10^8g_{k-1}})$ by \eqref{de:long}.
This suffices since $s_{j\sigma}\gtrsim Q_j(a)^{1-p}$.

\subsection{Other starting atoms and physical states}\label{sec:other-starting-atoms-and-physical-states}

If $R+t_*d_0^2>r^6$, retain only divisions and use
Lemma~\ref{lem:norm} at the child clock with
$F'=F_cUR_{\rm in}^{-1}$. Divide inputs by $1+U_{k-1}^{-.5}$
using \eqref{de:long}, then undo this factor on states, requesting twice
the logarithmic precision at an accurate endpoint. In each gap between assigned inputs, including the initial and final
gaps, keep just the first ordinary division. Retain the terminal
intervention separately. The state at the first division works unchanged
at all later ordinary divisions of the gap, since
the norm and row tests are independent of the space. Before each new
intervention at most $r^{1.3}$ inputs have accumulated, including in
the first and last gaps. By \eqref{de:long} and the row ratios we
have $\|y_{\rm e}\|\le Cr^2$, $\|F_a y_0\|_\infty\le r^{-1.9}$
everywhere. Hence at every pair
\begin{equation*}
                            |L_{y_0}(e)|\le\epsilon c_i(e).
\end{equation*}
Indeed $|x(c)^\top y_0|+|z^\top y_0|+\|A_a^{1/2}y_0\|
\le r^{2+o(1)}$ by the transformed form bounds.
In \eqref{eq:label-3} the linear and moderate terms cost at most
$r^{2+o(1)}(1+d_0+\sqrt{E(a,e)})$. Use \eqref{eq:label-2} with the
assumed lower bound on $R+t_*d_0^2$, and \eqref{pr:row} on large rows.

Combine the two classes on each piece as in
Section~\ref{sec:variants}, fixing universal fractions on
each schedule before averaging. Each coefficient still has
magnitude at most three, and lost fractions and extra allowances
sum to at most $6(N')^{3g_{k-1}}$ per piece. These losses
vanish without an accuracy request.

Read back by \eqref{de:offset}, using Lemma~\ref{de:offset-lemma} with $L'=(N')^{100}$.
Take $y_0=0$ immediately after freezing. Offsets add at most
$(N')^{-100}c_i(e)$ per test. The physical norm is at most
$N^{.3}$ at tests and after changes, also at an unrestricted end.
With accuracy the frozen and final norms are at most $N^{-900g_k}$.
The frozen cost at positive pairs is at most $N^{-800g_k}c_i(e)$
by \eqref{eq:label-3}, \eqref{pr:row}, \eqref{eq:cov-8} and \eqref{de:profile}, with
$\|z\|\le N$ at the root.
Per profile the sum of deterministic bounds on physical changes
is at most $N(n+1)$. Indeed skip empty pieces, charge
$\exp(h^{.15})$ per gap and $CMr^{16}$ per terminal change,
then apply Lemma~\ref{de:offset-lemma} including all offset resets. Centering
on each piece gives centering on the original initial atoms.

\subsection{Suppressed tests}\label{sec:suppressed-tests}

We claim that, with $D=r^{1000}$,
\begin{equation}\label{eq:marked-aggregate}
 \frac{L_{y_0}(e)}M\le
 \big(1+C/k^2+C\sqrt{\chi_0}\ind_{\{r<\varrho\le D\}}\big)c_i(e)
       -\tfrac12\ind_{\{\varrho>D\}}c_i(\bar e).
\end{equation}
For zero states and the second class use $c_i(\bar e)\le c_i(e)$.
At retained tests use \eqref{eq:marked-12} and $\varrho\le2L$.

At a suppressed pair of the first class reset the rows with
$|\Delta_j|>T_\epsilon Q_j(a)$ to their values at $a$,
calling the resulting label $e'$. By \eqref{eq:label-7} and
\eqref{eq:low-between},
\begin{equation*}
 L_{y_0}(e)\le L_{y_0}(e')+(1+C/k^2)M(c_i(e)-c_i(e')).
\end{equation*}
On the remaining rows use Lemma~\ref{lem:cov-remove} and
$\|W_a y_0\|\le CB_*^p M\sqrt L$. For the vector part use
$\|V^\top y_0\|\le CM\sqrt L$ directly. Since
$\|\widetilde x(a)\|\le r^5$ by \eqref{eq:low-small} and
the row ratios, we get
\[
 |L_{y_0}(e')|\lesssim M\sqrt L
          \left(r^5+Ck^CB_*^p\sqrt{E(a,e')}\right).
\]
Here $\|a-c\|_c\lesssim B_*^{p/2}d(a,c)\le r^{3+o(1)}$ and
the normalized maps cost $r^{o(1)}$. Two cases suffice.
\begin{itemize}
\item If $\varrho\le D$, then $\varrho>r$ since divisions were retained.
We have $c_i(e')\gtrsim t_*B_i+E(a,e')$ with $B_i>L=r^{20}$.
Thus the display is $O(M\sqrt{\chi_0})c_i(e')$, since
\[
 k^C B_*^p/t_*\le(\log h)^{.00003+o(1)}\le\sqrt{\chi_0}.
\]
This uses \eqref{pr:clock} and the bounds in Section~\ref{sec:short}.
\item If $\varrho>D$, use $c_i(e')\gtrsim \varrho+E(a,e')$ instead.
By \eqref{eq:low-size} the display is at most $M c_i(e')/2$.
\end{itemize}
In both cases $c_i(\bar e)\le c_i(e')\le c_i(e)$ by
\eqref{eq:label-6}, proving \eqref{eq:marked-aggregate}.

Keep $r$ fixed for now. By
\eqref{eq:low-intervention}, the estimates for the second class and
\eqref{eq:low-size}, the normalized state averaged over schedules
has norm at most $r^{16}$ throughout. We can therefore choose the
rows in Section~\ref{sec:assemble} after fixing this play.

\section{Combining the plays}\label{sec:assemble}

\begin{proof}[Proof of Lemma~\ref{lem:split}]
Write $M=M_{k-1}$, $u=10^9g_kh$. Use the rank cost $q_r(\varrho)$ from \eqref{eq:rankcost}.
\paragraph{Segments and designations.}\label{sec:segments-and-designations}

Split at pairs with $S=0$, resetting to zero before the test and making
no second change. Start each piece with all the information then
available. Only the last piece can require accuracy. Conditional
centering on the pieces centers the resets as well. Use zero decisions
on empty pieces.

When accuracy is not required and $S_*\ne0$, append the pair
$(S_*,S_*)$ and return its tested state, omitting its second change.
For $S_*=0$ reset to zero at the endpoint. In either case add a
fictitious terminal space zero for dividing the list. It imposes no
condition on the state returned or on the play of Section~\ref{sec:low}.
The size estimates below allow this one extra pair.

End a segment at each pair of rank $\varrho\le r$, including any fictitious
end. Its terminal change is the incoming change at that pair. Freeze
its contribution, of norm at most $e^{-u}$, and start the next segment
from zero. If accuracy is required there can be a tail after the last
division, possibly the whole list. No tail inputs go to the child.

Use Proposition~\ref{prop:segments} with $b=r$ on each complete
segment. The at most $Cr^{1.1}k^6u\le r^{1.2}$ marked inputs per
segment meet the hypotheses of Section~\ref{sec:low}. Solve there
with all pairs, obtaining the averaged main state $y_0$. On the tail
use Proposition~\ref{prop:tail} off the root. At the root use
Proposition~\ref{prop:segments} with $b=N$ and treat its at most
$CN^{1.1}k^6u\le N^2$ tail marks as omissions with predictable
coefficients of magnitude at most $k^{-3}$.

\paragraph{Protecting rows off the root.}
Put $D=r^{1000}$. At the start of each maximal stretch of pairs with $\varrho>D$, allowing
intervening insertions, select the rows
\[
            |(F_a y_0)_j|\ge c_8 M/8 .
\]
There are at most $r^{34}$ of them, by the bound $r^{16}$ at the
end of Section~\ref{sec:low} and the transformed row norm bound there.
No intervention of the main process takes place on the stretch.
Indeed, $B_i\ge \varrho/2>r^{20}$, and in the other class of starting atoms
only divisions are used. Offset resets leave $y_0$ unchanged.
The at most $r^{1.2}$ designated inputs of this segment change each
row in total by $o(1)$, by \eqref{de:long}. Thus throughout the stretch
\begin{equation*}
  |(F_a y_0)_j|>c_8M/4 \quad\Longrightarrow\quad
                 j\text{ was selected}.
\end{equation*}
It suffices to keep the selected rows among the $N^{5g_k}$ rows
retained for testing in Section~\ref{sec:ref-dim}. The others have norm at most
$N^{-6}$ on the physical range used by the segment. Use
the remaining set as $J$ in Proposition~\ref{prop:segments}.
This is a fixed adapted rule because the marks were fixed before
constructing $y_0$. Thus the segment state $Y$ satisfies
$|(F_aY)_j|\lesssim\epsilon_h$ whenever $|(F_a y_0)_j|>c_8 M/4$,
also on small pairs by \eqref{eq:close-rows}.

\paragraph{Adding the states.}\label{sec:adding-the-states}

At a designated insertion the segment contributes a predictable
coefficient of magnitude at most $k^{-3}$, which we add to the
coefficient from Section~\ref{sec:low}. The physical vectors coincide. We have
\[
          c_{k-1}+3/(k-1)^2+k^{-3}\le c_k,
          \qquad 1.01+k^{-3}\le c_k.
\]
For a fraction $\theta_i$ the additional allowance is at most
$k^{-3}(1-\theta_i)$. In the accurate version the total cost of
the pieces and omitted intervals of Section~\ref{sec:descent} is bounded by
$C(1+\log N)(r^{1.3}+(N')^{3g_{k-1}})\le N^{.1}$.
The accurate tail contributes at most $2N^{4.1}$ in either case.
These bounds give \eqref{eq:short-coeff}, including its individual coefficient
bound. Without accuracy every fraction is one.

The fixed terminal contributions have total norm at most
$(1+N^{4g_k})e^{-u}+N^{-900g_k}$, sufficient for the endpoint
and costing $o(k^{-3})c(e)$ at positive tests by Section~\ref{sec:low}.
The offsets have the same relative cost there. Each active
component has norm at most $N^2$ at tests and after changes.
For \eqref{eq:short-move} sum the movement bounds by Cauchy--Schwarz, using
only nonempty segments. Their number is at most the number of
insertions, and their total number of pairs is at most
$l+O(n+1)$. Resets cost at most the preceding state bound plus
the lengths of intervening inputs. All bounds hold per profile.

Temporarily omit the offsets and the fixed terminal contributions.
At a division only the main state $y_0$ remains. Elsewhere let $Y$
be the active segment or tail state. On the accurate tail $y_0=0$.
At the root $a=c=0$, $t_*=1$, so by \eqref{eq:label-2},
\eqref{eq:label-3}, \eqref{de:angular} and \eqref{eq:segment} the active
state costs $L_Y(e)\lesssim c(e)$. There is only one root step, so
we can simply add this to \eqref{eq:marked-aggregate}.

Off the root with $\varrho>r$ put $B=c_i(\bar e)$.
Equations \eqref{eq:cov-7}, \eqref{eq:segment}, \eqref{eq:close-energy}
and the corresponding tail bounds give
\[
 |x(a)^\top Y|+|z^\top Y|\lesssim B,\qquad
 \|A_a^{1/2}Y\|\lesssim (1+q_r(\varrho))\sqrt B,\qquad
 \|F_aY\|_\infty\lesssim1 .
\]
Indeed $b_o+t_*T\lesssim B$ and
$h^{503}+\chi^2 d_0\lesssim \varrho+t_*d_0^2$ by \eqref{eq:low-size}.

Replace by their values at $a$ just the rows of $e$ for which
$|\Delta_j|>4Q_j(a)$ and $|(F_a y_0)_j|\le c_8M/4$,
obtaining $e'$. By \eqref{eq:label-6}, for $M$ sufficiently large,
\[
  L_{y_0+Y}(e)-L_{y_0+Y}(e')
       \le \tfrac12 M\bigl(c(e)-c(e')\bigr).
\]
Each remaining large row has the small bound
\eqref{eq:close-rows} on $Y$, so these rows together cost
$O(\epsilon_h)c(e)$ by \eqref{pr:row}. The other increments paired with
$Y$ cost $O(\sqrt{E_{\rm sm}(a,e)}\,\|A_a^{1/2}Y\|)$.
Apply \eqref{eq:marked-aggregate} at $e'$ and use
$\overline{e'}=\bar e$, $c_i(e')\le c_i(e)$. Beyond the first term
of that bound the cost is at most
\[
 C\epsilon_h c_i(e)+\left(C(1+q_r(\varrho))-\tfrac12 M\ind_{\{\varrho>D\}}\right)B .
\]
Here $\epsilon_h=o(k^{-3})$, and the saving absorbs $CB$ when $\varrho>D$.
Restoring the offsets and frozen states now gives \eqref{eq:splitbound}
since $B\le c_i(e)$ and $q_r(\varrho)=\sqrt{\chi_0}$ in the middle range.
\end{proof}

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\appendix
\renewcommand{\thesection}{\Alph{section}}

\setlength{\abovedisplayskip}{6pt plus 3pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 3pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\section{One reduction for both list lengths}\label{sec:appendix}

\subsection{Remaining mass and widths}\label{sec:widths-and-the-clock}
We shorten a process of remaining vector mass on a finite filtered
probability space. In the cube it is the conditional mean of a hidden
label up to its death. For a separating experiment we simply subtract
the initial conditional mean. Proposition~\ref{prop:app-return}
gives the same estimate \eqref{eq:app-cube} for both uses.

Use integer cuts, a full-support law and $D=4d$ large.
At each cut the values of the
adapted vector $X_s$ span at most $d$ dimensions. Write
\[
 B_s=X_s-\E_s X_{s+1},\qquad \sum_{s<{\rm end}}\E\|B_s\|\le1,\qquad
                     \E\|X_{\rm end}\|\le e^D-1.
\]
Designate the transitions $s\to s+1$ allowing $B_s\ne0$ as deaths.
A final test allows persistence ($X_{\rm end}\ne0$). For a weight
$W\ge0$ known at the left cut of an interval, write
\[
 h_s^W(y)=\E[W|y^\top X_s|],\qquad
 \mathfrak m_W(I)=\sum_{s\in I}\E[W\|B_s\|].
\]
Suppress unit weights. For adapted $Z_s=\sum_{t=l}^s\Delta Z_t$,
summation by parts gives
\begin{equation}\label{eq:app-sum}
 \sum_{s=l}^r\E[W\Delta Z_s^\top X_s]
     =\sum_{s=l}^{r-1}\E[W Z_s^\top B_s]+\E[W Z_r^\top X_r].
\end{equation}

Insertion $i$ has no death. Choose the correction at $t_i^-$ and
observe at $t_i^+=t_i^-+1$. Assume $\|a_i\|_\infty\le1$ in the cube
and $\|a_i\|_2\le1$ in the separating experiment.
Put $q_i=h_{t_i^+}^W(a_i)$ and $P_{\rm tot}=\sum_i h_{t_i^+}(a_i)$.
Ignore zero prices, keeping the disclosures. Other steps can
disclose information or delete mass, one operation at a time.

In the cube take $X_s=\E_s[B\ind_{\{\tau\ge s\}}]$. After each
prefix, including zero, announce whether it ends there. Reveal
ending labels and delete those atoms one at a time, renumbering
$\tau$ by the deletion step. Thus $B_s=B\ind_{\{\tau=s\}}$ at a
deletion. On each old atom survivors have common announcements
and deleted histories contribute zero, so $h_{t_i^-}(a_i)=\nu_i$
and $h_{t_i^+}(a_i)=\mu_i$. In Section~\ref{sec:return} keep each
intervention's deletions simultaneous.

The width is the support function of the sum $K_s$ of segments
generated by $\E[WX_s\ind_o]$ over current atoms $o$. Each generator
splits into descendants and $b'_o=\E[WB_s\ind_o]$, so
$K_s\subseteq K_{s+1}+\sum_o[-b'_o,b'_o]$ and
$\sum_o\|b'_o\|\le\mathfrak m_W(\{s\})$.
By John's theorem~\cite[Lecture~3]{Bal} in the span of $K_s$, choose
$L=L_s^W\succeq0$ with $LB_2\subseteq K_s\subseteq\sqrt d\,LB_2$,
zero on the orthogonal complement. Thus
\begin{align}
 \|Ly\|&\le h_s^W(y)\le\sqrt d\,\|Ly\|,\label{eq:clock-2}\\
 X_s&=L A_s\quad(W>0),\quad A_s=L^\dagger X_s,\quad
                 \E[W\|A_s\|]\le d^{3/2} .\label{eq:route-envelope}
\end{align}
Indeed $X_s\in\ran L$ on $\{W>0\}$. Sum
$\E[W|\langle A_s,e_j\rangle|]=h_s^W(L^\dagger e_j)\le\sqrt d$
over an orthonormal basis of $\ran L$.

\begin{lemma}[Clock]\label{lem:app-clock}
On $[l,r)$ fix $W$ and cutoff $R_*>0$. Charge $\mathfrak m_W$,
each pending price on its insertion step and positive ticks totaling
at most $D^{-100}R_*$.
An additional charge gives readings $x_s$ such that for $s\le u$,
$\Delta=x_u-x_s$,
\begin{align}
 \mathfrak m_W([s,u))&\le\Delta,\quad
 h_s^W(y)\le h_u^W(y)+\Delta\|y\|,\label{eq:app-back}\\
 h_u^W(y)&\le D^{20}(h_s^W(y)+\Delta\|y\|)
                            \quad(\Delta\le D^{-10}R_*).\label{eq:app-forward}
\end{align}
If $h_r^W(y)\le D^a(h_l^W(y)+R\|y\|)$, $a\ge0$, the extra charge is
\begin{equation}\label{eq:app-charge}
 O\big(d^2\mathfrak m_W([l,r))+dR_*(a\log D+\log(1+R/R_*)+1)\big).
\end{equation}
Without persistence on the whole list take $W=1,R_*=2$. Then the
extra charge is $O(d^2)$ and \eqref{eq:app-forward} holds at all distances.
\end{lemma}
\begin{proof}
Charge absolute increments of
$\Phi(K)=\int_0^{R_*}\log F_t(K)\,dt$,
$F_t(K)=\max_{0\le i\le2d}V_i(K)t^{-i}$, where $V_i$ is maximal
$i$-volume of vectors from $K$, $V_0=1$. Work in a common $2d$-space
for the two bodies, padding and projecting auxiliary segments.
By multilinearity and orthogonal completion $t^{2d}F_t$ is the
maximal absolute determinant in $\operatorname{conv}(K\cup tB_2)$.

Adding $[-b,b]$ raises $V_i$ by at most $\delta V_{i-1}$,
$\delta=2d\|b\|$. Comparing the new term to the larger of old terms
$i-1,i$ bounds the log increase by
\[
 \sum_{i:V_{i-1}>0}
  (\log^+((\rho_i+\delta)/t)-\log^+(\rho_i/t)),\qquad \rho_i=V_i/V_{i-1}.
\]
Use $\log^+0=0$ and $\int_0^\infty\log^+(a/t)\,dt=a$.
Thus a segment costs at most $4d^2\|b\|$, bounding total
decrease by $4d^2\mathfrak m_W([l,r))$. The net increase is bounded
by $\int_0^{R_*}2d\log(D^a(1+R/t))\,dt$ by inclusion.

Enlarge $K_u$ by all intervening deleted segments. It contains
$K_s$, proving \eqref{eq:app-back}, and exceeds its potential by
at most $(1+4d^2)\Delta$. For $0<\Delta\le D^{-10}R_*$ some
$t\in[D^3\Delta,2D^3\Delta]$ thus has determinant ratio at most $e$.
Replacing one column of a maximizing regularized basis for $K_s$
bounds the coefficients of points of $K_u$ by $e$. Hence
$h_u^W(y)\le2de(h_s^W(y)+t\|y\|)$. In the last assertion use
$K_r=0$ and $h_u(y)\le\|y\|$ at larger distances.
\end{proof}

\subsection{Centering the endpoints}\label{sec:centering-the-endpoints}

\begin{lemma}\label{lem:app-center}
In a clock of length $\le V$ take disjoint blocks $b=[l_b,s_b)$ of
lengths $\le V_b$, $\sum V_b\le2V$. Put
$\Pi_b=\ind_{[\Theta_b,\infty)}(L_{s_b}^W)$, with
$V_b\le2D^{-5000}\Theta_b$ and $\Theta_b\le R_*$ when $\Pi_b\ne0$.
There are full-support laws $Q_b$ giving
\begin{equation}\label{eq:app-center}
 \left|\sum_b\E[W T_b^\top X_{s_b}]\right|\le D^{-100}(V+R_*)
\end{equation}
for all adapted $T_b\in\ran\Pi_b$ at $s_b$, centered under $Q_b$
given $\mathcal F_{l_b}$ and satisfying $h_{s_b}^W(T_b)\le D^{150}V_b$
pointwise.
\end{lemma}
\begin{proof}
For zero projections take $Q_I$ to be the original law and
use any common $Q_b\ge D^{-8}Q_I$. Ignore these blocks below. Round the least
retained eigenvalue, capped at $R_*$, down to $\theta=2^{-j}R_*$.
Group endpoints by $\theta$ and grid interval $I$ of length
$D^{-400}\theta$. Then
\begin{equation}\label{eq:clock-7}
              \sum_I\max_{b\in I}V_b\le D^{-4598}(V+R_*).
\end{equation}
Indeed $V_b\le4D^{-5000}\theta$. At any point covered, pick an
endpoint in a shortest covering interval. Each covering $\theta<R_*$
witnesses an eigenvalue in $[\theta,2\theta)$ within
$2D^{-400}\theta$ of that endpoint. By min--max and
\eqref{eq:clock-2}--\eqref{eq:app-forward}, corresponding ordered
eigenvalues in either direction satisfy
$\lambda'\le D^{21}(\lambda+2D^{-400}\theta)$.
Thus at the chosen endpoint one lies in $[D^{-42}\theta,D^{42}\theta]$,
giving overlap $O(d\log D)$. Integrate, extending by $D^{-400}R_*$
on both sides.

Move the group pairings to its last endpoint $r$. Since
$\|T_b\|\le D^{150}V_b/\theta$, crossed deaths cost $\le D^{-250}V_b$
and $\|L_r^W T_b\|\le D^{171}V_b$ by \eqref{eq:app-forward}.
Take $dQ_I\propto W((\E W)^{-1}+\|A_r\|)\,d\Pr$ and use any common
$Q_b\ge D^{-8}Q_I$ in the group. Then
$\|WA_r\,d\Pr/dQ_b\|\le D^8(1+d^2)$.
The vectors $L_r^W T_b$ are orthogonal in $L^2(Q_b)$ by centering
on disjoint blocks. The group costs at most
$2D^{181}(\sum_{b\in I} V_b^2)^{1/2}$ in addition to crossed deaths.
Sum by Cauchy--Schwarz using $2V$ and \eqref{eq:clock-7}.
\end{proof}

\subsection{Assigning inputs to lists}\label{sec:assignment}

There is one recursion. In a domain, group inputs of comparable
price into blocks and grid each block into cells. In each cell
restart on the remaining inputs. To disclose a past atom gradually,
give the new domain a tuple of possible atoms and reveal its index
one visit later. The key estimate is that, averaged over tuples,
even the \emph{largest} new price is small compared with the mesh
of the old grid. This pays for a new clock at every restart.

Choose an integer $500\le J_0=D^{o(1)}$. Put
\[
 \begin{gathered}
 G_0=10^6J_0,\qquad \sigma=1-1/J_0,\qquad
 M_0=D^{24000},\qquad \epsilon=D^{-40},\\
 P=180000,\qquad Q=240000,\qquad L=300000.
 \end{gathered}
\]
If a weight $W$ branches into $W_\xi$ with reference probabilities
$\alpha_\xi$, require $\sum_\xi\alpha_\xi W_\xi=W$. On each history
the actual probabilities are then $\alpha_\xi W_\xi/W$. Sums
$\sum^\circ$ average over the tree with the \emph{reference}
probabilities, summing disjoint intervals as usual. In particular
an independent draw is just a branch with $W_\xi=W$.

\paragraph{One disclosure.}
On $F=[l,r)$ let $W$ be known at $l$ and let $i$ run over its
candidate inputs. Write
\[
 R(W)=\mathfrak m_W(F)+\sum_i q_i(W),\qquad
 q_i(W)=h_{t_i^+}^W(a_i),\qquad u(W)=\max_i q_i(W).
\]
Use zero for empty maxima. All domain weights are positive.
On atoms $o$ at $l$, equally mix the
three distributions proportional to
$\E[W\ind_o]$, $R(W\ind_o)$ and $\E[W\ind_o\|A_r\|]$, using the
first for a missing distribution. Call the result $\pi$ and put
$w_o=(1-\epsilon)\ind_o/\pi_o+\epsilon$. Thus
\[
 \sum_o\pi_o w_o=1,\quad R(Ww_o)\le4R(W),\quad
 h_r^{Ww_o}\le 4d^2 h_r^W .
\]
For the last bound use \eqref{eq:route-envelope} and
$\E[Ww_o\|A_r\|]\le4d^2$.

Partition the atoms by a tag of at most $D$ values, constant in
the cube. Choose a class $C$ with probability $\pi(C)$, then a
tuple $a=(o_1,\ldots,o_{M_0})$ of independent draws from $\pi$
conditioned on $C$. Use these reference probabilities $\alpha_a$
and a uniform index $k$. Set
\begin{equation}\label{eq:clock-11}
 W_a=M_0^{-1}\sum_k Ww_{o_k},\qquad
 W_{ak}=(1-\epsilon)Ww_{o_k}+\epsilon W_a.
\end{equation}
Weights average back at both stages, $W_a\ge\epsilon W$ and
$\epsilon W_a\le W_{ak}\le M_0W_a$. Under the actual probabilities
$\alpha_a W_{ak}/(M_0W)$, the selected entry is correct with
probability at least $(1-\epsilon)^2$ pointwise, since its reference
law is $\pi$. The tuple alone therefore predicts the tag.

For $\xi=a,ak$ we retain $R(W_\xi)\le4R(W)$ and
$h_r^{W_\xi}\le4d^2h_r^W$. Moreover
\begin{equation}\label{eq:clock-13}
         \sum_a\alpha_a u(W_a)
       \le D u(W)+4D^{-12000}R(W).
\end{equation}
Indeed $(q_i(W_a))_i$ averages $M_0$ independent vectors given $C$,
each of Euclidean norm at most $4R(W)$. The mean has coordinates
at most $u(W)/\pi(C)$, and the root mean square deviation in
Euclidean norm is at most $4R(W)/\sqrt{M_0}$. Sum over classes.

\paragraph{One domain.}
Fix the weight $W$, price cap $u$ and clock with cutoff $R_*$,
including insertion charges. If the weight came from a tuple,
keep the index hidden. Drop as oversized each pending insertion
whose step has length $>D^{80}q_i$. Its disclosure remains.

Outside previously retained blocks draw an exponent
uniformly and independently and set
\[
 s=G_0+iL,\quad 0\le i<J_0,\qquad m=D^{-s}u .
\]
Select $q_i\ge m$, discard $D^{-L}m\le q_i<m$ and set the next
cap to $D^{-L}m$. A gap is a cut $t$ where $L_t^W$ has no eigenvalue
in $(D^{-2500}m,D^{s+10000}m)$. Exclude steps starting at gaps
unless selected, and all steps of length at least $D^{s+198}m$.
A selected step has length between $m$ and $D^{s+80}m$, so survives.

Split the runs greedily upon reaching length $D^{s+198}m$.
Call a remainder ending at a gap short, all other blocks long.
Retain blocks containing a selection, restoring the rest for later
draws. Each retained block $b$ has scale $m_b=m$ and length
$m\le V_b\le D^{s+200}m$. Its list consists of its selected inputs.

Grid the block at spacing $g=D^{-Q}m$, grouping steps by the grid
interval of their left cut. Isolate every step of length $\ge g$
as its own cell. It is necessarily last in its grid interval, so
there are $\le2V_b/g+1$ cells, all nonisolated ones of length
$\le2g$. Thus selected inputs are isolated. Every pending input
inside the block belongs to a nonisolated cell, since its length
is $\le D^{80-L}m<g$. A grid line can run through a step, but
its left cut assigns the whole step to just one cell. These are the candidates for the next
domains. Repeat the draws on pending inputs outside retained blocks.
The cap decreases geometrically while prices in the domain stay
fixed, so only finitely many draws are needed. Regard the resulting
schedule of thresholds as one independent branch at domain entry,
before playing any of its lists.

\paragraph{Restart in a cell.}
After playing the list, in each nonisolated cell $F=[l,r)$ with
candidates disclose the old index. Write $W'$ for the corresponding
weight, so $\epsilon W\le W'\le M_0W$ and it averages to $W$
(use $W'=W$ without an index). Apply \eqref{eq:clock-11} to
$W'$ with the current tag. For the new domain take weight
$\widehat W=W'_a$, cap $\widehat u=u(\widehat W)$ and cutoff
\[
              \widehat R_*=D^{-1000}g+D^{10100}\widehat u .
\]
Skip empty domains. With $\E^\circ$ averaging over the old index
and new tuple we have
\begin{equation}\label{eq:clock-9}
 \widehat W\ge D^{-80}W,\quad \widehat u\le8M_0g,\quad
 \E^\circ\widehat u\le D^{-11990}g,\quad
 \E^\circ\widehat R_*\le2D^{-1000}g.
\end{equation}
Indeed $R(W)\le2g$, $R(W')\le2M_0g$ and
$u(W')\le M_0D^{-L}m$. Apply \eqref{eq:clock-13} and average
$R(W')$ back to $R(W)$. In particular
$D M_0D^{Q-L}\le D^{-35000}$.

Only one clock is needed per domain. The parent clock gives
\[
 h_r^{\widehat W}\le 4d^2 M_0 h_r^W
 \le D^{25000}\big(h_l^{\widehat W}+g\|\cdot\|\big)
\]
by \eqref{eq:app-forward}, since $2g\le D^{-10}R_*$.
Thus by \eqref{eq:app-charge} the new clock length is at most
\begin{equation}\label{eq:clock-15}
            D^4 R(\widehat W)+D^5\widehat R_* ,
\end{equation}
using $\log(1+g/\widehat R_*)=O(\log D)$. The second term costs
at most $2D^{-995}g$ on average.

\paragraph{Initialization.}
Without a final test take $W=u=1,R_*=2$. Prices are at most one by
$|\langle a_i,B\rangle|\le1$ in the cube and by the unit norm and
mass bounds otherwise. With a final test, repeatedly omit the largest
price while it exceeds $D^{-13000}(1+P_{\rm tot})$, updating $P_{\rm tot}$
but keeping all information. Since prices are at most $e^D$, the first
omission requires $1+P_{\rm tot}<D^{13000}e^D$. Each omission reduces
this quantity by a factor at most $1-D^{-13000}$, so there are at most
$D^{13002}$ omissions.

Use \eqref{eq:clock-11} at the initial field with $W=1$, one tag,
and take domains of weight $W_a$, cap $u_a=u(W_a)$ and cutoff
$R_a=1+D^{10100}u_a$. By \eqref{eq:clock-13},
\begin{equation}\label{eq:clock-17}
        \sum_a\alpha_a u_a\le D^{-11990}(1+P_{\rm tot}).
\end{equation}
The cutoffs average to $S\in[1,O(1+P_{\rm tot})]$. The terminal
bounds $\E[W_a\|X_{\rm end}\|]$ average to at most $e^D$.
By concavity the logarithms in \eqref{eq:app-charge} weighted by
cutoffs sum to at most $S\log(1+e^D/S)$. Thus initial clocks cost
$O(D^4)(1+P_{\rm tot})$ on average.

\subsection{Subspaces, lifts and depth}\label{sec:subspaces-lifts-and-depth}

For each block in a domain of weight $W$ put
\[
 \Theta_b=D^{s+10000}m_b,\quad
 \Pi_b=\ind_{[\Theta_b,\infty)}(L_{s_b}^W),\qquad
 H_b=\ran\Pi_b,\qquad U_b=H_b^\perp .
\]
Use Lemma~\ref{lem:app-center} within each domain. Indeed
$V_b/\Theta_b\le D^{-9800}$ and $\Theta_b\le R_*$ whenever
$\Pi_b\ne0$. In the initial domain without persistence this
last implication follows from $\|L_{s_b}^W\|\le1<R_*$.
Play in $U_b$. At the first cut $e$ of each cell admitting
deaths define the positive semidefinite $C_e$ by
\[
 \|C_e x\|=\min_{w\in H_b}\|L_e^W(x+w)\|,
 \quad x\in U_b,\qquad
 T_e=\ran\ind_{(D^{-P}m_b,\infty)}(C_e),
\]
projecting off $L_e^WH_b$ in the image.
Put $T_e^+=T_e$ except at an isolated simultaneous deletion,
where the second space uses the right cut $e+1$. For a disclosed
atom in the cube width can only decrease, so the left space works
twice. Use zero spaces without deaths. A positive pair has at least
one nonzero space, necessarily the first if continuing. Set
\begin{equation}
 G=D^{6000}\sum_{b\ {\rm reached}}\Pi_b+
             D^{2000}\sum_{e\ {\rm passed}}P_{T_e}.
 \label{eq:app-penalty}
\end{equation}
Include the current high space but only previous cells.
Allow $T_e^+$ for a final isolated increment.

\begin{lemma}\label{lem:app-spaces}
A nested route meets at most $d+1$ lists and a death route at most $d$.
The spaces $T_e$ on a route form a direct sum of dimension at most $d$. For
$M=G+J$, $I\preceq J\preceq D^{1200}I$, set $S_e=M^{-1/2}T_e$.
The cell increment satisfies
\begin{equation}\label{eq:clock-19}
 M^{-1/2}\Delta G M^{-1/2}\succeq D^{500}P_{S_e},\qquad
 \|\Pi_b M^{-1/2}\|\le D^{-3000}.
\end{equation}
At a cell with possible deaths, $x\in U_b\cap T_e^\perp$
has a linear lift $x+w_e(x)$, $w_e(x)\in H_b$, with
\begin{equation}\label{eq:clock-20}
 h_e^W(x+w_e(x))\le D^{20-P}m_b\|x\|,
           \qquad \|w_e(x)\|\le D^{-4800}\|x\|.
\end{equation}
This includes $x=P_{U_b}M^{-1/2}y$ for $y\perp S_e$.
The conclusions hold also for the alternative last space at
its right cut. Assigned inputs satisfy $a_i^\top Ga_i\le D^{-100}$.
In the cube with diagonal $J$ of trace at most $d\omega$,
$\omega\ge1$, the vectors $\bar a_i=M^{1/2}a_i/(2\sqrt{d\omega})$
have norm at most one and
$|(M^{-1/2}e_j)^\top\bar a_i|\le1/(2\sqrt{\omega d})$.
\end{lemma}

\begin{proof}
For every $y$ and cut $t$ in $b$,
\begin{align}
 D^{-P}m_b\|P_{T_e}y\|
       &\le\|L_e^Wy\|\le h_e^W(y),\label{eq:clock-21}\\
 \Theta_b\|\Pi_b y\|&\le h_{s_b}^W(y)
       \le D^{20}(h_t^W(y)+V_b\|y\|),
             \qquad V_b/\Theta_b\le D^{-9800}.\label{eq:clock-22}
\end{align}
Minimize over the high component for the first estimate.
The second uses \eqref{eq:app-forward} on the block.
Indeed $V_b\le D^{200}u\le D^{-10}R_*$ except in the initial
domain without persistence, where the bound holds at all distances.

\emph{Depth.}
Fix a step on a nested route. It is selected at most once, and
never if it is a death. In every other block the step starts at
a nongap, witnessing an ordered
eigenvalue in $(D^{-2500}m_b,D^{s+10000}m_b)$. At the same
cut $j\ge1$ blocks later, every width is at least $D^{-80j}$
times the old width by \eqref{eq:clock-9}. Hence the same ordered
eigenvalue is at least $D^{-2502-80j}m_b$ by \eqref{eq:clock-2}
on the leading subspace.
But \eqref{eq:clock-9} gives for any child $b'$ of $b$
\begin{equation}\label{eq:child-width}
 \Theta_{b'}\le D^{10000}\cdot8M_0D^{-Q}m_b\le D^{-205000}m_b,
 \qquad m_{b'}\le D^{-G_0}m_b .
\end{equation}
Thus that index cannot witness a later block. This gives depth
$\le d+1$, and $\le d$ on a death route. Finite branching
gives termination.

\emph{Separation.}
Let $b'$ be any descendant $j\ge1$ links below $b$, in cell $e$
of $b$. For unit $y\in U_{b'}$, its width at $s_{b'}$ in the
descendant weight is at most $d\Theta_{b'}$. By
\eqref{eq:clock-9} and \eqref{eq:child-width}, in the weight of
$b$ this is at most $D^{80j}d\Theta_{b'}\le D^{-204000}m_b$.
Returning to $e$ costs at most $2D^{-Q}m_b$ by \eqref{eq:app-back}.
Hence \eqref{eq:clock-21}--\eqref{eq:clock-22} give
$\|P_{T_e}y\|+\|\Pi_b y\|\le D^{-4900}$.

\emph{Rank.}
Fix a transition and follow its containing cells. Use its left cut.
Let $S$ contain the live span there, initially taking that span itself.
For an alternative last space use the right cut throughout, contained
in all earlier cells. Widths vanish on $S^\perp$ there.
By \eqref{eq:app-back}, \eqref{eq:clock-21} and \eqref{eq:clock-22},
\[
 \|P_{T_e}P_{S^\perp}\|\le3D^{P-Q},\qquad
 \|\Pi_bP_{S^\perp}\|\le D^{-4800}
\]
using the exact cut at isolated deletions and the weight of each
block for the second estimate. For $j\le d+1$ nonzero cell spaces concatenate
orthonormal bases as $A$. Separation gives
$\|A^\top A-I\|\le(j-1)D^{-4900}$.
As $\|P_{S^\perp}A\|\le3\sqrt jD^{P-Q}$, $P_S A$ is injective.
This rules out $d+1$ spaces and proves
\begin{align}
 \sum_e\dim T_e&\le\dim S,\label{eq:clock-39}\\
 G_{\rm end}&\preceq2P_SG_{\rm end}P_S+E_0,\qquad
 E_0=2P_{S^\perp}G_{\rm end}P_{S^\perp},\qquad
 \tr E_0\le D^{-100}.\label{eq:clock-38}
\end{align}
For the trace bound sum the squared projection errors in
\eqref{eq:app-penalty} over at most $d+1$ visits of rank at most $d$.

\emph{Inputs and lifts.}
Each assigned input has price at most $V_b$ in each containing
block. Since $\|a_i\|_2\le\sqrt d$, \eqref{eq:clock-22} gives
$\|\Pi_b a_i\|\le D^{20}(1+\sqrt d)V_b/\Theta_b\le D^{-4900}$.
At passed cells \eqref{eq:app-back} and \eqref{eq:clock-21} give
$\|P_{T_e}a_i\|\le D^P(D^{-L}+2\sqrt d\,D^{-Q})$.
Summing squares in \eqref{eq:app-penalty} gives $a_i^\top G a_i\le D^{-100}$.
In the cube, $a_i^\top J a_i\le\tr J\le d\omega$ since $J$ is diagonal.
Thus $\|\bar a_i\|^2\le(D^{-100}+d\omega)/(4d\omega)\le1$, and the
coordinate bound follows from $M^{-1/2}\bar a_i=a_i/(2\sqrt{d\omega})$.

For $x\in U_b\cap T_e^\perp$ take the linear least-norm minimizer
$w_e(x)$ defining $C_e$. By \eqref{eq:clock-2} this gives the claimed
width in \eqref{eq:clock-20}, at most $V_b\|x\|$. Now \eqref{eq:clock-22} gives
$\Theta_b\|w_e\|\le D^{20} V_b(3\|x\|+2\|w_e\|)$, proving the norm
bound. If $y\perp S_e$, then $P_{T_e}P_{U_b}M^{-1/2}y=0$.

Finally $M\succeq D^{6000}\Pi_b$. On $T_e$ the current high projection
vanishes and earlier penalties cost at most $D^{-100}$ by separation.
Thus the compression of $M$ is at most $D^{1201}I$, that of $M^{-1}$
at least $D^{-1201}I$ by Cauchy--Schwarz, giving \eqref{eq:clock-19}.
\end{proof}

\subsection{Total costs and the information on a route}\label{sec:total-costs-and-the-information-on-a-route}

Let $V$ be the total clock length over
domains, using reference averages. At a position the weights
average to at most one at each depth by disjointness and
\eqref{eq:clock-11}. Assignment ends a branch for that input,
so
\begin{equation}\label{eq:clock-23}
 \sum_{\rm assigned}^\circ q_i\le P_{\rm tot},\qquad
 \sum_b^\circ m_b\le P_{\rm tot},\qquad
 \sum_{\rm cells}^\circ g\le3V .
\end{equation}
Each retained block contains an assignment and has at most
$3V_b/g$ cells. Death and insertion charges total at most $1+P_{\rm tot}$
per depth. Sum \eqref{eq:clock-15} using \eqref{eq:clock-9}
and the initial estimates. Absorbing $6D^{-995}V$ gives
\begin{equation}\label{eq:clock-24}
             V+\sum_{\rm domains}^\circ R_*
                       \le D^{20}(1+P_{\rm tot}).
\end{equation}

A full block has maximum price $\le D^s m_b\le D^{-198}V_b$.
For long remainders sum geometrically decreasing price caps at
each right boundary. At an earlier block they total $\le2D^{-L}$
times its scale, at a domain end $\le2D^{-10100}R_*$ except at
the initial end without persistence, which is a gap. Removed
transitions of length $v$ have cap $\le D^{-198}v$ when
removed, costing $\le2D^{-198}V$ in total. A gap gives a short
remainder. Oversized inputs cost $\le D^{-80}V$. Thus by
\eqref{eq:clock-23}--\eqref{eq:clock-24},
\begin{equation}\label{eq:clock-25}
 \sum_{\rm oversized}^{\circ} q_i+
 D^{12}\sum_{\rm long}^{\circ}\max_i q_i
       \le D^{-40}(1+P_{\rm tot}).
\end{equation}
Each list has $\le D^{3G_0}$ insertions and cells together since
$V_b\le D^{s+200}m_b$ and $s\le1.3G_0$.

\paragraph{Retaining the input.}
Fix an input and history. Use actual branch probabilities,
exposing the independent thresholds one at a time. Count oversized inputs
as virtual assignments with domain weight. Call a draw risky if
one of its $J_0$ thresholds would discard this input. In that case
$q_i\ge D^{-1.3G_0}u$. If still pending at the next draw, its price
has lost at most a factor $D^{80}$ by \eqref{eq:clock-9}. The new
cap is at most $m\le D^{-G_0}u$, within or across domains.
Thus the next threshold is at most $D^{-2G_0}u$, so the input is
assigned at that draw unless already assigned virtually. There is at most one risky draw, with just one discarding
threshold (use half-open price intervals).

Consequently each input that survives initialization satisfies
the pointwise bounds, including virtual assignments,
\begin{equation}\label{eq:clock-26}
 \sigma\le
 \sum_{\text{assignments of }i}^{\circ} W_{\rm list}
 \le1 .
\end{equation}
Indeed the middle expression is the probability of assignment
on the fixed history. The possible loss $1/J_0$ will be paid
from the predictable correction allowance.

\paragraph{Routing a death.}
The path identity holds for \emph{any} distribution $\pi$ on a
history and a marked position $\tau$ (possibly persistent). We will use the original hidden prefix or the
positive test masses. Stop on persistence. In each domain disclose
its tuple, if any, withholding the index. Reveal the domain's
schedule and announce the block containing the death, stopping if absent. This gives the
parent field $\mathcal H_i$. Retain everything, disclose the cell
and index, then enter the new domain. Stop whenever no child remains, in
particular at isolated deletions. At stops reveal everything and
pad with full information. All draws use the actual probabilities.
Multiplication gives
\begin{equation}\label{eq:clock-27}
 \E_{\rm path}\sum_{\rm visits} g_{\rm list}
    =\sum_{\rm lists}^\circ\E_\pi[W_{\rm list}\ind_{\{\tau\in\text{list interval}\}}
                    g_{\rm list}].
\end{equation}
Indeed a branch has probability equal to its reference probability
times the ratio of its new and old weights. The ratios telescope
from weight one. Use the indexed weight if $g_{\rm list}$ involves
the disclosed index.

The child message is the cell and index. Let $O_i$ consist of
parent, child message and atom at the cell's first cut $e$. Its posterior conditions the list weight on the
death cell and $\mathcal F_e$, since the index ratio is known at $e$.
The present parent and initial atom of its block recover all
earlier $O_j$.

\begin{lemma}[Delayed observations]\label{lem:app-delay}
One can estimate $O_i$ at $\mathcal H_{i+2}$ and its tag at
$\mathcal H_{i+1}$ with error probability at most $2D^{-40}$,
even given the parent and underlying outcome. The tag may have
up to $D$ values and be determined by $O_i$ before the next tuple
and schedule.
\end{lemma}
\begin{proof}
On continuation the next tuple gives the tag and its selected
entry gives the atom on index disclosure by \eqref{eq:clock-11}.
Stopping discloses everything.
\end{proof}

For $\|V_0\|\le R$ in any norm write $m_O,m_{\widehat O}$ for
conditional means given an observation and an estimate with error
probability $\delta$. Then
\begin{equation}\label{eq:clock-28}
               \E\|m_O-m_{\widehat O}\|\le6R\delta .
\end{equation}
Indeed replacing $f(O)=\E[V_0\mid O]$ by $f(\widehat O)$ costs
$2R\delta$ with zero extension. Sum
$\|\E[(V_0-f(o))(\ind_{\{\widehat O=o\}}-\ind_{\{O=o\}})]\|$
over $o$ for the rest.

At entry fix the clock, schedule, grids, spaces and centering laws.
Future weights average to the present one, so later choices cannot
affect conditional tables through the current cell and index. Play
the list, including smaller-index calls, then form the tags and
branch into the next domains.

\subsection{Payment on the short lists}\label{sec:payment-on-the-short-lists}

At every parent, including null visits, play on the full filtration
with law $Q_b$ of Lemma~\ref{lem:app-center}. Use no later route information. Start at zero in $U_b$ and
insert $\xi_i P_{U_b}a_i$ with the original timing.

Mark cells admitting deaths after the first insertion. At their
first cut $e$, change in $U_b\cap T_e^\perp$, test the state $Y_e$,
then choose a change in $U_b\cap(T_e^+)^\perp$ to execute at the
right boundary. Each listed insertion is isolated. Thus all
deaths of the cell see $Y_e$. At shared cuts finish the preceding
step before starting the next. At unmarked cells retain the
information and use zero before the first insertion. Allow a final
low change perpendicular to all possible $X_{s_b}$.

Center coefficients and changes given $\mathcal F_{l_b}$ under $Q_b$.
Assume $|\xi_i|\le D^2$ and low norm $\le D^7$ at tests and endpoints,
$\le D^{-6G_0}$ at long block endpoints. For $n_0$
insertions and $l_0$ cells bound total deterministic movement by
\begin{equation}\label{eq:clock-29}
        D^{25000}\bigl(n_0+1+\sqrt{(n_0+1)(l_0+1)}\bigr).
\end{equation}

\begin{lemma}\label{lem:app-payment}
\begin{equation*}
 \mathcal A:=\sum_{\rm assigned}^\circ
    \E[W_{\rm list}\xi_i a_i^\top X_{t_i^+}]
 \le \sum_{\rm lists}^\circ\sum_{s\ {\rm in\ list}}
          \E[W_{\rm list}B_s^\top Y_{e(s)}]+O(D^{-30})(1+P_{\rm tot}).
\end{equation*}
Here $e(s)$ is the first cut of the cell containing $s$. In the cube
\eqref{eq:clock-27} bounds the double sum by
$\E_{\rm path}\sum_i|\E[B\mid O_i]^\top Y_e|$.
\end{lemma}

\begin{proof}
In \eqref{eq:app-sum} form $Z$ from full insertions $\xi_i a_i$, lifts
\eqref{eq:clock-20} of nonfinal changes and the unlifted final correction
$r_b\in U_b$. Thus $P_{U_b}Z_{s_b}$ is the corrected state and
$h_{s_b}^W(r_b)=0$ by endpoint orthogonality. At execution a lifted change
$J_e x=x+w_e(x)$ has width at most $D^{50-P}m_b\|x\|$
by \eqref{eq:app-forward} and cell length, using the appropriate
cut at isolated deletions. For adapted $x$ with deterministic norm
bound lose a factor $d$ by expanding in a basis of the span of
$J_e^\top X_s$. Since
$n_0\le V_b/m_b$, $l_0\le3D^Q V_b/m_b$, this costs
$D^{25060+Q/2-P}V_b$ by \eqref{eq:clock-29}.
Sum by \eqref{eq:clock-24}.

Freeze the trajectory on any outcome. Let $M_*$ be the maximum
norm over all possible deletion cuts (even on other histories)
and the endpoint. For $Z$ at any such cut,
\[
 h_{l_b}^W(Z)\le
 \sum_{s\ {\rm used}}h_s^W(\Delta Z_s)
      +2M_*\mathfrak m_W([l_b,s_b)).
\]
Indeed pair with $\sgn(Z^\top X_{l_b})$. Moving each pairing
to its increment's cut by conditioning removes, for each earlier
death $t$, the suffix $Z-Z_t$ of norm at most $2M_*$.
Input prices and death mass total at most $V_b$.
Including changes gives
$h_{l_b}^W(Z)\le D^{45}(1+M_*)V_b$. Hence
\[
 \Theta_b\|\Pi_b Z\|\le h_{s_b}^W(Z)
 \le D^{70}(1+M_*)V_b
\]
by \eqref{eq:clock-22}. Since $M_*\le D^7+\max\|\Pi_b Z\|$,
the ratio $V_b/\Theta_b\le D^{-9800}$ gives $\|\Pi_bZ\|\le D^{-4800}$.
By spectral projection and \eqref{eq:clock-2},
$h_{s_b}^W(\Pi_bZ)\le d h_{s_b}^W(Z)\le D^{80}V_b$.

At endpoints apply Lemma~\ref{lem:app-center} to $\Pi_b Z$
within each domain. By \eqref{eq:clock-24} high endpoints
cost $O(D^{-70})(1+P_{\rm tot})$ in total. For low endpoints,
test a basis of the span of $P_{U_b}X_{s_b}$.
The gap gives cost $d^2D^{7-2500}m_b$ on short blocks,
and accuracy gives $d^2D^{-6G_0}\Theta_b$ elsewhere.
Sum by \eqref{eq:clock-23}--\eqref{eq:clock-24}.
At deaths the high components cost at most $(d+1)D^{-4800}$
since $\sum_s\E\|B_s\|\le1$ and at each depth the list weights
average to at most one. The low state $Y_e$ is known at $O_i$.
\end{proof}

\subsection{The gain on the original list}\label{sec:gain}

For the hidden prefix and for \eqref{eq:longdual}, let $\pi$ be the
law of a history, marked position and vector $B$ in \eqref{eq:clock-27}.
Define $b_s^0$ by $\E[(b_s^0)^\top T]=
\E_\pi[\ind_{\{\tau=s\}}B^\top T]$ for all $\mathcal F_s$-measurable
$T$. Suppose that for some $1\le K\le2D$,
\begin{equation}\label{eq:clock-33}
 \begin{gathered}
 B_s=b_s^0/K-v_s^0,\qquad \sum_s\E\|v_s^0\|\le1,\\
 z_i=a_i^\top X_{t_i^+}+\ell_i^0,\qquad
 \mu_i^+=K\E|z_i|,\qquad
 \mu_i^-=K\E|\E[z_i\mid\mathcal F_{t_i^-}]|,\qquad
 K\E|\ell_i^0|\le\mu_i^- ,
 \end{gathered}
\end{equation}
where $v_s^0,\ell_i^0$ are known at the original initial field.
In the cube take $K=1$, $v_s^0=\ell_i^0=0$ and $\pi$ the original
experiment. In the centered game use $K=2R$ as in
Section~\ref{sec:a-separating-distribution}.

For Lemma~\ref{lem:app-center} keep the initial marginal of $Q_I$
and on each initial atom $o$ use the domain weight $W$ to set
\begin{equation}\label{eq:clock-34}
 dQ_b(\cdot\mid o)=(1-\eta)
 \frac{W\,d\Pr(\cdot\mid o)}{\E[W\mid o]}
       +\eta\,dQ_I(\cdot\mid o),\qquad \eta=D^{-8}.
\end{equation}
This dominates $\eta Q_I$. For $T$ centered at the block start under
$Q_b$, $\|T\|\le A$, and initially known $v$, conditioning gives
$|\E[Wv^\top T]|\le\eta A\,\E[W\|v\|]/(1-\eta)$. By depth and weight
averaging this costs $O(d\eta A)\E\|v\|$ over blocks containing a
fixed position.

\begin{proposition}[Shortening the gain]\label{prop:app-return}
Take $1<c\le2$, $\zeta\ge D^{-1}$ and $\sigma c-2\zeta>1$.
Use the construction on the inputs with $\mu_i^+>c\mu_i^-$,
retaining all information and interventions. These inputs have
positive price by $K h_{t_i^+}(a_i)\ge\mu_i^+-\mu_i^-$.
Let $I$ be these inputs after the preliminary omissions in
Section~\ref{sec:assignment} (none without a final test).

Suppose we can play at each node as in
Section~\ref{sec:payment-on-the-short-lists}, in the order of
Section~\ref{sec:total-costs-and-the-information-on-a-route}.
Only in the centered game require norm $\le D^3$ at tests and
endpoints. Use \eqref{eq:clock-34}, $s_i=\sgn z_i$, and
\begin{equation}\label{eq:clock-40}
 \begin{gathered}
 \xi_i=\vartheta_i s_i-\beta_i,\qquad |\xi_i|\le D,\qquad
 |\beta_i|\le(\sigma c-2\zeta)\vartheta_i+\epsilon_i,\\
 0\le\vartheta_i\le1,\qquad \epsilon_i\ge0,\qquad
 \sum_i(1-\vartheta_i+\epsilon_i)\le D^7 .
 \end{gathered}
\end{equation}
The $\beta_i$ are predictable, the fractions and allowances
deterministic, the loss zero on short blocks. Conditional on
an ordinary death under $\pi$, suppose
\begin{equation}\label{eq:clock-41}
 \E_{\rm path}\sum_{\rm visits}
                 \E[B\mid O_i]^\top Y_e\le U_0,\qquad U_0\ge0
\end{equation}
(vacuous for a null event). Then
\begin{equation}\label{eq:app-cube}
 \sum_{i\in I}(\mu_i^+-c\mu_i^-)
       \le(\sigma^{-1}+O(D^{-5}))U_0+O(D^{-3}).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:app-payment} and \eqref{eq:clock-27},
$K\mathcal A\le U_0+O(D^{-3})+O(KD^{-30})(1+P_{\rm tot})$.
Indeed $v_s^0=0$ in the cube, and in the centered game the $D^3$
bound makes the cost of the $v_s^0$ terms $O(Kd\eta D^3)$.
The ordinary death probability is at most one.

Put $\widehat z_i=\E[z_i\mid\mathcal F_{t_i^-}]$ and
$J_i=|z_i|-(\sigma c-\zeta)|\widehat z_i|$. For any assignment of weight $W$,
$\E[W(J_i)_+]\le2q_i$ by Jensen since
$(J_i)_+\le|z_i-\ell_i^0|+|\widehat z_i-\ell_i^0|$.
On a real assignment with $\epsilon_i\le\zeta\vartheta_i$,
predictability and $|\beta_i|\le(\sigma c-\zeta)\vartheta_i$ give
$\E[W\xi_i z_i]\ge\vartheta_i\E[WJ_i]$.
Thus replacing its contribution to $\mathcal A$ by $\E[WJ_i]$
costs at most $2(1-\vartheta_i)q_i+|\E[W\xi_i\ell_i^0]|$.
The centering terms sum to $O(d\eta D)\E|\ell_i^0|$ per input.
Each remaining real assignment costs at most $(D+2)q_i$ and has
$1-\vartheta_i+\epsilon_i>\zeta$. Thus there are at most $D^7/\zeta$
per long block and none on short blocks by~\eqref{eq:clock-40}.
A virtual assignment costs at most $2q_i$. Equation~\eqref{eq:clock-25}
covers the losses involving $q_i$.

By~\eqref{eq:clock-26} the total assignment weight $p_i$, including
virtual assignments, lies in $[\sigma,1]$ pointwise. Thus
$p_iJ_i\ge\sigma|z_i|-(\sigma c-\zeta)|\widehat z_i|$.
Taking expectations, multiplying by $K$ and using
$KP_{\rm tot}\le2\sum_{i\in I}\mu_i^+$ gives
\[
 \sigma\sum_{i\in I}(\mu_i^+-c\mu_i^-)+\zeta\sum_{i\in I}\mu_i^-
 \le U_0+O(D^{-3})+O(D^{-6})\sum_{i\in I}\mu_i^+ .
\]
Write $\mu_i^+=(\mu_i^+-c\mu_i^-)+c\mu_i^-$ and absorb using
$\zeta\ge D^{-1}$.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}\label{sec:bibliography}
\end{document}